\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage[margin=1in,headheight=15pt,headsep=17pt]{geometry}
\usepackage{lmodern,microtype}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs}
\usepackage{xcolor,enumitem,array,booktabs,longtable,graphicx,tabularx}
\usepackage[font=small,labelfont=bf,labelsep=period]{caption}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning,calc,fit,backgrounds,patterns}
\usepackage{fancyhdr,xurl}
\definecolor{ink}{HTML}{142E48}
\definecolor{sea}{HTML}{006863}
\definecolor{clay}{HTML}{9F431D}
\definecolor{leaf}{HTML}{176442}
\definecolor{wine}{HTML}{086366}
\definecolor{paperbg}{HTML}{F7F9FB}
\usepackage[hypertexnames=false,colorlinks=true,linkcolor=wine,citecolor=leaf,urlcolor=ink,
 linktocpage=true,pagebackref=true,bookmarksopen=true,bookmarksopenlevel=1,
 bookmarksnumbered=true,pdfauthor={Kun He and Wenjie Jian},
 pdftitle={Sparse Real Roots, Power Predicates, and Ordered Reachability},
 pdfsubject={Quantitative Exponential Geometry II. Abridged and revised preprint}]{hyperref}
\usepackage{bookmark}
\usepackage{titlesec}
\titleformat{\section}{\Large\bfseries\color{ink}}{\thesection}{.65em}{}
\titleformat{\subsection}{\large\bfseries\color{ink}}{\thesubsection}{.65em}{}
\titleformat{\subsubsection}{\normalsize\bfseries}{\thesubsubsection}{.6em}{}
\titlespacing*{\section}{0pt}{3.2ex plus 1ex minus .2ex}{1.6ex}
\titlespacing*{\subsection}{0pt}{2.4ex plus .7ex minus .15ex}{1.1ex}
\titlespacing*{\subsubsection}{0pt}{2.2ex plus .5ex minus .2ex}{.8ex}
\newcommand{\fullpaper}{https://github.com/yyxxddjj/math-preprints/tree/65b8f19ff85452cf29836c0ba5e3bcd484d5baa4/2026-12-quantitative-exponential-geometry}
\newcommand{\oldpaper}{\href{\fullpaper}{\emph{Quantitative Exponential Geometry and Exact Computation}}}
\makeatletter
\let\QEGPageAnchor\Hy@EveryPageAnchor
\def\Hy@EveryPageAnchor{\begingroup\Hy@hypertexnamestrue\QEGPageAnchor\endgroup}
\makeatother
\renewcommand*{\backref}[1]{}
\renewcommand*{\backrefalt}[4]{\ifcase #1\relax\or
 \textcolor{gray}{\footnotesize(Cited on p.~#2.)}\else
 \textcolor{gray}{\footnotesize(Cited on pp.~#2.)}\fi}
\usepackage[capitalize,nameinlink,noabbrev]{cleveref}
\usepackage{thmtools}
\allowdisplaybreaks[2]
\DeclareMathSizes{9.35}{9.35}{7}{5}
\numberwithin{equation}{section}
\setlist{leftmargin=2em,itemsep=2pt,topsep=4pt,parsep=0pt}
\declaretheorem[name=Theorem,numberwithin=section]{theorem}
\declaretheorem[name=Lemma,sibling=theorem]{lemma}
\declaretheorem[name=Proposition,sibling=theorem]{proposition}
\declaretheorem[name=Corollary,sibling=theorem]{corollary}

\declaretheorem[name=Definition,sibling=theorem,style=definition]{definition}
\declaretheorem[name=Remark,sibling=theorem,style=remark]{remark}
\declaretheorem[name=Example,sibling=theorem,style=definition]{example}
\crefname{claim}{claim}{claims}\Crefname{claim}{Claim}{Claims}
\crefname{example}{example}{examples}\Crefname{example}{Example}{Examples}
\crefname{remark}{remark}{remarks}\Crefname{remark}{Remark}{Remarks}
\newcommand{\N}{\mathbb N}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}

\newcommand{\Qbar}{\overline{\mathbb Q}}
\newcommand{\ii}{\mathrm i}
\newcommand{\dd}{\mathrm d}
\newcommand{\eps}{\varepsilon}

\newcommand{\cD}{\mathcal D}

\DeclareMathOperator{\RePart}{Re}
\DeclareMathOperator{\ImPart}{Im}

\DeclareMathOperator{\trdeg}{trdeg}
\DeclareMathOperator{\ord}{ord}
\DeclareMathOperator{\sgn}{sgn}

\DeclareMathOperator{\dist}{dist}

\DeclareMathOperator{\spn}{span}

\DeclareMathOperator{\poly}{poly}
\DeclareMathOperator{\bits}{bits}

\fancypagestyle{qeg}{\fancyhf{}
\fancyhead[L]{\small\textcolor{ink}{\sffamily QEG II\enspace\textbar\enspace\leftmark}}
\fancyhead[R]{\small\textcolor{ink}{Kun He and Wenjie Jian}}
\fancyfoot[C]{\small\thepage}
}

\renewcommand{\subsectionmark}[1]{}

\newcommand{\linkentry}[2]{\hyperref[#1]{#2}\nobreak\hfill\pageref{#1}}
\begin{document}
\pdfbookmark[1]{Title and abstract}{front}
\pagestyle{qeg}

\thispagestyle{plain}
\begin{center}
{\sffamily\small\bfseries\color{sea}QUANTITATIVE EXPONENTIAL GEOMETRY\enspace II\par}
\vspace{1.25em}
{\fontsize{23}{27}\selectfont\bfseries\color{ink}
Sparse Real Roots, Power Predicates,\\[.15em]and Ordered Reachability\par}
\vspace{1.25em}
\begin{tabular*}{.83\linewidth}{@{\extracolsep{\fill}}cc@{}}
{\large Kun He} & {\large Wenjie Jian}\\[3pt]
{\small Renmin University of China} & {\small Beijing Institute of Technology}\\
{\small\href{mailto:hekun2023@ruc.edu.cn}{\texttt{hekun2023@ruc.edu.cn}}} &
{\small\href{mailto:1120233310@bit.edu.cn}{\texttt{1120233310@bit.edu.cn}}}
\end{tabular*}\par
\vspace{.9em}
{\small 26 December 2026}
\end{center}
\vspace{.45em}
\begin{abstract}
For each fixed bound on the number of terms, we give a deterministic
polynomial-time algorithm to count the real roots of a nonzero univariate
integer polynomial in a rational interval. Coefficients and exponents are
given in binary. We count with and without multiplicity and order the
roots of several polynomials, even when a rational number separating
two roots would require exponentially many bits. For each cluster we
determine the signs of a fixed list of rational polynomials in the
power sums of its zeros. The general proof
uses finite tables depending only on the term bound and gives no
procedure to generate all the tables from that bound.

We also decide the existential theory of the integers with addition,
order and predicates for the powers of any three integer bases greater
than one. Consider a real algebraic matrix diagonalizable over $\C$ whose
nonzero eigenvalue moduli generate a multiplicative group of rank
at most two. We decide whether a single starting point can visit
a given finite list of targets in order. The source and targets
are semialgebraic over the real algebraic numbers. These two
decidability results carry no running-time bound. Their proofs use
a bound on exponent differences in minimal vanishing sums of
algebraic powers. If the generators are independent modulo torsion and
the numbers of terms and generators are fixed, the bound is polynomial
in the degrees and logarithmic heights of the data.

\end{abstract}

\medskip
\noindent{\color{sea}\rule{\linewidth}{.5pt}}\par
\smallskip
\begingroup\small
\noindent\textbf{Version.}
This paper is an abridged revision of our 198-page preprint
\oldpaper~\cite{Full}. The main results and substantial parts of the proofs
appeared there. We have reorganized the arguments around three problems
and combined the local tests for counting and ordering roots.
\Cref{tab:versions} matches the main statements to the longer version.

\smallskip
\noindent\textbf{Proof inputs and AI use.}
We use the lifting theorems of \href{https://hexagonmath.org/2612.05839v1}{QEG~I}
\cite{HJ}. Their proofs establish computability of the exponents without
giving practical numerical bounds. GPT-6.3 Astra produced the core proof in the longer manuscript.
AI tools also assisted with drafting, revision and mathematical checks.
This preprint has not been formally verified.
\par\endgroup
\vfill
\noindent\begin{minipage}{\linewidth}
\small\sffamily
\textcolor{ink}{\bfseries Contents}\par\smallskip
\begin{minipage}[t]{.47\linewidth}\raggedright
\linkentry{sec:intro}{1\enspace Introduction}\par
\linkentry{sec:input}{2\enspace Lifting and separation}\par
\linkentry{sec:signs}{3\enspace Power sums and matrix powers}\par
\linkentry{sp:start}{4\enspace Counting sparse real roots}\par
\linkentry{sec:order}{5\enspace Discriminants and root order}
\end{minipage}\hfill
\begin{minipage}[t]{.47\linewidth}\raggedright
\linkentry{unit:section}{6\enspace Zero sums and affine lattices}\par
\linkentry{pow:section}{7\enspace Power predicates}\par
\linkentry{sec:retfinite}{8\enspace Ordered reachability}\par
\linkentry{sec:conclusion}{9\enspace Open questions}\par
\linkentry{tab:versions}{\phantom{9}\enspace Theorem concordance}
\end{minipage}
\end{minipage}
\clearpage

\section{Introduction}\label{sec:intro}

How much precision is needed to count real roots if the exponents
of the polynomial are written in binary? Consider the four-term
polynomials
\[
                 f_D^\pm(x)=(2x-1)^2\pm x^D,\qquad D>2 .
\]
At $x=1/2$ the two values differ by $2^{1-D}$. The input length
is only $O(\log D)$. A polynomial number of bits of absolute
precision in the final value can therefore leave even the sign in
doubt. Yet the first three terms cancel exactly, and the last term
settles the sign. The sign also controls the number of nearby
real roots. Put $h=2^{-D/2}$. For large $D$,
\[
    f_D^-(1/2\pm h)
       =2^{-D}\bigl(4-(1\pm 2h)^D\bigr)>0 .
\]
The function is negative at the centre and its second derivative is
positive throughout this interval. It has two simple roots there.
The plus sign gives none.

A related difficulty arises when a linear map is iterated. Two
contributions to a polynomial evaluated along the orbit may cancel
exactly at particular times. Even after those times have been
identified, the remaining terms can nearly cancel. An algorithm
that compares the growth rates alone can miss the sign. For several visiting
times the same starting point must realize all the visits.

We use simultaneous lifting on exponential graphs to address both
questions. A family of sufficiently small polynomial values can be
made zero by one small change of the arguments, under the projection
conditions of \Cref{sec:input}. Sometimes further equations prevent
any such change. This gives a lower bound for a nonzero value.
Sometimes an exact zero is possible, in which case we need information
about its integer relations. These two uses of lifting lead to different
algorithms.

\subsection{Three main results}

\paragraph{A. Sparse real roots.}
Fix $t\ge1$ and let
\[
          f(X)=\sum_{j=1}^n c_j X^{a_j},
          \quad n\le t,\quad c_j\in\Z,\quad a_j\in\N
\]
be nonzero. Charge each coefficient and each exponent its binary
length. In deterministic polynomial bit time we can count the
distinct real roots in any rational interval, including the whole
line, and compute their total multiplicity. We can also determine
the sign of $f$ at a rational point, with equality decided exactly
(\Cref{sp:main,sp:sign}). No root separation or genericity promise
is required.

This answers the two questions in Koiran \cite[\S5]{Koiran},
on a rational query for a trinomial and on worst-case real root
counting for a tetranomial. The latter is a useful entry point to the
proof. After a change of scale, a double root can have just one
remaining term in the perturbation, as in the opening example.
\Cref{sp:four,sp:five} give direct arguments for four and five
terms. For general fixed $t$, a cluster can contain several real
roots even when every rational separator has exponential bit length
(\Cref{sp:six}). We work with the whole cluster.

The order of quantifiers is important. For each fixed $t$ one
machine works for all input lengths. Its description can include
finite tables chosen by an ideal-generation argument. We give no
algorithm that constructs all these tables from $t$. The direct
four- and five-term counts avoid the tables but still use the
lifting bound. \Cref{disc:main,ord:table} give two further
applications, the sign of a toric discriminant and the ordered sign
table of a list of polynomials. The number of polynomials in the
list can vary.

\paragraph{B. Several power predicates.}
For an integer $b>1$, write $b^\N=\{1,b,b^2,\ldots\}$. There is
an algorithm to decide existential sentences of
\[
                  \langle\Z,0,1,+,<,2^\N,3^\N,5^\N\rangle .
\]
Here a predicate tests membership of a value in one set of powers.
This is the question of Nieuwveld \cite[p.~15]{Nieuwveld}. The
algorithm accepts any three integer bases greater than one. For a
longer list it applies when the bases are multiplicatively
independent or generate a group of rank at most two. A second
version over the real ordered field permits positive real algebraic
bases greater than one and integer powers in both directions
(\Cref{pow:main}). These are uniform decidability results. We give
no running-time bound for them.

For example, a system may ask for powers satisfying
$2^x<3^y<5^z<2^{x+1}$. The three gaps on the logarithmic scale
must then be positive and add up to $\log 2$. \Cref{pow:example}
shows how density in a plane settles the strict tests. An exact
equality such as $2^x+3^y=5^z$ requires a different argument.
A dense set need not contain even one point of a given hypersurface.

\paragraph{C. Ordered reachability.}
Let $M$ be a real algebraic matrix diagonalizable over $\C$.
Suppose the moduli of its nonzero eigenvalues generate a
multiplicative group of rank at most two. Given semialgebraic
sets $S,T_1,\ldots,T_m$ over the real algebraic numbers, we decide
whether
\[
       \exists x\in S\quad\exists\,0\le n_1<\cdots<n_m
       \quad\bigwedge_{j=1}^m M^{n_j}x\in T_j,\qquad n_j\in\N .
\]
The dimension, the number of targets and the number of rotation
phases are unrestricted. On a positive instance the procedure can
return an algebraic starting point and the visiting times. We obtain
additional cases at arbitrary modulus rank for short lists
(\Cref{ret:finite}).

In particular this handles the map on $\R^3$ that doubles the first
coordinate and rotates the last two through the angle with cosine
$3/5$ and sine $4/5$ while tripling their length. Taking equal
targets answers Goel's Question~8.1(2) \cite{Goel}. The crucial
issue is that the same integer variables control the relative
sizes and the rotations. Approximating them separately would not
supply a witness.

\subsection{How the proofs fit together}

\paragraph{The sparse argument.}
After splitting the real line into four open branches and three
exceptional points, we use logarithmic coordinates and a grid of
scales. On each relevant interval a low-frequency sum $q$ accounts
for all but a small tail. Divide $q$ by one exponential and
differentiate. The derivative has one fewer term. By induction
we can isolate its zeros and test the normalized sum at each
of these critical points. The induction gives complex isolation
before the next auxiliary value is tested.

Near a zero $\alpha$ of $q$, the tail amplitudes $e^{-\alpha E_i}$
can be treated as independent variables. The power sums of the
local zeros are holomorphic in these variables even when individual
zeros branch. A finite collection of polynomial signs in the power
sums gives the ordered multiplicities and positions relative to
$\alpha$. For a series with formal coefficients $P_\nu(A)$, the
ideal generated by $P_\nu(A)Z^\nu$ retains the monomial labels.
It gives a finite set of candidates for a first surviving term
after specialization. When two candidate weights are close,
we absorb a small offset and eliminate a weight. Only after
choosing this finite tree do we fix the frequency cutoff.

\paragraph{The arithmetic argument.}
For a sum of algebraic powers with no vanishing subsum,
\Cref{thm:relative} bounds the loss in size relative to its
largest term. Removing a smallest term of a minimal zero sum
therefore controls the range of the logarithmic magnitudes of all
the terms. We then apply the short relation in \Cref{unit:short}
to logarithms of the normalized powers. Its dependence on the
actual magnitude of the arguments gives the following bound
in \Cref{unit:main}. For
\[
       \sum_{i=0}^m c_i g^{u_i}=0,\qquad
       g^{u_i}=\prod_{j=1}^r g_j^{u_{ij}},\qquad u_0=0 ,
\]
with no proper nonempty zero subsum, nonzero algebraic coefficients,
and algebraic generators independent modulo torsion, one has
$\max_i\|u_i\|_\infty\le B^{C(r,m)}$. Here $B\ge2$ bounds the
individual degrees and logarithmic heights of all coefficients and
generators. The exponent is computable. Thus for fixed $r,m$ the
\emph{values} of the normalized exponents are polynomially bounded.

For arbitrary term counts we need a different bound to get
polynomial running time. When every exponent vector is a linear
combination of a fixed number of rows with small integer
coefficients, we control the diameter of a minimal block by
increasing the dimension of a rational span. For fixed numbers of
products and generators, with coefficients in a common effectively
presented number field, \Cref{laur:main} computes a polynomial-size
union of affine integer lattices describing the common zeros. The
number of integer parameters may grow.

\paragraph{From equalities to strict inequalities.}
For decidability alone, the simpler lattice description in
\Cref{unit:lattice} suffices. On each lattice we are left with
strict signs. We eliminate variables whose images are dense in a
suitable real subspace. In the remaining directions we use
\Cref{thm:relative} to justify discarding exponentially smaller
terms. The return argument in \Cref{sec:retfinite} has to make this
choice simultaneously in all target conditions. Its joint density
lemma is the step that permits arbitrary rotation phases at
modulus rank two.

\paragraph{Dependencies.}
The root-counting argument needs only the real-start affine
specialization of QEG~I. The arithmetic argument uses algebraic
shifts and the bound on short relations. QEG~I
\cite[\S2.3, Theorems~2.5--2.6 and \S6]{HJ} in turn uses
the low-complexity algebraic geometry and the finite-precision
comparison theorem of OpenAI \cite[\S7, Theorem~7.6, and \S10.1]{OAI}.
We use those results through QEG~I. In particular the reductions
in \Cref{pow:section,sec:retfinite} require computability across
dimensions, whereas the root-counting algorithm fixes the number
of terms first.

\section{Lifting and separation}\label{sec:input}

We use three consequences of QEG~I, all based on the same
projections of the exponential graph. The first makes affine equations exact, the second keeps
algebraic arguments fixed, and the third bounds an integer relation
at an exact solution.

\subsection{Conventions and algebraic computations}

Write $\N=\{0,1,\ldots\}$, use natural logarithms unless a base is
indicated, and take the maximum norm on tuples. Empty products are one
and an empty maximum of magnitudes is zero. We write $\Qbar$ for the
algebraic numbers in $\C$. Integers, including sparse exponents, are
in binary. A rational number is specified by a numerator and a positive
denominator. We use $\bits(n)$ for binary length, with one bit for zero
and a sign bit when needed. We charge an accuracy request for $p$ bits at its value.
For a requested prefix we charge the binary request and the
digits actually returned, as in \Cref{thm:digits}. Running times count bit operations and include
the cost of writing the answer. In a fixed-parameter assertion the
machine and its time polynomial may depend on the parameters fixed
in the statement.

An \emph{explicit} polynomial is given densely or as a list of
monomials with unary exponents. The \emph{sparse} input of
\Cref{sp:start,sec:order} allows binary exponents. The distinction
matters even for two terms. For algebraic parameters we use dense
minimal polynomials with rational isolating data specifying the
chosen embeddings. Equivalently we can give real and imaginary
parts separately. Standard arithmetic and approximation in this
encoding take polynomial time for a fixed number of operands
\cite[pp.~7--8]{OW}.

\begin{proposition}[Real quantifier elimination]\label{in:rcf}
In a fixed total number of real variables, a formula in dense
integer polynomial signs can be converted in polynomial bit time
to an equivalent quantifier-free formula. In arbitrary dimension
we use the effective procedure without a time bound \cite[Theorem~2.27]{Basu}.
\end{proposition}
For the first assertion see \cite[Theorem~2]{OW}. Count both free and quantified variables.
A fixed tuple of algebraic parameters can be specified by extra
variables satisfying their defining equations and isolating conditions.
This also works for degrees growing with the input. Clearing rational
denominators and expanding explicit polynomials in a fixed number
of variables have polynomial cost.

For $\beta$ in a number field $K$, let
\[
 h(\beta)=[K:\Q]^{-1}\sum_v [K_v:\Q_v]\log\max(1,|\beta|_v)
\]
be the absolute logarithmic height, using absolute values extending
the standard ones on $\Q$. We use
\[
 h(\beta\gamma)\le h(\beta)+h(\gamma),\qquad
 h(\beta+\gamma)\le h(\beta)+h(\gamma)+\log 2,\qquad
 h(\beta^k)=|k|h(\beta)\quad(\beta\ne0).
\]
The product formula gives $|\log|\beta||\le [K:\Q]h(\beta)$ at
each complex embedding when $\beta\ne0$. A \emph{budget-$X$ test},
$X\ge2$, is a nonzero polynomial of total degree at most $X$ with
coefficients of individual height at most $X$ in a common number
field of degree at most $X$. The field may vary with the test.

\subsection{Three consequences of simultaneous lifting}

In the notation of \cite[Definition~1.1]{HJ} we always take $d=0$.
For $s\ge1$, set
\[
 V_j(z)=e^{z_j}\prod_{\ell=1}^r a_\ell^{M_{j\ell}},
 \qquad w(z)=(z,V(z)),\qquad z\in\C^s .
\]
Here $a_\ell\in\Qbar^\times$ are in a common field of degree at most
$X$, of individual height at most $X$, and $M$ is integral with
$|M_{j\ell}|\le e^X$. Assume
$|z_j|,|V_j(z)|,|V_j(z)|^{-1}\le e^X$. The individual factors in a
shift need no separate modulus bound. A cover assigns to each
selection of $s$ among the $2s$ entries of $w$ one or more
budget-$X$ tests on that selection. All families used here are finite.

\begin{proposition}[Affine lifting {\cite[Corollary~1.3]{HJ}}]\label{in:affine}
For every $s$ there is an integer $b_s\ge8$ with the following
property. Let $r=0$, $z\in\R^s$, and take a cover by rational
affine forms with reduced numerators in absolute value and positive
denominators at most $e^X$. If every form has modulus at most
$e^{-X^{b_s}}$ at $w(z)$, then all the forms vanish at $w(z')$
for one $z'\in\C^s$ with $\|z'-z\|_\infty\le e^{-X^4}$.
\end{proposition}
\begin{proof}
A reduced fraction $a/b$ has height $\log\max(|a|,b)$ for $b>0$.
Use the cited corollary with $d=r=0$. Its displacement bound implies
the one stated here. We discard the integer relation it supplies.
\end{proof}

\begin{lemma}[Fixed algebraic arguments]\label{gap:freeze}
There is a computable integer $b=b(s,r)$ such that if every $z_j$
is algebraic of degree and height at most $X$ and $P$ is a budget-$X$
test on $V$, then
\[
   P(V(z))=0\qquad\text{or}\qquad |P(V(z))|>e^{-X^b}.
\]
\end{lemma}
\begin{proof}
Use \cite[Corollary~1.3]{HJ} with $d=0$ and the given shifts.
If the value is small, put $P$ on the all-exponential selection.
On every selection containing an argument, put $Z_j-z_j$ for
each visible argument. These linear tests are admissible individually.
On the all-argument selection they force every coordinate of the
common correction to stay fixed. Thus $P(V(z))$ is zero.
\end{proof}

\begin{lemma}[An integer relation at an exact solution]\label{unit:short}
Take $r=0$ and complex $z$. If every selection of $s$ entries of
$(z,\exp z)$ satisfies a budget-$X$ polynomial equation, then there
exists a nonzero $q\in\Z^s$ with
\begin{equation}\label{unit:onecol}
 q\cdot z=0,\qquad
 2+\|q\|_\infty\le\max(1,\|z\|_\infty)X^b ,
\end{equation}
where $b$ may be chosen computably in $s$.
\end{lemma}
\begin{proof}
In \cite[Theorem~1.2(i),(iv)]{HJ} take $d=r=0$ and $h=s$.
Fix $X$ and an admissible $b$. The exact equations qualify at every
precision $T\ge X^b$. For $p=s-1$ the bound on the logarithmic
length involves at most one scale, $\max(1,\|z\|_\infty)$, with an
empty product for $s=1$. Exponentiating gives the displayed bound
for a nonzero row annihilating the corrected point. Let $T$ tend to
infinity. The points converge to $z$ and the finite set of eligible
rows is independent of $T$. One row occurs along a subsequence.
\end{proof}

We also use the qualitative consequence
\begin{equation}\label{eq:sc}
 \trdeg_\Q\Q(z,\exp z)\ \ge\
 \dim_\Q\spn_\Q\{z_1,\ldots,z_s\}.
\end{equation}
Indeed, choose a rational basis subtuple of size $a>0$. If its graph
had transcendence degree less than $a$, every selection of $a$
coordinates would satisfy a nonzero rational polynomial equation.
Taking a common budget in \Cref{unit:short} contradicts independence.
This is the argument of \cite[Corollary~1.10]{HJ}.

\paragraph{Uniformity.}
The thresholds in \cite[Theorem~1.2 and Corollary~1.3]{HJ} are
total recursive functions of the dimensions. Their existence is
proved by proof search \cite[Lemma~2.1]{HJ}. This yields a single
machine when dimensions vary, as needed in
\Cref{pow:section,sec:retfinite}. It gives no useful numerical
exponents here. In fixed dimensions these integers can be built
into the algorithm. A separate finite-generation step in
\Cref{sp:series} is specific to sparse root counting and makes no
such uniformity assertion in the term bound.

\subsection{Relative separation after cancellation}\label{sec:sums}

Divide a sum by its largest term and try to bound the quotient away
from zero. Already $2^N-2^N+1$ rules out a lower bound of the form
$\exp(-\poly(\log N))$ for this quotient. To identify the correct
scale we first remove exact cancellations. The following formulation
also explains which part of the argument proves a transcendence
measure and which part yields a sign algorithm.

\begin{definition}\label{def:sumdata}
Let $m\ge1,r\ge0$. Let $c_i,a_j$ be nonzero algebraic numbers,
$\alpha_i$ algebraic, all of individual degree at most $D\ge1$
and logarithmic height at most $h\ge0$. For an integer matrix
$M\in\Z^{m\times r}$ put
\[
 w_i=c_i e^{\alpha_i}\prod_{j=1}^r a_j^{M_{ij}},
 \quad S=\sum_{i=1}^m w_i,\qquad
 B=2+D+h+\log(2+\max_{i,j}|M_{ij}|).
\]
An empty maximum in the last term is zero. For $S\ne0$ put
\[
 H_*(w)=\min\left\{\max_{i\in I}|w_i|:
    I\subseteq\{1,\ldots,m\},\ \sum_{i\in I}w_i=S\right\}.
\]
\end{definition}

\begin{theorem}[Relative separation after exact cancellations]\label{thm:relative}
There is a computable integer $C(m,r)$
such that, when $S\ne0$,
\[
       e^{-B^{C(m,r)}}H_*(w)<|S|\le mH_*(w).
\]
More precisely the lower bound holds with $H_*$ replaced by the
largest modulus in \emph{any} inclusion-minimal set $I$ representing $S$.
\end{theorem}
\begin{proof}
Such an $I$ has no nonempty zero subsum. Work only with its terms,
renumbered in decreasing order of modulus, and write $l=|I|$. Put
$\lambda_i=-\log |w_i/w_1|$. A prefix of length $j$ has normalized
coordinates
\[
 V_i=\exp(\alpha_i-\alpha_1)
       \frac{c_i}{c_1}\prod_{h'=1}^r a_{h'}^{M_{ih'}-M_{1h'}},
       \qquad 1\le i\le j .
\]
The unified list of shift bases consists of the $a$'s and the original
$c$'s. The extra exponents are differences of unit vectors. All
algebraic data lie in a field of degree at most $D^{2m+r}$. The
argument heights are at most $2h+\log2$, and the arguments have
modulus at most $2e^{Dh}$. A starting budget $R_1=B^{2m+r+4}$
thus suffices except possibly for the inverse moduli of the ratios.

Choose $b$ at least the exponents in \Cref{gap:freeze} for all prefix
sizes, with unused slots for shift bases padded by ones. Put
$R_{j+1}=R_j^b+2m$. Whenever $\lambda_j\le R_j$, all ratios in
the prefix and their inverses are admissible at budget $R_j$.
Its sum is nonzero, so its modulus exceeds $e^{-R_j^b}$. This starts
at $j=1$. If $j=l$, stop. If $\lambda_{j+1}\le R_{j+1}$, the next
prefix is admissible. Otherwise the tail has modulus at most
$m e^{-R_j^b-2m}<e^{-R_j^b}/2$, so we may again stop. It follows that
$|S/w_1|>e^{-R_m^b}/2$. The bound $R_j\le B^{A_j}$ holds with
$A_1=2m+r+4$ and $A_{j+1}=bA_j+1$. Take $C=bA_m+1$.
For a set attaining $H_*$ the upper bound follows by the triangle
inequality. Passing to an inclusion-minimal subset preserves its
minimum, proving both bounds.
\end{proof}

The exponent is independent of the degrees, heights and entries of
the exponent matrix. The normalization matters even for a single term
such as $e^{-N}$. In the sequel we usually take all $\alpha_i=0$.
The proof gives a particularly useful conclusion for any subsum
without an exact cancellation. Its size can be compared with the
largest of its own terms, even if the original sum had other terms
on a much larger scale.

\section{Power sums and matrix powers}\label{sec:signs}
An exponent written in binary can specify a number with exponentially
many digits. To evaluate a sign we keep a short mantissa and a binary
exponent, align only the terms that can affect the answer, and test
for exact cancellation before adding smaller terms.

\subsection{Numerical operations in the bit model}\label{sec:arithmetic}
All estimates below are absolute unless a relative error is specified.

\begin{lemma}[Elementary functions at binary precision]\label{lem:numerics}
For rational data with at most $K$ bits per component, the real
logarithm of a positive input and the complex logarithm off its cut
can be computed to error $2^{-p}$ in $\poly(K+p)$ bit time.
The same holds for $e^{a+\ii b}$ when $|a|\le K$ and $|b|\le2^K$.
For a nonzero number supplied by polynomial-time approximation,
known bounds $2^{-K}\le|z|\le2^K$ suffice for $\log|z|$ and
$z/|z|$. A continuous branch of the argument on a region separated
from its cut by $2^{-K}$ has the same approximation property.
\end{lemma}
\begin{proof}
Rescale a positive number by a power of two to put it in $[1,2]$.
For $v$ in this interval use
\[
 \log v=2\sum_{j\ge0}\frac{1}{2j+1}
           \left(\frac{v-1}{v+1}\right)^{2j+1}.
\]
The ratio inside the power is at most $1/3$. Use the same series
for $\log 2$. Square roots of positive rationals to prescribed
absolute accuracy follow by bisection. For a complex rational,
use the signs and the larger component to reduce the argument to
an arctangent on $[-1,1]$. Halving the angle once replaces $x$ by
$x/(1+\sqrt{1+x^2})$, of modulus at most $\sqrt2-1$, so its Taylor
series converges geometrically. This also computes $\pi=4\arctan 1$.
When working from approximations, use the norm lower bound to
choose a component of size at least $|z|/3$, and the cut clearance
to choose an argument chart. The derivatives of normalization and
of the logarithm are bounded there by $O(2^K)$.

For the real exponential use the series up to order $N=O(K+p+1)$,
since the remainder is bounded by $e^K K^{N+1}/(N+1)!$.
To evaluate $e^{\ii b}$ first divide $b$ by $2^{K+1}$. Use the same
series in the unit disc and square $K+1$ times. At each squaring
the error is at most three times the previous error plus rounding,
provided the previous error is below one. Thus $O(K+1)$ extra bits
suffice, including the final multiplication by $e^a$. Truncating
all approximants to dyadics of the indicated precision keeps all
integer operations polynomial. The derivative bounds also cover
inputs given by sufficiently fine rational approximations.
\end{proof}

\begin{lemma}[Binary powering with a separate scale]\label{lem:float}
Let $c,\alpha\ne0$ have polynomial-time approximations and
$2^{-K}\le |c|,|\alpha|\le2^K$. Given $0\le n<2^K$, one can compute
a pair $(e,v)$ with $e\in\Z$, $v$ dyadic complex,
$1\le|v|<2$, such that
\[
       |2^e v-c\alpha^n|\le2^{-p}|c\alpha^n|
\]
in time polynomial in $K+p$ and the input length.
\end{lemma}
\begin{proof}
Normalize a dyadic number by comparing the squared modulus with
powers of four. Round its normalized components to $t+2$ binary
places and normalize once more, exactly, if needed. The relative
rounding error is at most $2^{-t}$. Binary powering and the final
multiplication require at most $J=2K+3$ products. With
$t=p+2J+8$, first approximate the inputs absolutely to
$2^{-K-t-2}$ and round as above. The initial relative errors are
at most $2^{1-t}$. At one multiplication errors at most
$\delta\in[2^{1-t},1/4]$ become at most
$2\delta+\delta^2+(1+\delta)^2 2^{-t}<4\delta$. Iterating
gives the asserted accuracy. The magnitude of a scale exponent
at most doubles and increases by a constant at each product,
so its bit length is $O(K+J)$. All products of exact mantissas
before rounding have $O(t)$ bits. The case $n=0$ uses the exact
factor one.
\end{proof}

\begin{theorem}[Sign of a bounded number of powers]\label{sign:powers}
Fix $m$. Let $S=\sum_{i=1}^l c_i\alpha_i^{n_i}$
be real, with $l\le m$, $0\le n_i<2^K$, all factors nonzero algebraic
in one field of degree at most $K$, of heights at most $K$, and
with moduli and inverse moduli at most $2^K$. Suppose $K$ is
a polynomially bounded integer given or computable in polynomial time, and that
the factors are approximable to $p$ bits in polynomial time.
There is a deterministic polynomial bit algorithm returning $\sgn S$,
including at zero. Equal moduli, dependencies, repeated bases and
exactly vanishing proper subsums are allowed.
\end{theorem}
\begin{proof}
The empty list returns zero. For each $T_i=c_i\alpha_i^{n_i}$
obtain the scale exponent $e_i$ by \Cref{lem:float} with $p=2$.
Then $2^{e_i-1}<|T_i|<2^{e_i+2}$. Sort by decreasing $e_i$ and
work with the first remaining entry. Use
\[
 X_1=K+5+\max_i\bits(|e_i|),\qquad
 V_i=2^{-e_1}T_i,\qquad \Delta_i=e_1-e_i .
\]
The common normalization is positive and
$2^{-\Delta_i-1}<|V_i|<2^{-\Delta_i+2}$.
A prefix through index $j$ is admissible with any integer
$X_j\ge\max(X_1,\Delta_j+2)$. Take zero arguments, and shift bases
$c_i,\alpha_i,2$ with exponents $1,n_i,-e_1$ in the corresponding
row. Use $b$ at least the exponents from \Cref{gap:freeze} for all these dimensions.
For $H_j=2X_j^b$ and $q_j=2^{-H_j}$,
\[
             S_j=\sum_{i\le j}V_i=0
        \quad\text{or}\quad |S_j|>q_j.
\]
Let $A=\lceil\log_2(4m)\rceil$. If a next entry exists and
$\Delta_{j+1}<H_j+A+3$, enlarge the prefix with
$X_{j+1}=H_j+A+5$. Otherwise stop expanding. At this point
\[
              \sum_{i>j}|V_i|<m2^{-H_j-A-1}\le q_j/8 .
\]
Recompute each included term to relative error less than
$q_j/(32m)$, keeping the original normalization. Their absolute
errors sum to less than $q_j/8$, and their scale exponents can
be aligned with a polynomial number of bits because
$\Delta_i\le X_j$. If the approximate prefix modulus is below
$q_j/2$, the prefix is exactly zero. Delete it and restart with
the original starting budget. If the modulus is above that
threshold, the remaining normalized total has modulus greater than
$7q_j/8$. The full remaining sum is real, even though its prefix
need not be. Its sign is the sign of the computed real part of
the prefix. There is no equality case at the numerical threshold.
Each run expands at most $m-1$ times and there are at most $m$
restarts. All demanded precisions are therefore polynomial.
\end{proof}

The proof gives a usable substitute for the minimization defining
$H_*$. It discards only blocks certified to sum to zero.
The usual comparison of two positive rational power products of
bounded length has a polynomial bit algorithm based on logarithmic forms
\cite[Proposition~3.7(2)]{ESY}. Here the challenge is a signed sum.

\subsection{Spectral data for an integer recurrence}\label{sec:digits}
Write the input as
\begin{equation}\label{eq:rec}
 u_{j+d}=\sum_{i=0}^{d-1}c_i u_{j+i}\qquad(j\ge0),
 \qquad c_i,u_0,\ldots,u_{d-1}\in\Z .
\end{equation}
There is no assumption of minimality, simplicity, or a nonzero
trailing coefficient. The representation, including the index $n$,
has total length $L$.

\begin{lemma}\label{lem:spectral}
In fixed order one can produce a representation of $u_n$ meeting
the hypotheses of \Cref{sign:powers}, with at most $d$ powers,
in deterministic polynomial bit time.
\end{lemma}
\begin{proof}
Read the initial table when $n<d$. Otherwise let
$\chi(x)=x^d-\sum_{i<d}c_ix^i$, $Q(z)=z^d\chi(1/z)$.
Then $P(z)=Q(z)\sum_{j\ge0}u_jz^j$ has degree less than $d$.
If $Q=1$, the answer is zero. Write
$Q(z)=\prod_i(1-\lambda_i z)^{m_i}$ over the distinct nonzero
roots of $\chi$. In the splitting field,
\[
 P=AQ+\sum_i\sum_{h=1}^{m_i} B_{ih}\frac{Q}{(1-\lambda_i z)^h},
                 \qquad \deg A<d-\deg Q.
\]
The indicated proper terms are independent by successive lowest
orders at each $1/\lambda_i$. Together with the columns for the
polynomial part they form a square invertible system. For $n\ge d$
this gives
\[
 u_n=\sum_i b_i\lambda_i^n,\qquad
 b_i=\sum_{h=1}^{m_i} B_{ih}\binom{n+h-1}{h-1}.
\]
In fact the same expression is valid beyond the multiplicity of
zero, inclusive. All binomials involve boundedly many integer
operations on $O_d(L)$ bits.

Here are explicit precision checks. The roots are algebraic integers
of modulus at most $R=2+\sum |c_i|$ and lie in a field of degree
at most $d!$. A nonzero integer polynomial expression in these roots
whose conjugates have modulus at most $2^a$ has modulus at least
$2^{-d!a}$ by the field norm. In particular the different roots
are separated by $\delta=2^{-d!\lceil\log_2(2R)\rceil}$.

For clarity, one can label and approximate all these roots without
an algebraic factoring oracle. Subdivide the square $[-R,R]^2$ into
four congruent squares recursively. For a polynomial $G$ of degree
$g\ge1$ dividing $\chi$, retain a square of side $a$ and centre
$c$ only if, writing $|x+\ii y|_\Box=\max(|x|,|y|)$,
\[
       |G(c)|_\Box\le 2\sum_{j=1}^{g}|G^{(j)}(c)/j!|_\Box a^j .
\]
Taylor's formula retains every square meeting a root. If every root
were farther than $16ga$, expansion of $G(c+z)/G(c)$ as a product
of $g$ linear factors would bound the right side by
$2|G(c)|((1+1/(16g))^g-1)<|G(c)|/2$. Thus only $O_d(1)$
squares survive per level. When $16da<\delta/16$ the centres
split uniquely into groups at distance threshold $\delta/2$.
Continue to the desired absolute precision and match by these
groups. The same operation on the nonconstant successive gcds of
$\chi,\chi',\ldots$ determines multiplicities. Degrees are fixed,
and a depth $O_d(L+p)$ suffices for $p$ bits. All tests use rational
arithmetic with polynomial operand lengths.

Cramer's rule expresses each $b_i$ as $U/V$ with $U,V$ integer
polynomial expressions of bounded degree in the roots, of polynomial
coefficient bit length. From the coefficient sums and $R+1$ compute
an integer $a=\poly_d(L)$ bounding binary logarithms of the moduli
of all these expressions and their first derivatives on that
polydisc. Use the norm bound with $\eta=2^{-d!a}$. Evaluation to
absolute error $\eta/4$ identifies zero numerators. For nonzero
ratios, moduli and inverse moduli are at most $2^a/\eta$, and
heights are at most $2a\log 2$ since the numerator and denominator
are algebraic integers. For errors $\epsilon<\eta/4$ in each
argument of the quotient, the error in $U/V$ is at most
$4\epsilon\,2^a/\eta^2$. The derivative bounds give the required
input accuracies with polynomially many guard bits. Increasing $a$
to cover the roots as well, we may use $K=L+2+d!+(d!+3)a$.
\end{proof}

\subsection{Two questions with binary input}
\begin{theorem}[Signs, lengths and prefixes]\label{thm:digits}
For every fixed order bound, there is a
deterministic algorithm which, given \eqref{eq:rec}, $n\in\N$,
an integer radix $b\ge2$ and $p\in\N$, returns
\begin{enumerate}[label=(\roman*)]
\item $\sgn u_n$,
\item the number $\ell$ of digits of $|u_n|$ in radix $b$, in binary,
\item its first $\min(p,\ell)$ digits, most significant first.
\end{enumerate}
Zero has one digit, $0$. The bit cost is polynomial in
$L+\bits(b)+\bits(p)+\min(p,\ell)\lceil\log_2 b\rceil$.
For fixed matrix dimension, deciding $f(M^n)\ge0$ for an integer
matrix and an integer linear functional also takes deterministic
polynomial bit time, with binary data throughout.
\end{theorem}
\begin{proof}
Apply \Cref{lem:spectral,sign:powers}. If the value is nonzero,
let $\epsilon$ be the sign obtained. The predicate
\[
          |u_n|\ge q b^k\quad(q,k\in\N)
\]
is a sign test on $\epsilon u_n-q b^k$ with at most one additional
term. The zero case of the test goes to the affirmative side.
The budget in \Cref{lem:spectral} increases by a polynomial in
the bit lengths of $q,b,k$. For the companion matrix $C$ take
$B=\max(2,\|C\|_\infty,\max_{j<d}|u_j|)$, using the maximum
absolute row sum on matrices. The state vector bound gives
$|u_n|< b^{1+(n+1)\bits(B)}$. With $q=1$, binary search below this
exponent finds $\ell-1$ in polynomially many comparisons, even
when $\ell$ itself is exponentially large. For $h=\min(p,\ell)>0$,
binary search for the largest $q<b^h$ satisfying the predicate
with $k=\ell-h$. It has exactly $h$ digits and is the desired
prefix. Its conversion by repeated division is polynomial in the
stated cost. The cases $h=0$ and $u_n=0$ are immediate.

For the matrix assertion, Cayley--Hamilton gives a recurrence of
order at most the dimension, and the first terms are obtained by
boundedly many matrix products. Conversely $u_n$ is a linear function
of the entries of $C^n$, with the initial vector incorporated in the
functional. Two nonnegativity tests suffice for a three-way sign.
\end{proof}

For positive terms the length conclusion answers Problem~24 of
Hirvensalo, Karhum\"aki and Rabinovich \cite[pp.~233, 242, 252]{HKR}.
For each order bound we allow the recurrence and radix to vary.
Problem~25 asks for one digit in the middle. Even writing all
preceding digits can require time exponential in $\bits(n)$.
Galby, Ouaknine and Worrell \cite[p.~330 and footnote 3]{GOW}
asked about higher dimensions for \textsc{PosMatPow}, having treated
dimension two and dimension three with unary encoding of the matrix
in dimension three. The theorem addresses every fixed dimension.

For example choose a positive integer $a$ with $2^a>2B$ for the companion bound
in the proof. The positive sequence $v_n=2^{a(n+1)}+u_n$ has
order at most $d+1$ and
\[
       \lfloor\log_2 v_n\rfloor
          =a(n+1)-\mathbf 1_{\{u_n<0\}} .
\]
Indeed $|u_n|<2^{a(n+1)-1}$, so the two possible lengths distinguish
the sign predicate even with an exponentially dominant positive term.

There is a related distinction between recognizing a zero and
finding the sign of a nonzero term. Bacik, Karimov, Majumdar, Ouaknine
and Worrell \cite[Theorems~3 and 4]{Bacik} give algorithms for the
full zero set and for testing an individual index. In particular,
their full zero-set algorithm is fixed-parameter tractable in the
number of distinct nonzero characteristic roots, allowing arbitrary
multiplicities. Here we use signs at specified indices, with the
order fixed, to recover the digit prefix.

\section{Counting sparse real roots}\label{sp:start}

For a real polynomial with a small number of monomials, the number of real
roots can be small even when two of them agree to an enormous number of
decimal places. Suppose we know that a disc about a real point contains
exactly two roots, counted with multiplicity. Does it contain a conjugate
pair, a double real root, or two distinct real roots? In the last case,
are they on the same side of the centre? These questions suffice to
illustrate the distinction between counting complex roots in a disc
and comparing real roots with a given number. We shall answer their
analogues for discs containing any bounded number of roots.

The only lifting input throughout this section is \Cref{in:affine}.
The starting tuple is real and the correction may be complex.
We use rational affine forms on the prescribed projections.

\subsection{Counting and sign queries}

Write the input, after collecting equal exponents and deleting zero
coefficients, as
\begin{equation}\label{sp:input}
 f(x)=\sum_{i=1}^n c_i x^{a_i},\qquad
 0\le a_1<\cdots<a_n,\qquad a_i\in\Z,\quad
 c_i\in\Z\setminus\{0\},\quad n\le t .
\end{equation}
All integers, including the exponents and the numerators and positive
denominators of rational parameters, are given in binary. An empty sum
is identified separately as the zero polynomial. The input size $L$
includes the query data specified in each problem. Time is worst-case
deterministic bit time.

\begin{theorem}[Counting by multiplicity and sign]\label{sp:main}
For every fixed $t\ge1$, there is
a polynomial-time algorithm for the following problem. Given a nonzero
$f$ as in \eqref{sp:input} and an interval $I$, compute in binary both
the number of distinct real roots in $I$ and their total multiplicity.
The endpoints may be rational or infinite, either finite endpoint may
be included or excluded, and equal endpoints are allowed. In particular
one may take $I=\R$.

More precisely, for each $1\le j<t$ the algorithm counts separately the
distinct positive and negative roots in $I$ of multiplicity exactly $j$.
This accounts for every nonzero real root in $I$. The algorithm also
reports the presence and multiplicity of the root at zero in $I$.
\end{theorem}

The quantifiers are
\[
  \forall t\ge1\quad \exists M_t,\ p_t\quad
  \forall(f,I)\qquad \operatorname{time}_{M_t}(f,I)\le p_t(L),
\]
where $M_t$ is a single Turing machine for all such inputs and $p_t$
is a polynomial. A finite list of polynomials used by $M_t$ may depend
on $t$. It is independent of the input length, coefficients, exponents
and interval. The proof gives no stopping criterion for generating all
the lists from $t$. We return to this issue in \Cref{sp:nonuniform}.
The algorithm will also give correctly rounded values of individual
roots by rank (\Cref{sp:round}).

Koiran \cite[\S5]{Koiran} asked for polynomial-time sign determination
at a rational point for trinomials and worst-case polynomial-time real
root counting for tetranomials. \Cref{sp:main} answers the second
question, and \Cref{sp:sign} below answers the first. Bastani, Hillar, Popov and Rojas
\cite[Theorem~1.4 and \S3.4]{Bastani} state a probability-one guarantee for
tetranomials under their stable log-uniform model, treating positive and negative roots separately. Jindal and Sagraloff
\cite[Definition~1 and Theorems~3--4]{JSparse} compute a covering of
all real roots by disjoint discs with complex root counts. Their
isolation bound for simple real roots involves the separation of
distinct complex roots. A disc in a covering may contain only nonreal
roots. We need a way of resolving the real count within a disc, even
in the presence of multiplicities.

\paragraph{Plan of the proof.}
On a suitable scale in logarithmic coordinates, the polynomial is a
sum of a part $q$ of bounded frequencies and a very small tail. The
first task is to isolate the real zeros of $q$ and evaluate auxiliary
expressions there. This step uses arithmetic. The second task is to
count the real zeros of the full sum near each such zero. At four and
five terms elementary calculus suffices (\Cref{sp:small}). In general
we allow the amplitudes of the tail terms to vary independently and
compute power sums of the resulting local zeros as analytic functions
of the amplitudes. Newton identities and real elimination reduce the ordered root list
to finitely many sign tests on these functions. The difficult
case occurs when the lowest-order terms of a test cancel. We show that
finitely many coefficients suffice, provided we allow a change of
variables that reduces the number of independent exponential weights.

\subsubsection{Two equations on an exponential curve}\label{sp:transfer}

We write a rational exponential sum as
\[
 g(y)=\sum_{\ell=1}^k b_\ell e^{\lambda_\ell y},\qquad
 b_\ell,\lambda_\ell\in\Q .
\]
We collect equal frequencies, absorb frequency zero into the constant
term when convenient, and allow the zero sum in auxiliary evaluations.
Here and below a budget $R\ge2$ is an integer, charged by value.
The bit lengths of all rational data are at most $R$. The sum is
called \emph{low frequency at budget $R$} if in addition
$|\lambda_\ell|\le R$ for all $\ell$. This last condition will often
fail for a sparse polynomial in logarithmic coordinates. The first
lemma requires a bound only on the products $\lambda_\ell\alpha$.

All term bounds in the next three results are fixed. Polynomials
denoted by $\poly$ may depend on these bounds and on the corresponding
fixed exponents in \Cref{in:affine}. We may enlarge any
polynomial upper bound to an increasing polynomial with nonnegative
integer coefficients. In a lower bound $2^{-\poly(R)}$ we use the
same convention for the exponent.

\begin{lemma}[An auxiliary value at an isolated zero]\label{sp:aux}
Let $g,h$ be rational exponential sums of budget $R$ in bit length,
with $g$ nonzero. Let $\alpha\in\R$ satisfy $g(\alpha)=0$ and
$|\mu\alpha|\le R$ for every frequency $\mu$ of either sum. Suppose
$g$ has no other complex zero in $|y-\alpha|\le 2^{-A}$, where
$A\ge0$ is an integer. Then
\[
 h(\alpha)=0\qquad\text{or}\qquad |h(\alpha)|>2^{-P(R+A)}
\]
for a fixed polynomial $P$.
\end{lemma}
\begin{proof}
Let $\mu_1,\ldots,\mu_s$ be the distinct nonzero frequencies occurring
in the two sums. There is at least one since $g$ has a zero. Write
$g=G(V)$ and $h=H(V)$ with $V_i=e^{\mu_i y}$ and $G,H$ rational
affine forms. If $H$ is a scalar multiple of $G$, the value is zero.
Otherwise write $g_i,h_i$ for the coefficients of $V_i$ in $G,H$.
The pair $(g_i,h_i)$ is never $(0,0)$.

Set $z_i=\mu_i\alpha$. We construct a family of tests on the
$s$-coordinate projections of $(Z,V)$, evaluated at $(z,e^z)$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item On the projection containing all $V_i$, use both $G$ and $H$.
\item A projection with just one additive coordinate omits exactly
one $V_i$. Use $h_iG-g_iH$, which is independent of $V_i$.
Linear independence makes this a nonzero form. Its value is
$-g_i h(\alpha)$.
\item If two or more additive coordinates are visible, use
$\mu_i Z_j-\mu_j Z_i$ for a visible pair $i\ne j$.
On the all-additive projection include all these proportionality
relations.
\end{enumerate}
For $s=1$ the form in (ii) is a nonzero rational constant with bit
length $O(R)$, and $g_1\ne0$. This gives the assertion directly.

For $s\ge2$ all coefficients have bit length $O(R)$, and the
relations in (iii) already vanish. Choose $X$ a sufficiently large
fixed power of $R+A+2$ to meet the size and height conditions and to
ensure $2^{O(R)}e^{-X^4}<2^{-A}$, where the factor bounds
$|\mu_1|^{-1}$. A large enough $P$ makes
$|h(\alpha)|\le2^{-P(R+A)}$ imply that every test has modulus at most
$e^{-X^{b_s}}$, including the multipliers in (ii). By
\Cref{in:affine}, all forms vanish at one corrected point.
The additive equations give $z'_i=\mu_i\alpha'$ for some
$\alpha'\in\C$, and
\[
 |\alpha'-\alpha|\le |\mu_1|^{-1}e^{-X^4}<2^{-A}.
\]
Both $g$ and $h$ vanish at $\alpha'$. Complex isolation forces
$\alpha'=\alpha$.
\end{proof}

\begin{lemma}[Two elementary sign tests]\label{sp:basic}
In either of the following cases the indicated value is zero or has
modulus greater than $2^{-P(R)}$ for a fixed polynomial $P$. Its sign
can be determined in time $\poly(R)$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item The value is $g(y)$ for a low-frequency sum at budget $R$ and
a rational $y\in[0,2]$ of bit length at most $R$.
\item The value is $\sum_i b_i x^{v_i}$ with $x>0$ rational,
$b_i\in\Q$, $v_i\in\Z$, all of bit length at most $R$, and
$|v_i\log x|\le R$ for every $i$.
\end{enumerate}
\end{lemma}
\begin{proof}
In (i) use the rational arguments $z_i=\lambda_i y$ as additive
coordinates. If the sum has nonzero frequencies, put its affine form
on the all-exponential projection and put every visible equation
$Z_i-z_i=0$ on each remaining projection. This family fixes all
coordinates. The arguments have modulus at most $2R$ and bit length
$O(R)$, so at a sufficiently large constant multiple of $R$ as
lifting budget, a sufficiently small value must vanish. Constant
sums are treated directly. In (ii) apply \Cref{sp:aux} with
\[
 \alpha=\log x,\qquad g(y)=e^y-x,\qquad h(y)=\sum_i b_i e^{v_i y}.
\]
We have $|\log x|\le R$ and the other complex zeros of $g$ differ
from $\alpha$ by nonzero multiples of $2\pi\ii$. Thus $A=0$ suffices.
This is how a rational base enters the argument without any shift
in \Cref{in:affine}.

For the bit cost, write $x=2^a u$, $1\le u<2$, $|a|\le R+1$. For
$u$ and for $2$ use the expansion
\[
 \log u=2\sum_{j\ge0}\frac{z^{2j+1}}{2j+1},
 \qquad z=\frac{u-1}{u+1},\quad |z|\le1/3 .
\]
A geometric tail estimate gives $p$ bits of absolute accuracy in
$\poly(R+p)$ bit time. Multiplication by an integer $v_i$ costs
$O(R)$ extra bits of precision. For rational $w$ of modulus at most
$K$ the error of truncating $e^w$ before degree $n$ is at most
$e^K K^n/n!$. Since $n!\ge(n/e)^n$, $O(K+p+1)$ terms suffice.
The rational partial sums have polynomial bit length, even if the
denominators of the separate terms are simply multiplied. For an
inexact argument use the derivative bound $e^{K+1}$ on its unit
neighbourhood. Here $K=O(R+1)$ and the coefficients have modulus
at most $2^{O(R)}$. Thus we can obtain error less than one quarter
of the gap and compare the modulus of the approximation with half
the gap. Outside that threshold its sign is correct.
\end{proof}

\subsubsection{Evaluating at a rational point}\label{sp:signsection}

From \Cref{sign:powers} one can simply take
the same rational base in every term. We give a separate proof to
recover this conclusion from the rational affine lifting statement
\Cref{in:affine} alone.

\begin{theorem}[Sign at a rational point]\label{sp:sign}
For each fixed $t$, one can compute
$\sgn f(x)$, including equality to zero, for \eqref{sp:input} and any
rational $x$ in time polynomial in their total bit length.
\end{theorem}
\begin{proof}
Check the constant term at zero. For $x<0$, include the parity signs
in the coefficients and use $|x|$. At $|x|=1$ sum the resulting
coefficients. Otherwise order the powers for the now positive $x$
by decreasing magnitude, using just the exponents and the comparison
of $x$ with $1$. Enlarge $L$ by a fixed factor so that
$\sum_i|c_i|\le 2^L$ and all exponent differences have bit length
at most $L$.

At any stage let $a$ be the first remaining exponent. Divide the
remaining sum by the positive $x^a$ and admit an initial block of terms
for which
\[
 -R\le (a_i-a)\log x\le0 .
\]
Start with the first term and $R=2L+4$. By \Cref{sp:basic}(ii)
we know the sign of the normalized block sum. If it vanishes, delete
the entire block and restart with the original budget, returning zero
if no terms remain. If it is nonzero and exhausts the sum, return its
sign.

Otherwise let $P$ give the gap in \Cref{sp:basic}(ii). Approximate
$\ell=(a_{\rm next}-a)\log x$ with absolute error below $1/4$.
If this approximation is less than $-P(R)-2L-4$, the remaining
normalized tail has modulus at most
\[
 2^L e^{-P(R)-2L-3}<2^{-P(R)-1}.
\]
The block determines the sign. In the other case admit the next term
and use $R+P(R)+2L+6$ as the new budget. The logarithm approximation
requires just $O(L+1)$ bits beyond constant accuracy, even if
$|\ell|$ is large. Each extension admits a new term and each restart
discards at least one. The number of polynomial compositions is
bounded in terms of $t$.
\end{proof}

Boniface, Deng and Rojas \cite[Corollary~1.4]{BDR} studied
sign determination for trinomials under a conditioning restriction.
There is no such restriction in \Cref{sp:sign}. For example, the
positive zero of $x^D+2x-1$ lies less than $2^{-D-1}$ to the left
of $1/2$ for $D\ge 2$, by the mean value theorem. A coarse
approximation to that zero might not settle the comparison,
whereas the value at $1/2$ is exactly $2^{-D}$.

\subsection{Low frequencies and critical values}\label{sp:lowsec}

The auxiliary test in \Cref{sp:aux} required a complex isolation
radius. For low frequencies we can bootstrap such a radius from an
estimate for the first nonzero derivative. To avoid circularity we
obtain the requisite critical values one level earlier in an induction
on the number of terms.

\begin{theorem}[Low-frequency isolation and evaluation]\label{sp:low}
Fix $k,\ell\ge1$ and let $J=[0,1]$ or $[1,2]$. Let $g$ be a nonzero
low-frequency sum at budget $R$ with at most $k$ terms, and let
$Z_J(g)$ be its real zero set in $J$. The following assertions hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item On any real interval the total multiplicity is at most $k-1$.
In $J$ the distance between distinct zeros, the distance from a zero
to either endpoint different from it, and the modulus of the first
nonzero derivative at each zero are all at least $2^{-\poly_k(R)}$.
\item For $0<r\le1$ and $y\in J$,
\begin{equation}\label{sp:away}
 \dist(y,Z_J(g))\ge r
 \quad\Longrightarrow\quad
 |g(y)|\ge 2^{-\poly_k(R+\lceil\log_2(2/r)\rceil)} .
\end{equation}
Distance to the empty set is infinite.
\item For any low-frequency sum $h$ at the same budget with at most
$\ell$ terms and any $\alpha\in Z_J(g)$, either $h(\alpha)=0$ or
$|h(\alpha)|\ge2^{-\poly_{k,\ell}(R)}$.
\item In time $\poly_{k,\ell}(R+p)$ one can compute pairwise disjoint
closed rational isolating intervals of width at most $2^{-p}$ for
all these zeros, marking any endpoint zeros. For each zero the
algorithm returns its multiplicity, the sign of its first nonzero
derivative and the sign of $h$ there.
\end{enumerate}
\end{theorem}
\begin{proof}
With $k$ distinct frequencies, the first $k$ derivatives starting at
order zero cannot all vanish at a point. The corresponding Vandermonde
matrix is invertible and the vector of summands is nonzero. In the
complex unit neighbourhood of $J$ each fixed-order derivative is
bounded by $2^{\poly_k(R)}$, by termwise estimation.

\emph{From (i) to (iii).} Suppose that $\alpha$ has multiplicity $m$,
$|g^{(m)}(\alpha)/m!|\ge 2^{-B}$ and the bound on $|g^{(m+1)}|$ is
$2^C$. Taylor's formula along a complex segment gives, for $|z|\le1$,
\[
 \left|g(\alpha+z)-\frac{g^{(m)}(\alpha)}{m!}z^m\right|
 \le 2^C |z|^{m+1}.
\]
Thus no other complex zero is within $2^{-B-C-2}$ of $\alpha$.
After (i) we can take $B,C$ polynomial in $R$.
\Cref{sp:aux} now gives (iii) since $|\mu\alpha|\le 2R$ for
every frequency in $g,h$. Given a way of refining $\alpha$, the bound
on $|h'|$ and the calculation in \Cref{sp:basic} give the sign of
$h(\alpha)$ with polynomially many bits. In the inductive step below
we first use this argument only for a sum with fewer terms.

\emph{Critical points.} A single term has no zero and modulus at least
$2^{-R}e^{-2R}$ on $J$. For the induction take $k$ to be the actual
number of terms, order the frequencies increasingly, and set
\[
 u(y)=e^{-\lambda_1 y}g(y),\qquad
 D(y)=u'(y)=\sum_{i=2}^k b_i(\lambda_i-\lambda_1)
                   e^{(\lambda_i-\lambda_1)y}.
\]
The budget increases by at most a constant factor. For any finite
ordered list of distinct zeros of $u$, the derivative has the
multiplicity of each zero reduced by one and a further zero between
each consecutive pair. Induction gives the total multiplicity bound,
independently of the interval.

Apply all four assertions to $D$, allowing any fixed number of terms
in its auxiliary test. Take as division points the endpoints of $J$
and the interior zeros of $D$. At the zeros of $D$ test $u$ by the
induction hypothesis, and at the other endpoints use \Cref{sp:basic}(i).
Let $\eta=2^{-\poly_k(R)}$ be a common lower bound for the moduli of
the nonzero values at the division points. Set $M\ge1$ to be a bound
of the form $2^{\poly_k(R)}$ for $|D|$.

On each open piece $u$ is strictly monotone. If a division point is
a zero of $u$ and a zero of order $j$ of $D$, its order in $u$ is
$j+1$, with $u^{(j+1)}=D^{(j)}$. A simple endpoint zero has derivative
covered by \Cref{sp:basic}(i). Within an open piece there is a zero
precisely for strictly opposite endpoint signs. It is simple, unique,
and at distance at least $\eta/M$ from both ends by the mean value
theorem. Together with the separation of division points this proves
the distance assertions. Applying (ii) for $D$ at such a simple zero
with distance $\eta/M$ gives the missing first-derivative bound.

\emph{Away from the zeros.} On a closed monotone piece without zeros,
$|u|\ge\eta$. Otherwise let $\xi$ be its zero and take $y$ in that
piece at distance at least $r$ from $\xi$. On the segment of length
$r$ from $\xi$ towards $y$, the middle half has distance at least
$r/4$ from both ends of the piece, hence also from every zero of $D$
in $J$. Integrating $|D|$ on this middle half, using its constant
sign in the open piece and (ii) for $D$, gives
\[
 |u(y)|\ge \frac r2\,
 2^{-\poly_{k-1}(O_k(R)+\lceil\log_2(8/r)\rceil)} .
\]
This argument includes a zero at either end. Multiplication by
$e^{\lambda_1 y}$ scales the first nonzero derivative at a root by
that same positive factor. The factor and its reciprocal are bounded
by $e^{2R}$ on $J$. This proves (i) and (ii) for $g$ and hence (iii)
by complex isolation.

\emph{Bit complexity.} Locate the division points to a common dyadic
accuracy $\epsilon$ smaller than one hundredth of both their guaranteed
spacing and $\eta/M$. On a piece with opposite signs, move each
approximation by $2\epsilon$ towards the other. The two resulting
rational points are strictly inside, retain the signs and bracket the
simple root. Bisect on a common dyadic grid and use \Cref{sp:basic}(i)
at each midpoint, returning a singleton if it is a zero. Record the
crossing direction for the derivative sign. Division-point zeros
inherit the enclosures and derivative signs already computed, with
endpoint zeros returned as singletons. Refine to the required width
and to less than one quarter of the separation bound. The denominator
exponent grows by at most one per bisection. Each evaluation starts
from the current midpoint and the original data, so its precision
does not enter the bit length of the next midpoint. The bisection
depth is $\poly_k(R+p)$ and the depth of the induction is at most
$k$. Finally refine the enclosures as needed for the auxiliary test
at this level, as explained at the start of the proof.
\end{proof}

\subsection{Logarithmic scales and small numbers of terms}\label{sp:scales}

We first reduce counting to a local question at the zeros of a
low-frequency sum. The reduction also specifies where a rational
cut of the original axis can fall relative to a group of nearby roots.
This will explain why the local computation has to distinguish the
two sides of a centre.

\subsubsection{Four monotone changes of variable}

Factor $f=x^{a_1}f_1$ so that $f_1(0)\ne0$. The multiplicity at zero,
if positive, is $a_1$. For $\varepsilon,\sigma\in\{-1,1\}$ put
\[
 x=\varepsilon e^{\sigma w},\qquad w>0,\qquad
 v=\max_i \sigma(a_i-a_1).
\]
After multiplication by $e^{-vw}$ and reordering we have
\begin{equation}\label{sp:branch}
 F_0(w)=e^{-vw} f_1(\varepsilon e^{\sigma w})
       =\sum_{i=0}^{n-1} b_i e^{-u_i w},\qquad
 0=u_0<u_1<\cdots<u_{n-1}.
\end{equation}
Here $b_i$ are nonzero integers with the appropriate parity signs and
the $u_i$ are the nonnegative integers $v-\sigma(a_j-a_1)$ in increasing
order. The map has derivative of sign $\varepsilon\sigma$. Analytic
substitution with nonvanishing derivative and multiplication by a unit
preserve the order of every zero. The four open branches cover the line
except $0,\pm1$. For each $\varepsilon=\pm1$ use only the branch with
$\sigma=1$ at $w=0$. Test the integers $\sum_i b_i(-u_i)^j$ for
$j=0,\ldots,n-1$, with all zeroth powers taken as one. The Vandermonde
argument gives a first nonzero entry. Its index is the order at
$\varepsilon$, with order zero meaning a nonroot.

For the rest of the reduction enlarge $L\ge2$ by a constant factor,
so that $u_i,\sum_i|b_i|\le 2^L$. There are no zeros for $w\ge2L$,
since the nonconstant part has modulus at most $2^L e^{-2L}<1$
while $|b_0|\ge1$. A single term needs no further treatment. On any
one branch the only extra data needed for interval counting will be
one cut
\[
 w_*=\sigma\log x_*\ge0,\qquad x_*\in\Q_{>0}
\]
at a time. We include its encoding in $L$.

\subsubsection{A grid avoiding zeros of the relevant partial sums}\label{sp:grid}

Choose more than $t(t-1)/2$ distinct dyadic numbers $c$ in $[1,2)$,
independently of the input. For a proposed $c$ take $h_0=c2^{-L}$.
Use the initial interval $[0,h_0]$ and then $[h,2h]$ for successive
$h=h_0,2h_0,4h_0,\ldots$, stopping when the right endpoint reaches
or exceeds $2L$. There are $O_t(L)$ intervals and the last endpoint
is less than $4L$. Rescale by $w=hy$, taking $h=h_0$ on the first
interval. On that interval $y\in[0,1]$ and $hu_i\le2$, so we use the
full sum and \Cref{sp:low}, omitting a possible root at $y=0$.
On every subsequent interval $y\in[1,2]$ and each
$\lambda_i=hu_i$ has bit length $O_t(L)$.

Fix for now any increasing polynomial $P$ with nonnegative integer
coefficients and $P(R)>R$. On each subsequent interval separately
start at $R=K_t(L+1)$, large enough to cover the bit lengths of all
the above data, including the scaled exponents. If any adjacent gap
$\lambda_{i+1}-\lambda_i$ lies in $(R,P(R)]$, replace $R$ by $P(R)$
and repeat. At least one further gap becomes at most $R$ at each
update, hence there are at most $t-1$ updates. At the end
\begin{equation}\label{sp:gaps}
 \lambda_{i+1}-\lambda_i\le R
 \quad\text{or}\quad
 \lambda_{i+1}-\lambda_i>P(R)
 \qquad (0\le i<n-1).
\end{equation}
For fixed $t$ the final $R$ is polynomially bounded in $L$.
Cut just before the first term following a large gap, or use the
whole sum if there is no such gap. Write
\begin{equation}\label{sp:split}
 F_0(hy)=q(y)+T(y),\qquad
 q(y)=\sum_{i<k} b_i e^{-\lambda_i y},\qquad
 T(y)=\sum_{i=1}^{a} c_i' e^{-E_i y}.
\end{equation}
The sum for $q$ starts at $i=0$, $k+a=n$ and the $E_i$ are in
increasing order. Every $\lambda_i$ of $q$ is at most $tR$ and every
$E_i>P(R)$ has bit length at most $R$. For uniformity take
$R'=(2t+4)R$ as the budget for the low-frequency and local results.
On the initial interval use the starting $R$ and $q=F_0(h_0 y)$.

To accept the grid it suffices to check nonvanishing at the right
end of the initial interval and at both ends of each subsequent
interval for its chosen $q$. Each test is covered by \Cref{sp:basic}(i).
To see that some grid passes, consider every nonempty initial sum of
\eqref{sp:branch} in the original variable $w$. Their positive zeros
together number at most $\sum_{j=1}^n(j-1)\le t(t-1)/2$ by the
Rolle argument of \Cref{sp:low}. A positive zero can be of the form
$c2^j$ for at most one proposed $c$, since the ratio of two distinct
candidates cannot be an integral power of two. This proves existence
even though the selected partial sums can vary with the grid.
We shall ensure that the full function also has no zeros at accepted
positive boundaries.

\subsubsection{Rational cuts and the choice of a radius}\label{sp:radius}

First compare $w_*$ with each positive boundary $b$ by comparing
$x_*$ with $e^{\sigma b}$, reversing the comparison for $\sigma=-1$.
Use \Cref{sp:basic}(i) on $e^{\sigma b y}-x_*$ at $y=1$,
since $b\le4L$. Only a cut strictly inside an interval requires a
local comparison. There put $y_*=\sigma\log x_*/h$. Every term of
$q$ at this point uses a power
\[
 e^{-hu_i y_*}=x_*^{-\sigma u_i},\qquad
 |u_i\log x_*|=|hu_i y_*|\le 2tR .
\]
This bound also covers the initial interval with the chosen starting
budget. \Cref{sp:basic}(ii) decides whether $q(y_*)=0$ and gives a
lower bound $2^{-\poly_t(R)}$ in the nonzero case. In that case the
mean value theorem, with the upper bound on $|q'|$, separates $y_*$
from every zero of $q$ by $2^{-\poly_t(R)}$. In the zero case the
same type of bound separates it from every other zero by \Cref{sp:low}.
One can therefore identify coincidences and determine the order by
approximating the zeros and $y_*$ to less than a tenth of the common
bound. The factor $1/h\le2^L$ costs only $O(L)$ extra bits.

We record the geometry obtained when $a>0$. In the following choices
one may impose any fixed finite list of further requirements
$\delta\le 2^{-B_i(R)}$ for predetermined polynomials $B_i$. The
order in which we choose the radius and the minimum frequency of
the tail will be important.

\begin{lemma}[Neighbourhoods of the low-frequency zeros]\label{sp:discs}
There are increasing integer polynomials $B,D,J$ depending only on
the fixed data and the additional radius requirements, chosen
independently of $P$, with the following properties on an accepted
interval with $a>0$. Set
\begin{equation}\label{sp:radii}
 \delta=2^{-2B(R)-5},\qquad
 \rho=2^{-B(R)-R-5}\delta^t .
\end{equation}
Both radii are at least $2^{-J(R')}$. For each real zero $\alpha$
of $q$ in $[1,2]$ of order $m$, put
$Q(z)=q(\alpha+z)$ and $A_m=q^{(m)}(\alpha)/m!$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item The closed intervals $[\alpha-\delta,\alpha+\delta]$ are
pairwise disjoint and contained in $(1,2)$. A cut $y_*$ lies in one
of them only if it is its centre.
\item For complex $|z|\le\delta$ and, in the second inequality,
$|z|=\delta$, $|X_i|\le\rho$,
\begin{align}
 |Q(z)-A_m z^m|&\le \tfrac12 |A_m|\,|z|^m,\label{sp:taylor}\\
 \left|\sum_{i=1}^a c_i' X_i e^{-E_i z}\right|&\le \tfrac12|Q(z)| .
 \label{sp:rouche}
\end{align}
\item Outside the open intervals of radius $\delta$, including their
endpoints, $|q(y)|\ge 2^{-D(R)}$ on $[1,2]$.
\end{enumerate}
\end{lemma}
\begin{proof}
Write $B=B(R)$. Choose $B\ge R'+2$ so that $2^{-B}$ bounds from below
all nonzero distances between zeros, endpoints and the cut whenever
at least one point is a zero, and all $|A_m|$. This follows from
\Cref{sp:low}, the cut calculation and $m<t$. Increase $B$ to make
$2^B$ an upper bound for the moduli of all derivatives through order
$t+1$ on the complex unit neighbourhood of $[1,2]$, and to meet the
additional radius requirements. This gives (i). The Taylor remainder
has modulus at most $2^B|z|^{m+1}$, proving \eqref{sp:taylor}. On the
circle we have $|Q(z)|\ge2^{-B-1}\delta^m$. The bit length bound
alone gives $E_i\delta\le 2^R\delta<1$. Hence the left hand side of
\eqref{sp:rouche} is at most
\[
 e\,2^L\rho\le 2^{-B-2}\delta^m .
\]
Both negative binary logarithms of the radii are polynomial in $R$,
hence bounded by some $J(R')$. Finally apply \eqref{sp:away} with
$r=\delta$ to get (iii), also when $q$ has no zeros.
\end{proof}

Since $y\ge1$, for $j=0,1,2$ the true tail satisfies
\begin{equation}\label{sp:smalltail}
 |T^{(j)}(y)|\le 2^{L+jR} e^{-P(R)} .
\end{equation}
Consequently, by choosing $P(R)$ sufficiently large after $B,D,J$,
we can ensure $|T|<|q|/2$ throughout the region in (iii) and
$e^{-E_i\alpha}<\rho$. This proves the assertion about positive grid
boundaries. For $m=1,2$ we may also arrange that $(q+T)^{(m)}$
on the real interval has the sign of $q^{(m)}(\alpha)$ and never
vanishes. Indeed $q^{(m)}$ changes there by at most $2^B\delta$, and
we can make \eqref{sp:smalltail} less than $2^{-B-2}$. All choices
are uniform for every $R$ and partial sum with the specified sizes.
In particular the updates of $R$ in \Cref{sp:grid} will only be
performed once the polynomial $P$ has been fixed.

The task remaining in each small disc is now precise. For each
multiplicity we want the number of distinct real zeros of $q+T$ on
the left of its centre, at the centre and on the right. The actual
endpoints $\alpha\pm\delta$ never need to be written down. When a cut
does not coincide with a centre the corresponding disc lies wholly
on one side of the cut. We may therefore add whole counts, using
the three separate counts only in the case of coincidence.

\subsection{Direct proofs for four and five terms}\label{sp:small}

The following arguments use the reduction just given and elementary
one-variable analysis. They avoid the finite generation argument
needed later. Throughout this subsection we count roots in the open
branches. The three exceptional points have already been dealt with
in \Cref{sp:scales}.

\begin{proposition}[Four terms]\label{sp:four}
For $t\le4$ the local counts required for \Cref{sp:main} follow from
monotonicity and the sign of the curvature at a double zero.
\end{proposition}
\begin{proof}
With no tail, use \Cref{sp:low} directly. Otherwise the low-frequency
part has at most three terms. At a simple zero the full function is
strictly monotone throughout the small interval and retains opposite
endpoint signs. It has one simple zero there. If a prescribed rational
cut gives this centre, the sign of the full function at the centre
is obtained by \Cref{sp:sign} applied to $f_1$ at
$\varepsilon x_*$, since the normalizing factor is positive.
Together with the direction of monotonicity this places the zero on
the correct side, or exactly at the cut. If the cut is elsewhere
we only need the total for this interval. This simple-zero argument
works for any number of terms.

A multiple zero of $q$ must have order two. Then $q$ has three
terms and $T$ has one. Set $s=\sgn q''(\alpha)$. On the local
interval $s q$ is nonnegative and vanishes only at $\alpha$. If
$sT>0$ there are no real zeros. If $sT<0$, the function $s(q+T)$
is strictly convex with strictly positive second derivative, negative
at the centre and positive at both ends. It has a simple zero on
each side and no others. The sign of the single tail coefficient
suffices, however small its contribution at the centre.
\end{proof}

\begin{proposition}[Five terms]\label{sp:five}
For $t\le5$ the reduction to small intervals can be completed by
comparing the orders and signs of two functions at each multiple
zero of the low-frequency part.
\end{proposition}
\begin{proof}
It remains to treat $a>0$ and $m\ge2$. The low-frequency part has
at least three terms, so $a\le2$. With $z=y-\alpha$ write
\[
 q(y)=z^m U(y),\qquad T(y)=e^{-Ey}B_0(y),\qquad E=E_1 .
\]
For one tail term $B_0$ is a nonzero constant. With two terms,
$m=2$, and
\[
 B_0(y)=c_1'+c_2'e^{-\omega y},\qquad \omega=E_2-E_1>0 .
\]
Here it matters that \eqref{sp:gaps} was imposed on \emph{all}
adjacent gaps. If $\omega>P(R)$, require also
$2^L e^{-P(R)}<1/2$. Since $|c_1'|\ge1$, $B_0$ has the sign of
$c_1'$ throughout the scaled interval, and $|B_0'/B_0|\le 2^{O(R)}$
by the bit length of $\omega$. If $\omega\le R$,
\Cref{sp:low} determines the sign of $B_0(\alpha)$. In case of
vanishing we have $B_0'(\alpha)=\omega c_1'\ne0$.

We have obtained a factorization $B_0(y)=z^r V(y)$ with
$r\in\{0,1\}$, $m-r\ge1$, and known nonzero signs of $U(\alpha)$
and $V(\alpha)$. The centre is a simple zero of the full sum
exactly when $r=1$, and is a nonroot otherwise. For $0<|z|\le\delta$
we claim that
\begin{equation}\label{sp:ratio}
 \frac{\dd}{\dd y}\log\left|\frac{q(y)}{T(y)}\right|
 =\frac{m-r}{z}+\frac{U'}{U}+E-\frac{V'}{V}
\end{equation}
has the sign of $z$.

To justify an admissible choice of $\delta$, observe that
\[
 U(\alpha+z)=\frac1{(m-1)!}\int_0^1
   (1-v)^{m-1}q^{(m)}(\alpha+vz)\,\dd v .
\]
Thus $|U'|\le 2^{\poly_t(R)}$ and $|U(\alpha)|$ has the
low-frequency lower bound. For $\omega\le R$ the same estimates
for $V$ follow either directly or by the corresponding formula
with $r=1$ and $B_0$ in place of $q$, using \Cref{sp:low} at $\alpha$.
First shrink the radius so that the moduli remain at least half
their central values. This bounds the logarithmic derivatives by
$2^{\poly_t(R)}$. In the large-gap case the preceding direct estimate
for $B_0'/B_0$ suffices as soon as $P$ meets the stated requirement.
Since $E\le2^R$, we can impose in \Cref{sp:discs} the further
polynomial restriction ensuring
\[
 \delta\left(\sup |U'/U|+\sup |V'/V|+E\right)<1/2 .
\]
This proves the claim, with all radius restrictions chosen before $P$.

On either side, moving outwards, $|q/T|$ increases strictly from
zero to a value greater than one. Thus that side contains one root
precisely when
\[
 \sgn\bigl(z^m q^{(m)}(\alpha)\bigr)\ne
 \sgn\bigl(z^r B_0^{(r)}(\alpha)\bigr).
\]
At equality of moduli the logarithmic derivative in
\eqref{sp:ratio} is nonzero and $T$ is nonzero, so the resulting
root is simple. All signs and orders used in this test were found
with polynomially many bits.
\end{proof}

For example, $x^D(x-2)^2+(x-2)$ retains a simple zero at $2$.
Another zero is on its left for large $D$. Indeed after division by
$x-2$ the factor $1+x^D(x-2)$ is positive at $2$ and at $2-2^{1-D}$
takes the value $1-2(1-2^{-D})^D<0$ for large $D$. Treating just the
first of the two lower powers as the perturbation would lose the
common zero.

\begin{example}[Six terms and three different real counts]\label{sp:six}
Let $D\ge7$, $u=2x-1$, $v=x^D$, and consider
\[
 f_{D,c}(x)=u^2-4uv+cv^2,\qquad c\in\{3,4,5\}.
\]
There are six distinct powers. At the centre $x=1/2$ of the
unperturbed double zero the full sign is positive for all three
choices. The sign is also positive at $x=1/2+2^{1-D}$. Yet on the
closed interval between these points all three possibilities for
a pair of roots occur.

Indeed, put $x=1/2+2^{1-D}s$, $0\le s\le1$. Then
\[
 Y=\frac{u}{v}=\frac{4s}{(1+2^{2-D}s)^D},\qquad
 \frac{\dd Y}{\dd s}
 =\frac{4(1-(D-1)2^{2-D}s)}{(1+2^{2-D}s)^{D+1}}>0 .
\]
The right endpoint gives $Y\ge4e^{-D2^{2-D}}\ge4e^{-7/32}>3$.
Dividing by $v^2$ and using the change of variable $Y$ preserves
multiplicities. The complete calculation is
\[
\begin{array}{c|c|c|c}
 c & f_{D,c}/v^2 & \text{distinct real roots} & \text{total multiplicity}\\ \hline
 3 &(Y-1)(Y-3)&2&2\\
 4 &(Y-2)^2&1&2\\
 5 &(Y-2)^2+1&0&0
\end{array}
\]
On the left of $1/2$ in the positive half-axis, $Y<0$ and all
three quotients are positive. Thus even signs on both sides and
at the centre do not suffice. In this example a special substitution
recovers a quadratic whose discriminant gives precisely the missing
information.

There is also an output-size obstruction in the first row. Any
rational $a/b$ with $b>0$ between the two roots satisfies
\[
 \frac{1}{2b}\le\frac{2a-b}{2b}=\frac ab-\frac12<2^{1-D},
 \qquad b>2^{D-2}.
\]
Thus a rational separator written with an explicit binary numerator
and denominator requires $\Omega(D)$ bits, whereas the polynomial
has length $O(\log D)$. This applies in particular to an intervening
endpoint of disjoint rational isolating intervals. It is relevant
that the roots lie on the same side of the short rational $1/2$.
\end{example}

\begin{figure}[tb]
\centering
\begin{tikzpicture}[x=0.92cm,y=0.47cm,>=Stealth]
\foreach \j/\coef/\offset in {0/3/-1,1/4/0,2/5/1}{
 \begin{scope}[shift={({5.55*\j},0)}]
 \draw[gray!75,->] (-.32,0) -- (4.47,0) node[right,ink] {\small $Y$};
 \draw[gray!75,->] (0,-1.5) -- (0,5.65);
 \draw[dashed,gray!70] (2,-1.52) -- (2,5.1);
 \draw[very thick,sea,domain=0:4,samples=65] plot (\x,{(\x-2)^2+\offset});
 \fill[ink] (0,{4+\offset}) circle (1.6pt);
 \ifnum\j=0
   \foreach \r in {1,3}{\fill[clay] (\r,0) circle (2.3pt);}
 \fi
 \ifnum\j=1
  \draw[thick,clay,fill=white] (2,0) circle (3.4pt);
  \fill[clay] (2,0) circle (1.5pt);
 \fi
 \node[ink] at (2,-2.18) {$c=\coef$};
 \end{scope}
}
\end{tikzpicture}
\caption{The reduced quadratics in \Cref{sp:six}, shown on
$0\le Y\le4$. The actual right endpoint lies in $(3,4)$.
The two simple zeros coalesce and then leave the real line.
All three curves have positive values at $Y=0$ and at the right endpoint.}
\label{sp:figsix}
\end{figure}

There are two obstacles to iterating the five-term proof.
The normalized tail can now vanish to order at least $m$, so the
term $(m-r)/z$ need no longer control the ratio. Even when the tail
is nonzero at the centre, it can have a zero so close by that no
radius of the prescribed size makes its sign constant.
In \Cref{sp:six} the tail is $v(cv-4u)$, which vanishes at
$Y=c/4$ within $2^{1-D}$ of the centre. The interval of the example
is used for illustration, with no claim that its right endpoint
has a short binary representation. The general argument will extract
the information carried by a local polynomial without finding such
a substitution or first approximating its individual roots.

\subsection{Reading a cluster of zeros from its power sums}\label{sp:clusters}

The local computation has an algebraic and an analytic part. The
algebraic part specifies a finite number of real signs that would
determine the answer for any conjugation-invariant multiset. The
analytic part expresses those signs as signs of power series in
the amplitudes of the tail terms. In particular, we shall take
symmetric functions before doing any expansion in the parameters.
Individual zeros can branch at a multiple zero.

\begin{lemma}[Ordered local root data]\label{sp:pattern}
For fixed $m\ge1$, let $r_1,\ldots,r_m$ be a conjugation-invariant
multiset in $\C$ and put $p_j=\sum_{i=1}^m r_i^j$ for $1\le j\le m$.
The signs of a finite list of rational polynomials in
$p_1,\ldots,p_m$, depending only on $m$, determine the increasing
list of distinct real members, each recorded by its sign and
multiplicity.
\end{lemma}
\begin{proof}
Write $W(z)=\prod_i(z-r_i)=\sum_{k=0}^m w_k z^{m-k}$ with $w_0=1$.
The coefficients are real. Expanding $W'/W$ at infinity gives
\[
       k w_k=-\sum_{j=1}^k w_{k-j}p_j \qquad(1\le k\le m).
\]
Thus the coefficients are rational polynomials in the indicated
power sums. For every list $(\sigma_i,d_i)_{i=1}^l$ with
$\sigma_i\in\{-1,0,1\}$, $d_i\ge1$ and $\sum d_i\le m$,
ask whether there exist real $u_1<\cdots<u_l$ satisfying
\[
\begin{aligned}
 &\sgn u_i=\sigma_i,\qquad
 W^{(j)}(u_i)=0\ (0\le j<d_i),\qquad W^{(d_i)}(u_i)\ne0
       &&(1\le i\le l),\\
 &\forall u\in\R\quad
      \bigl(W(u)=0\ \Longrightarrow\ \textstyle\bigvee_{i=1}^l u=u_i\bigr).
\end{aligned}
\]
The empty list asks for no real root. Exactly one list passes.
Eliminate the real variables by \Cref{in:rcf}, leaving the power
sums as free variables. Collect the polynomials of all these
quantifier-free tests before specializing the input.
\end{proof}

For example $2p_2-p_1^2$ distinguishes a nonreal pair, a double real
root and two distinct real roots when $m=2$. The full list also
records the position of each root relative to the centre, which we
will need both for interval counts and for \Cref{ord:table}.

\subsubsection{Varying the tail amplitudes}\label{sp:analytic}

It is convenient to separate the local statement from the choice of
grid. For this calculation $R$ is the \emph{local} budget, to be replaced
by $R'$ from \Cref{sp:grid} when we apply the result. Fix $t$ and a
polynomial $J$ with nonnegative integer coefficients. Let
$q(y)=\sum_{\ell=1}^k b_\ell e^{\lambda_\ell y}$ be a nonzero
low-frequency sum at budget $R$ with $k\le t$. We allow signed
$\lambda_\ell$, thus absorbing the minus signs of \eqref{sp:split}.
Specify a real zero $\alpha$ of $q$ in $[1,2]$ by its rank among
the distinct zeros there. Its multiplicity $m$ and the sign of
$A_m=q^{(m)}(\alpha)/m!$ are available by \Cref{sp:low}.
Take $1\le a\le t$ and rational $c_i,E_i$ of bit length at most
$R$, $E_i>0$. Set
\begin{equation}\label{sp:localfamily}
 \begin{aligned}
 Q(z)&=q(\alpha+z),&
 T(z,X)&=\sum_{i=1}^a c_i X_i e^{-E_i z},\\
 F(z,X)&=Q(z)+T(z,X),&
 X_i^*&=e^{-E_i\alpha}.
 \end{aligned}
\end{equation}
Assume there exist $2^{-J(R)}\le\delta,\rho\le1$ satisfying
\eqref{sp:taylor} and \eqref{sp:rouche} for these data.

\begin{proposition}[Local counting]\label{sp:local}
There are a fixed increasing
polynomial $P_{\rm loc}$ and a deterministic algorithm such that,
when every $E_i>P_{\rm loc}(R)$, the algorithm computes in time
$\poly(R)$ the ordered list of signs and multiplicities of the
distinct real zeros of $F(z,X^*)$ in $|z|<\delta$. In particular
it counts the roots of each multiplicity separately for $z<0$,
$z=0$ and $z>0$.
There is no zero on the boundary. The algorithm uses the rank of
$\alpha$ and the rational data. It does not require $\delta,\rho$ or
$\alpha$ as exact real inputs.
\end{proposition}

We first construct the series and prove all estimates required of
their coefficients. The final sign decision, which completes the
proof of \Cref{sp:local}, is given in \Cref{sp:series}.

\paragraph{Symmetric functions of the local zeros.}
Take $P_{\rm loc}(R)>J(R)+1$ so that $|X_i^*|<\rho$. By
\eqref{sp:taylor}, $Q$ has only the zero at the centre in the
closed disc, of order $m$. By Rouch\'e's theorem, comparing first
with $A_m z^m$ and then using \eqref{sp:rouche}, $F(z,X)$ has
exactly $m$ zeros with multiplicity in the disc for every complex
$X$ with $|X_i|\le\rho$, and none on its boundary. For $j\ge0$ set
\begin{equation}\label{sp:integral}
 p_j(X)=\frac1{2\pi\ii}\oint_{|z|=\delta}
      z^j\frac{F_z(z,X)}{F(z,X)}\,\dd z ,
\end{equation}
using the positive orientation. The logarithmic derivative has
residue equal to the order at each zero. Thus these are the power
sums of the local zeros, $p_0=m$ and $|p_j|\le m$.
By compactness the denominator stays away from zero on the circle
for parameters in a neighbourhood of the closed polydisc. The
integrals are holomorphic there. For real $X$ the multiset of local
zeros is invariant under conjugation. By \Cref{sp:pattern} it suffices
to decide, for finitely many $\Phi\in\Q[Y_1,\ldots,Y_m]$,
the sign at $X^*$ of
\begin{equation}\label{sp:G}
 G(X)=\Phi(p_1(X),\ldots,p_m(X)).
\end{equation}

\paragraph{Coefficients by residues.}
For $j\ge1$ we have $p_j(0)=0$. On a neighbourhood of the circle
the series in $T/Q$ defines a single-valued $\log(1+T/Q)$, since
$|T/Q|\le1/2$ on the circle. Its derivative with respect to $z$
is $F_z/F-Q'/Q$. Subtracting \eqref{sp:integral} at $X=0$ and
integrating by parts yields
\[
 p_j(X)=-\frac{j}{2\pi\ii}\oint_{|z|=\delta}
         z^{j-1}\log(1+T/Q)\,\dd z .
\]
Only a neighbourhood of the contour is needed for this logarithm.
Write $U(z)=z^{-m}Q(z)$, with $U(0)=A_m$. It is holomorphic and
nonvanishing on the closed disc. For a multi-index $\nu\in\N^a$
put $n=|\nu|=\sum_i\nu_i$ and $c^\nu=\prod_i c_i^{\nu_i}$.
For $n\ge1$ the term of degree $n$ of the logarithm is the only
one contributing to $[X^\nu]$. Its expansion and the residue at
zero give
\begin{equation}\label{sp:residue}
 [X^\nu]p_j(X)=(-1)^n\frac{j}{n}\frac{n!}{\prod_i\nu_i!}\,
       c^\nu [z^{mn-j}]\,e^{-(\nu\cdot E)z}U(z)^{-n}.
\end{equation}
Indeed $Q^{-n}=z^{-mn}U^{-n}$, so after multiplication by $z^{j-1}$
the indicated coefficient is exactly the coefficient of $z^{-1}$.
A negative coefficient index means zero. This formula needs no
numerical contour integration.

\subsubsection{Polynomial dependence before specialization}\label{sp:template}

Fix $k,a,m,\Phi$. Introduce a finite tuple of formal variables $A$
whose values on an instance are
\[
 (b_\ell,\lambda_\ell,e^{\lambda_\ell\alpha})_{\ell=1}^k,\qquad
 (c_i,E_i)_{i=1}^a,\qquad v=A_m^{-1}.
\]
The meaning of a polynomial in $A$ will always be clear from these
assigned values. In particular $v$ is a separate indeterminate.
Put
\[
 u_h=\sum_{\ell=1}^k
 \frac{b_\ell\lambda_\ell^{m+h}e^{\lambda_\ell\alpha}}{(m+h)!},
 \qquad s_0=v,\qquad s_h=-v\sum_{j=1}^h u_j s_{h-j}\quad(h\ge1).
\]
In this display each $e^{\lambda_\ell\alpha}$ denotes its formal
variable. After specialization $u_h=[z^h]U(z)$, $u_0v=1$ and
$s_h=[z^h]U(z)^{-1}$. Before specialization all $s_h$ are polynomials
over $\Q$ without imposing any relation. By \eqref{sp:residue} and
finite multiplication in \eqref{sp:G} we obtain
\begin{equation}\label{sp:formal}
 G(X)=\sum_{\nu\in\N^a} P_\nu(A) X^\nu,\qquad P_\nu\in\Q[A] .
\end{equation}
For every fixed $\nu$ the formula uses finitely many polynomial
operations. The family of polynomials is independent of the input
length, the radii and the location of the root. The original $E_i$
enter the coefficients as rational parameters. This point will
matter when we group terms of the series.

Two uniform estimates will be used. First,
$|G|\le C_\Phi=1+\sum_\beta|\Phi_\beta|m^{|\beta|}$ on the parameter
polydisc. Cauchy's coefficient estimate in each variable gives
\begin{equation}\label{sp:growth}
 |P_\nu(A)|\le C_\Phi \rho^{-|\nu|}
      \le \exp\bigl(U_0(R)(1+|\nu|)\bigr)
\end{equation}
for a fixed polynomial $U_0$. This estimate holds simultaneously for
all indices at every admissible specialization. It avoids termwise
bounds on the high derivatives in \eqref{sp:residue}.

Second, let $W$ be any fixed rational polynomial in $A$ and another
$a$ variables. For an integer $T_0\ge R$ let $d_i$ be rational
numbers of bit length and absolute value at most $T_0$, and put
$\eta_i=e^{-\alpha d_i}$. Then in time $\poly_W(T_0)$ we can decide
the sign of $W(A,\eta)$, with
\begin{equation}\label{sp:fixedtest}
 W(A,\eta)\ne0\quad\Longrightarrow\quad
 |W(A,\eta)|\ge\exp(-\poly_W(T_0)).
\end{equation}
Indeed, choose a fixed integer $b\ge\deg_v W$ for a nonzero polynomial
$W$. Multiplication by $A_m^b$ clears the powers of $v$. Substituting
$q^{(m)}(\alpha)/m!$ for $A_m$ and expanding yields the value of a
rational exponential sum $h(\alpha)$. Its frequencies are fixed
nonnegative integral combinations of the $\lambda_\ell$ and $-d_i$.
The original, possibly enormous $E_i$ occur only in rational
coefficients of fixed polynomial degree. Thus the number of terms
is fixed, and the bit lengths and absolute values of frequencies,
as well as the bit lengths of coefficients, are bounded by
$\poly_W(T_0)$. Apply \Cref{sp:low} at the specified root, treating
an identically zero sum separately. Its rank is unchanged when we
increase the budget. The known sign of $A_m$ recovers the desired
sign, and $|A_m|\le 2^{\poly_t(R)}$ gives \eqref{sp:fixedtest}.
The argument permits offsets $d_i$ of either sign. Merely bounding
their encoding lengths would not control the new frequencies.

\subsection{Sign determination for series with large weights}\label{sp:series}

The series in \eqref{sp:formal} can have many identically vanishing
coefficients, and additional ones may vanish on specialization. Even
the first \emph{nonzero} terms can have equal weight and cancel
exactly. A simple model is $X_1^2-X_2+X_1^3$ at $E_2=2E_1$,
where $X_i=e^{-\alpha E_i}$. Replacing $X_2$ by $X_1^2$ exposes the
cancellation. More generally, if $E_2=2E_1+d$ with small $d$, the
replacement $X_2=e^{-\alpha d} X_1^2$ groups the first two terms
into $(1-e^{-\alpha d})X_1^2$. The coefficient is again of the type
in \eqref{sp:fixedtest}. We will find the relations worth testing
from finitely many coefficients and reduce the number of remaining
weights each time we use one.

\subsubsection{A sign theorem for a fixed family of coefficients}\label{sp:family}

We isolate the two estimates just proved as hypotheses. Fix $a\ge1$,
a finite tuple of variables $A$, and rational polynomials
$P_\nu(A)$ indexed by $\nu\in\N^a$. Consider an input family at
budget $R$ giving real values to $A$ and $\alpha\in[1,2]$, possibly
implicitly, and explicitly giving nonnegative rational weights
$E_1,\ldots,E_a$ of bit length at most $R$. Assume that
\begin{enumerate}[label=\textup{(\roman*)}]
\item the bound $|P_\nu(A)|\le e^{U_0(R)(1+|\nu|)}$ holds with one
fixed nonnegative increasing polynomial $U_0$ for all indices and instances,
\item for each fixed rational polynomial $W(A,\eta)$ there is a
polynomial-time sign test satisfying \eqref{sp:fixedtest} whenever
$T_0\ge R$, $\eta_i=e^{-\alpha d_i}$, and the rational offsets $d_i$
have both bit length and modulus at most $T_0$.
\end{enumerate}
The time polynomial in (ii) is in $T_0$, and both the algorithm
and the polynomial may depend on $W$.

\begin{theorem}[Large exponential weights]\label{sp:weight}
For the fixed family just described there exist an increasing
polynomial $P_*$ and a deterministic algorithm such that if
$E_i>P_*(R)$ for all $i$, the series
\begin{equation}\label{sp:value}
 G^*=\sum_{\nu\in\N^a} P_\nu(A)e^{-\alpha\nu\cdot E}
\end{equation}
is absolutely convergent and its sign, including zero, is computable
in time $\poly(R)$.
\end{theorem}

During the computation we maintain the exact decomposition
\begin{equation}\label{sp:decomposition}
 E=d+DB,\qquad
 D\in\N^{a\times k},\quad B\in\Q_{\ge0}^{k},\quad d\in\Q^a .
\end{equation}
Initially $D=I_a$, $B=E$ and $d=0$. The columns of $D$ describe the
weights still to be handled. At any one stage $D$ is one of a fixed
finite collection of integer matrices, as proved below. We require
that every row be nonzero. A current budget $T_0\ge R$ bounds the
bit lengths of $d$ and $B$ componentwise, and also each $|d_i|$.
The values $B_j$ may be much larger than $T_0$.

For this matrix put $\eta_i=e^{-\alpha d_i}$ and introduce formal
variables $Y_1,\ldots,Y_k$. The substitution $X_i=\eta_i Y^{D_i}$,
where $D_i$ is row $i$, gives formal coefficients
\begin{equation}\label{sp:grouped}
 Q_\mu(A,\eta)=
 \sum_{\nu:\ D^{\mathsf T}\nu=\mu} P_\nu(A)\eta^\nu
 \quad (\mu\in\N^k).
\end{equation}
Every row sum of $D$ is at least one, so $|\nu|\le|\mu|$ in this sum.
In particular each $Q_\mu$ is a polynomial. After a change of $D$
we always use \eqref{sp:grouped} afresh, with the original $P_\nu$
and the new offsets. The numbers $E_i$ occurring in the original
coefficients retain their original values.

\subsubsection{A finite list surviving specialization}\label{sp:ideal}

\begin{lemma}[Finite set of candidate indices]\label{sp:finite}
For fixed $D$ with no zero row, there is a finite set $S\subset\N^k$
depending only on $D$ and the original polynomials such that for
every specialization of $A,\eta$ and every $\gamma\in\N^k$,
\begin{equation}\label{sp:dominance}
 Q_\gamma(A,\eta)\ne0\quad\Longrightarrow\quad
 \exists\mu\in S\quad
 \mu\le\gamma\ \text{coordinatewise},\qquad Q_\mu(A,\eta)\ne0 .
\end{equation}
\end{lemma}
\begin{proof}
Introduce a further tuple $Z$ of $k$ indeterminates and take the ideal
\[
 \mathfrak a=
 (Q_\mu(A,\eta)Z^\mu:\mu\in\N^k)
 \ \subset\ \Q[A,\eta,Z].
\]
We recall why finitely many of the displayed generators suffice.
In any fixed finite dimension every infinite sequence of vectors
of nonnegative integers has an infinite coordinatewise nondecreasing
subsequence. Treat one coordinate at a time, extracting a constant
subsequence if a value recurs infinitely often and a strictly
increasing one otherwise. Thus any set of exponent vectors has a
finite subset such that every vector in the set dominates a member
of the subset. Failing this, one could successively choose a vector
dominating none of its predecessors.

Use graded lexicographic order on monomials in all variables, and
apply this fact to the leading exponents of the nonzero elements
of $\mathfrak a$. Select ideal elements realizing the finite subset.
Their leading monomials suffice to cancel the leading term of any
nonzero element of the ideal. The remainder stays in the ideal and
its leading term strictly decreases. This terminates since there are
finitely many monomials up to the initial degree. The selected elements
therefore generate the ideal, and each is expressed using only
finitely many of the original generators. Let $S$ be the union of
those indices, taking $S$ empty for the zero ideal.

For every $\gamma$ we now have an identity
\[
 Q_\gamma Z^\gamma
  =\sum_{\mu\in S} R_{\gamma,\mu}(A,\eta,Z)Q_\mu Z^\mu .
\]
Compare coefficients of $Z^\gamma$ before specializing. Only
$\mu\le\gamma$ can contribute. This gives \eqref{sp:dominance}
at every specialization.
\end{proof}

The extra variables $Z$ record the index of each generator. Without
them, finite generation of the ideal of the coefficients would only
detect simultaneous vanishing. The coordinatewise inequality ensures
that a surviving term outside $S$ has an extra positive cost in at
least one weight. This permits a bound on the entire remainder.

\subsubsection{When the candidate weights are well separated}\label{sp:dominant}

For the fixed matrix $D$ and the corresponding $S$ write
\[
 S^+=\{\mu\in S:Q_\mu(A,\eta)\ne0\},\qquad
 C=\max(\{0\}\cup\{|\mu|:\mu\in S\}),\qquad
 N=\max(1,|S|).
\]
The hypotheses of \Cref{sp:weight} give polynomials $U,M\ge1$
of $T_0$ such that
\begin{align}
 \sum_{\nu:\ D^{\mathsf T}\nu=\gamma}
       |P_\nu(A)\eta^\nu|
   &\le e^{U(1+|\gamma|)}
       &&(\gamma\in\N^k),\label{sp:pregroup}\\
 |Q_\mu(A,\eta)|&\ge e^{-M}
       &&(\mu\in S^+).\label{sp:nonzero}
\end{align}
Indeed there are at most $(1+|\gamma|)^a$ summands in
\eqref{sp:pregroup}, $|\nu|\le|\gamma|$ and $|\eta_i|\le e^{2T_0}$.
The second estimate follows from (ii) for the finitely many fixed
polynomials $Q_\mu$. The first estimate is for the sum of moduli
\emph{before} grouping.

Choose an increasing integer polynomial $H=H_D(T_0)$ with
\begin{equation}\label{sp:H}
 H>(2+C)U+M+\log\bigl(4N(1+k2^{k+1})\bigr)+2 .
\end{equation}
Suppose first that every $B_j>H$. Since $\alpha\ge1$, summing
\eqref{sp:pregroup} with the exponential factors bounds the absolute
sum in \eqref{sp:value} by $e^U(1-e^{U-H})^{-k}$. Hence we may group
the series as
\begin{equation}\label{sp:sum}
 G^*=\sum_{\gamma\in\N^k} Q_\gamma(A,\eta)e^{-\alpha\gamma\cdot B}.
\end{equation}
If $S^+$ is empty, all coefficients vanish by \Cref{sp:finite}.
Otherwise suppose in addition that
\begin{equation}\label{sp:separated}
 |(\mu-\nu)\cdot B|>H\qquad
   (\mu,\nu\in S^+,\ \mu\ne\nu).
\end{equation}
Take the unique $\mu_*\in S^+$ of minimum weight $w=\mu_*\cdot B$.
Divide \eqref{sp:sum} by the positive factor $e^{-\alpha w}$.
Writing $K=e^{U(1+C)}$, all other candidates together contribute at
most $NK e^{-H}$ in modulus. Every nonzero coefficient outside $S$
has index $\gamma=\mu+\kappa$ with $\mu\in S^+$ and nonzero
$\kappa\in\N^k$ by \eqref{sp:dominance}. Its normalized term has
modulus at most $K e^{(U-H)|\kappa|}$, since $\mu\cdot B\ge w$.
Summing over every candidate and every such increment, with
overcounting harmless, bounds the total normalized remainder by
\begin{align*}
 NK\left(e^{-H}+(1-e^{U-H})^{-k}-1\right)
 &\le NK(1+k2^{k+1})e^{U-H}\\
 &<\tfrac12 e^{-M}.
\end{align*}
The first inequality uses the derivative of $(1-x)^{-k}$ on
$0\le x\le1/2$ and the second uses \eqref{sp:H}.
By \eqref{sp:nonzero} the sign is the sign of $Q_{\mu_*}(A,\eta)$.
All tests just used are polynomial-time sign tests for fixed
polynomials or exact rational comparisons. In particular the common
exponential factor is never evaluated.

\subsubsection{Eliminating one weight}\label{sp:dimension}

We next show how to proceed whenever the preceding test cannot
return an answer. Both operations below preserve
\eqref{sp:decomposition} and strictly decrease $k$.

\paragraph{A small weight.}
If $B_j\le H$, add $D_{\cdot j}B_j$ to $d$ and delete column $j$
and the corresponding entry of $B$. The possibility of a zero row
will be excluded by the original frequency threshold.

\paragraph{Two close candidate weights.}
Otherwise every $B_i>H$ and \eqref{sp:separated} fails. For two
distinct surviving candidates choose $v=\mu-\nu$ with
$|v\cdot B|\le H$. The nonzero integer vector $v$ must have both
positive and negative entries. Choose any $j$ with $v_j\ne0$ and put
\[
 \Delta=\frac{v\cdot B}{v_j},\qquad
 B^0=B-\Delta e_j,\qquad d'=d+D_{\cdot j}\Delta .
\]
Then $|\Delta|\le H$, $B^0$ has strictly positive entries,
$v\cdot B^0=0$ and $E=d'+DB^0$. Thus a bounded change of offset
has converted a near equality to an exact linear relation. This
also handles exact equality, for which $\Delta=0$.

We need a nonnegative integral matrix $J_0$ with at most $k-1$
columns and a positive rational vector $B'$ such that $B^0=J_0B'$.
For a zero coordinate of $v$ take the column $e_i$ with coefficient
$B_i^0$. For the remaining coordinates regard $v_p B_p^0$ for
$v_p>0$ as supplies and $|v_r|B_r^0$ for $v_r<0$ as demands.
The relation gives equal totals. Choose a pair with positive balances
and subtract their smaller balance $s$ from both. Record the column
and coefficient
\[
 |v_r|e_p+v_pe_r,\qquad \frac{s}{v_p |v_r|}.
\]
Their product contributes $s/v_p$ and $s/|v_r|$ in the two coordinates.
Continuing until all balances vanish therefore recovers $B^0$.
Each step exhausts at least one index, and the last step exhausts two.
Including the unit columns gives at most $k-1$ columns. Replace $D$
by $D'=DJ_0$ and $B$ by $B'$. All possible new columns depend only
on $D$ and $v$. Ties in the choices can always be resolved by index.

For example, the relation $2B_1^0-B_2^0=0$ gives one column
$(1,2)^{\mathsf T}$. Terms with indices $(2,0)$ and $(0,1)$ now
occur in a single coefficient of index $2$ in \eqref{sp:grouped}.
Any exact cancellation between them is included in the next
coefficient test.

\subsubsection{Choosing all thresholds before the input}\label{sp:nonuniform}

\begin{proof}[Proof of \Cref{sp:weight}]
We justify simultaneously the use of a fixed collection of matrices,
the absence of zero rows in the computation, and the polynomial bit
cost. First form a finite tree of possible discrete choices, starting
with $I_a$. At a matrix $D$ without zero rows, fix a set $S$ from
\Cref{sp:finite}, the associated sign algorithms in (ii), and the
polynomials in \eqref{sp:pregroup}--\eqref{sp:H}. Include as children
all column deletions, and all updates arising from differences of
two distinct indices in $S$ with both signs present in the difference.
For the latter include all eligible $j$ and all possible orders of
matching supplies and demands. There are finitely many choices, and
every child has strictly fewer columns. Stop a formal branch as soon
as any row is zero, including when no columns remain. The depth is at
most $a$.

On any edge the new offset has modulus in each coordinate at most
\[
 T_0+\|D\|_{\max}H_D(T_0),
\]
where $\|D\|_{\max}$ is the largest entry. All arithmetic for the
update uses a bounded number of rational operations and comparisons,
with integer constants fixed at the node. Numerators and denominators
after each product or quotient have bit lengths bounded by the sum
of the previous lengths up to a constant. Addition and subtraction
after clearing denominators have the same type of bound. Thus an
increasing polynomial $J_D(T_0)\ge T_0$ controls the next budget,
including the offset moduli and all bit lengths, even for children
with a zero row. No bound by $J_D(T_0)$ on the \emph{values} of the
new $B_j$ is required.

Start at $T_0=R+2$, compose the budget bounds down each path, and
take a single polynomial $U_*(R)$ dominating all of them, including
the terminal nodes. Only now choose
\[
 P_*(R)>U_*(R)+U_0(R)+R+2 .
\]
The original series is absolutely convergent by (i) and a product
of geometric series. If some row $i$ were zero for the first time
in an actual update, the decomposition would give $E_i=d'_i$.
But $|d'_i|\le U_*(R)<P_*(R)<E_i$. Hence every actual stage has a
positive number of columns and no zero row. Whenever the test of
\Cref{sp:dominant} cannot return, \Cref{sp:dimension} decreases that
positive number. The procedure must return the correct sign.
The grouping in \eqref{sp:sum} is justified by absolute convergence.
Each visit uses polynomial time in a budget at most $U_*(R)$, and
there are at most $a$ updates. This proves the stated bit bound.
\end{proof}

\begin{remark}[Dependence on the fixed parameters]\label{sp:effectivity}
Even when the coefficient of any given index can be generated by a
finite calculation, a long stretch of indices adding no new ideal
generators does not certify that the list is complete. The finite
generation argument gives existence of sufficient finite sets, with
no test here for having reached the last required index. The machine
for each fixed family may contain the resulting finite tree, rational
polynomials and integer constants as part of its finite description.
There is no advice depending on input length. We draw no conclusion
about the existence of an effective procedure for constructing these
machines from the number of terms.
\end{remark}

\begin{proof}[Completion of the proof of \Cref{sp:local}]
For each of the finitely many $\Phi$ in \Cref{sp:pattern}, the series
\eqref{sp:formal} satisfies (i) by \eqref{sp:growth} and (ii) by
\eqref{sp:fixedtest}. In \eqref{sp:value} it evaluates to $G(X^*)$,
since $X^*$ lies inside the polydisc of analyticity. Choose
$P_{\rm loc}$ greater than $J+1$ and all the thresholds $P_*$ for
these tests. This can be done simultaneously for all $k,a,m$ in the
fixed ranges. The signs from \Cref{sp:weight} give the desired
ordered data by \Cref{sp:pattern}. None of the coefficient
formulas requires the radii, and the nonvanishing on the boundary
was proved in \Cref{sp:analytic}.
\end{proof}

\subsection{Interval counts and rounding by rank}\label{sp:finish}

\begin{proof}[Proof of \Cref{sp:main}]
We first fix the polynomial used in the grid construction. For the
general algorithm take the estimates of \Cref{sp:discs}, including
the cut requirement, with $R'=(2t+4)R$. They were obtained from
bounds on the low frequencies, the bit lengths of all frequencies
and the data, independently of any lower bound on the tail frequencies.
For the resulting $J$, choose $P_{\rm loc}$ in \Cref{sp:local}. Now
take an increasing integer polynomial $P$ with
\[
 P(R)>\max\{R,\ P_{\rm loc}((2t+4)R),\ D(R)+R+3\}.
\]
This ensures $2^L e^{-P(R)}<2^{-D(R)-1}$. The fixed choices apply at
every possible updated budget of \Cref{sp:grid}. If using the direct
proofs at $t\le5$, one may instead impose their additional radius
restrictions first and then impose the bounds on \eqref{sp:smalltail}
and the large gap in \Cref{sp:five}, dispensing with $P_{\rm loc}$.

Construct an accepted grid on each open branch. On the first interval
and every interval with no tail, count the zeros by \Cref{sp:low}
and place them relative to the cut by \Cref{sp:radius}. In an interval
with a tail, the bound outside the small discs excludes all further
real zeros. For a zero $\alpha$ of $q$ the original full function in
the rescaled coordinate $y=\alpha+z$ is exactly $F(z,X^*)$ of
\eqref{sp:localfamily}. The hypotheses on the two radii follow from
\Cref{sp:discs}. Apply \Cref{sp:local} using the rank of this zero.
The counts for a disc are assigned wholly to one side of the cut
unless the cut is the centre, when the three counts are used
separately. The rescaling $w=hy$ preserves the order. All positive
grid boundaries are nonroots. A cut there or outside the covered
range only requires adding whole intervals. We discard $w=0$.

For a finite rational threshold $c$ in an open branch, take
$x_*=|c|$ there. Interchange the two strict sides if
$\varepsilon\sigma<0$. All other open branches lie wholly on one
side of $c$. If $c$ is $0$ or $\pm1$ this holds for all open branches.
Insert the exceptional points separately by rational comparison.
We therefore have three vectors of counts for $x<c$, $x=c$, $x>c$,
refined by sign and multiplicity. Use the empty or full prefix for
infinite thresholds. For two ordered, distinct endpoints take the
prefix at the right, including equality exactly when that endpoint
is closed, and subtract the prefix at the left, including equality
in the subtraction exactly when the left endpoint is open. Equal
endpoints contribute a singleton only when both are included.
Reversed endpoints give the empty set. The two cuts may use different
grids, since each prefix is computed independently. Summing the
entries with weights one or the corresponding multiplicities gives
the two requested totals.

There are four branches, a bounded number of grid trials on each,
and $O_t(L)$ intervals per trial. Each interval uses a bounded number
of local calls with budget bounded by a fixed composition of
polynomials in $L$. All signs, comparisons and counts therefore have
polynomial bit cost. The total multiplicity on each open branch is
at most $t-1$, and the orders at $\pm1$ are at most $t-1$. The order
at zero can be large but is given by an input exponent. Thus the
outputs also have polynomial bit length. All fixed tables are
independent of the particular input, as in \Cref{sp:effectivity}.
\end{proof}

\begin{corollary}[Correct rounding by rank]\label{sp:round}
Fix $t$. Given a nonzero
polynomial \eqref{sp:input}, order its real roots increasingly, either
once each or repeated with their multiplicities. Specify a root by a
valid binary rank starting at one. Let $L$ include the
polynomial, the rank and this choice. For a binary integer radix
$b\ge2$ and $p\ge1$ significant digits, the root of the indicated
rank can be rounded to nearest in deterministic time
$\poly_t(L+\log b+p)$. The exponent range is unbounded. At an exact
midpoint either neighbour may be selected by a fixed polynomial-time
tie rule. Zero is reported separately. A nonzero output consists of
a sign, a $p$-digit significand and a signed binary exponent.
\end{corollary}
\begin{proof}
Let $j$ be the rank. For any rational $c$ compute the counts $N_{<}$
and $N_{\le}$ on $(-\infty,c)$ and $(-\infty,c]$ in the chosen mode.
The selected root is below $c$ if $j\le N_{<}$, equal if
$N_{<}<j\le N_{\le}$, and above otherwise. In particular compare with
zero first. For a negative root compare with negative thresholds
and reverse the result to compare its modulus. Write $x>0$ for the
modulus in either nonzero case.

Let $H$ be the maximum absolute coefficient after collecting equal
powers and removing the power of $x$ at zero. Then
$(1+H)^{-1}\le x\le1+H$. For $x>1+H$ the highest term strictly
dominates the rest by the geometric sum over all lower powers, and
the same argument for the reciprocal polynomial gives the other
bound. Thus with $B=2+\bits(H)$ we can binary search $[-B,B]$ for
the largest integer $e$ with $b^e\le x$. In particular
$b^e\le x<b^{e+1}$. Set $s=b^{e-p+1}$ and binary search for the
largest integer $q$ such that
\[
 b^{p-1}\le q<b^p,\qquad qs\le x .
\]
The neighbouring candidates are $qs$ and $(q+1)s$, with the latter
equal to $b^{e+1}$ if $q=b^p-1$. No value below $b^e$ is closer
than $b^e$. Compare exactly with $(q+1/2)s$, restoring the sign
when applying the tie rule. A carry to the next exponent gives
significand $b^{p-1}$ and exponent $e+1$ in the convention
$q b^{e-p+1}$. All rational thresholds use
$O_t((L+p+1)(1+\log b))$ bits. Both searches and the radix conversion
take polynomial time in the claimed parameters.
\end{proof}

A rank query can return the same rounded value for several distinct
roots. For instance the two roots in the first row of \Cref{sp:six}
round to $1/2$ at any fixed binary precision once $D$ is sufficiently
large. Resolving them by a rational separator would incur the output
cost proved there. The comparison procedure instead answers each
threshold query at the cost appropriate to the encoding of that
threshold.

\section{Discriminants and root order}\label{sec:order}
Can we detect a multiple root in $\C^\times$ even when every
nonzero real root is simple? And if two polynomials have roots in
the same very short interval, how can we tell which comes first?
The first question requires an arithmetic test over the complex
numbers. The second can be answered using the real root lists of
\Cref{sp:start}.

\subsection{Real feasibility and the sign of a sparse discriminant}
\label{disc:start}

Bihan, Rojas and Stella \cite[\S1.2]{BRS} ask whether two
problems for univariate tetranomials belong to $\mathsf P$.
For $\mathrm{FEAS}_{\R}(\mathcal F_{1,4})$ we just ask whether
the count in \Cref{sp:main} on $\R$ is positive. For
$\mathrm{ADISC}_{>}(\mathcal F_{1,4})$, which asks for the sign
including zero \cite[Definition 1.6]{BRS}, even the multiplicities
of all real roots leave a difficulty. For instance
\[
 32+10x^2-5x^3-x^5=(2-x)(x^2+x+4)^2
\]
has a single simple real root but its discriminant vanishes.
We first detect multiple roots over $\C^\times$. Only after this
step does the number of real roots suffice.

Let $A$ be the actual support, with at least three elements.
Use the torus convention for the $A$-discriminant
\cite[p.~6]{RY}, with the choice of sign specified below. Thus
$\Delta_A$ is a primitive irreducible equation for the Zariski
closure in coefficient space of the polynomials with a multiple
root in $\C^\times$. We remove a common monomial before applying
the degeneracy criterion of \cite[Definition 2.8]{BRS}. A forced
zero at the origin would otherwise make every coefficient tuple
degenerate when the least exponent is at least two.

Translate $A$ to start at zero and divide the exponents by their
greatest common divisor. These operations leave the coefficient
hypersurface unchanged. Multiplication by a monomial preserves
nonzero multiplicities and a power map on $\C^\times$ is surjective
and locally invertible. Write the resulting polynomial as
\begin{equation}\label{disc:form}
 f=\sum_{j=0}^{m}c_jx^{e_j},\qquad
 0=e_0<e_1<\cdots<e_m=D,\quad
 a=e_1,\quad b=e_{m-1},\quad \gcd(e_1,\ldots,e_m)=1 .
\end{equation}
We choose $\Delta_A(1,0,\ldots,0,1)>0$. The calculation below
shows that this fixes the sign.

\begin{theorem}[Discriminant signs at fixed sparsity]\label{disc:main}
For every fixed bound on the number of terms, vanishing of
$\Delta_A$ for binary sparse integer input can be decided
in deterministic polynomial bit time using
\cite[Theorem~2.6]{ASZ}, without exponential lifting. The full sign
can be computed within the same complexity bound using \Cref{in:affine}. In the nonvanishing case, if $R$ is the real
root count of the \emph{reduced} polynomial \eqref{disc:form}, then
\begin{equation}\label{disc:sign}
 \sgn\Delta_A(f)=
 (-1)^{D(D-1)/2+(D-R)/2}
 (\sgn c_0)^{a-1}(\sgn c_m)^{D-b-1}.
\end{equation}
\end{theorem}

Our input restriction matters here. The univariate discriminant
complexity problem in \cite[p.~6]{RY} allows varying support size
and asks about arithmetic complexity with complex specializations.
The theorem concerns integer inputs with a fixed bound on sparsity.
The bound on the table size in the counting algorithm is understood
as in \Cref{sp:effectivity}.

\subsection{Detecting a common nonzero complex root}\label{disc:common}
We give the reduction in some detail since both large coefficients
and multiple nonreal roots matter. The arithmetic tool is the
low-height alternative of Amoroso, Sombra and Zannier
\cite[Theorem 2.6]{ASZ}. When its height condition fails, the degree
is small enough for a dense algorithm.

\begin{lemma}\label{disc:gcd}
Fix $q$. For a system of integer univariate Laurent polynomials
with at most $q$ terms in total, existence of a common zero in
$\C^\times$ is decidable in deterministic polynomial time in
the binary lengths of the coefficients and exponents.
\end{lemma}

\begin{proof}
Discard zero equations. An empty system has a solution and a
monomial equation has none. Translate the support of each equation
\emph{separately} to start at zero. Then divide every exponent by
the same integer, the gcd of the union of all positive exponents.
The argument preceding \eqref{disc:form} applies to simultaneous
zeros. In terms of the joint support we have
\[
 f_i(x)=L_i(x^{a_1},\ldots,x^{a_N}),\qquad
 L_i(Y)=\gamma_{i0}+\sum_{j=1}^N\gamma_{ij}Y_j,\qquad
 0<a_1<\cdots<a_N=D .
\]
All $\gamma_{i0}$ are nonzero. Each positive column is used in at
least one row. If $N=1$, then $D=1$ and dense gcd suffices.

\smallskip\noindent\textit{Small degree or a common factor in bounded dimension.}
Choose an integer $H\ge2$ bounding the logarithmic heights of the
coefficients, at most linear in their bit length. Let $B$ be an
integer upper bound for the effective constant of
\cite[Theorem 2.6]{ASZ} for $N$ and ground field $\Q$.
If $D\le (B(1+H))^{2(N-1)}$, use a dense univariate gcd over
$\Q$, for example by the subresultant algorithm. In this case
$D$ is polynomially bounded and the determinant bounds for
subresultants give polynomial coefficient lengths.

Otherwise the cited theorem factors the map
$\phi(x)=(x^{a_1},\ldots,x^{a_N})$ as $\psi\circ\phi_1$, for
homomorphisms of algebraic tori through a torus of dimension
between one and $N$. The injective map $\psi$ has exponent matrix
with entries of absolute value at most $B$. Set
\[
 G=\gcd_i(L_i\circ\psi),\qquad g=G\circ\phi_1 ,
\]
using Laurent rings. Then $g$ divides every $f_i$. A common root
not detected by $g$ is either a root of unity or satisfies, for
some \emph{one} nonempty proper subset
$\Lambda\subsetneq\{1,\ldots,N\}$,
\begin{equation}\label{disc:split}
 \gamma_{i0}+\sum_{j\in\Lambda}\gamma_{ij}x^{a_j}=0
                  \qquad\text{for all }i .
\end{equation}

Here is an implementation that accounts for the varying bit length
of the coefficients. Enumerate all full-column-rank matrices $C$
of the indicated dimensions and entry bound. There are constantly
many for fixed $q$. Solve $C\theta=(a_j)_j$ and keep integral
solutions. Each solution is unique for its matrix and has
$O_q(1+\log D)$ bits per coordinate. The resulting maps
$\psi,\phi_1$ include a pair guaranteed by the theorem.
For each pair clear Laurent monomials and compute $G$ up to units.
The degrees and number of variables are bounded by constants.
For example, recursively take coefficient contents and run the
Euclidean algorithm in one variable over the rational-function
field in the others, clearing denominators and taking primitive
parts by Gauss's lemma. The number of rational operations and
intermediate degrees are bounded in terms of $q$, so this has
polynomial bit cost. Substitute the powers specified by $\theta$
and collect equal exponents. The result cannot vanish identically,
since specialization preserves divisibility and every $f_i$ is
nonzero. If it has at least two terms, it has a nonzero complex
root and we accept. This implication works for every candidate
matrix. We need the residual alternative only for the guaranteed
pair. No dense expansion of the substituted powers is required.

\smallskip\noindent\textit{Roots of unity.}
We recall the elementary argument behind the bound on a minimal
vanishing sum. Suppose $r\le q$ nonzero rational multiples of roots of
unity sum to zero without a nonempty proper zero subsum. Divide
the phases by the first phase, and let $M$ be the order of the
group generated by the resulting phases. For $p^e\Vert M$, write
each as a power of a primitive $p^e$-th root times a root of order
dividing $M/p^e$. Group by the power modulo $p$, with coefficients
in $\Q(\zeta_{M/p})$. If $e\ge2$, the primitive $p^e$-th root has
degree $p$ over this field by the cyclotomic degree formula.
Every group must sum to zero, so minimality allows only one
nonempty group. Since one phase is one, this contradicts the
definition of $M$. If $e=1$, the degree is $p-1$ and the only
relation up to scale has all coefficients equal. They cannot all
be zero by the same argument, so $p\le r$. Thus $M$ divides
$P_q=\prod_{p\le q,\ p\ {\rm prime}}p$.

Enumerate all partitions of the terms of each equation into blocks
of at least two terms. For a simultaneous choice of partitions
let $d$ be the gcd of all within-block exponent differences. It is
positive. At a common root of unity $\xi$, taking the blocks to
be minimal zero sums shows that $\xi^d$ is a $P_q$-th root of
unity. For each $\omega^{P_q}=1$ and each block with least
exponent $e_*$, test
\[
                \sum_{e\ \mathrm{in\ the\ block}}
                         c_e\,\omega^{(e-e_*)/d}=0 ,
\]
where $c_e$ is the coefficient in the corresponding equation.
If all tests pass for one choice, any solution of $\xi^d=\omega$
is a common root. The computation takes place in a fixed cyclotomic
field and the powers reduce modulo $P_q$.

\smallskip\noindent\textit{The residual alternative.}
For each $\Lambda$ in \eqref{disc:split} require both the selected
part and its complement to vanish, in every equation at once.
Drop empty parts and recurse. Solutions of the resulting system
satisfy the original equations. Conversely any remaining common
root satisfies one such system. The total number of terms stays
the same, while the number of nonempty equations strictly increases.
Indeed every selected part contains its constant term and some row uses
a column outside $\Lambda$. This is the reason for the separate
translations at the start of each call. The recursion depth,
branching and number of calls are bounded in terms of $q$.
Translations, gcd reductions and splittings keep all bit lengths
polynomial. This proves the lemma.
\end{proof}

\subsection{Recovering the sign}\label{disc:normal}
\begin{proof}[Proof of \Cref{disc:main}]
Apply \Cref{disc:gcd} to $f$ and $xf'$. The coefficients
$e_jc_j$ have polynomial bit length. To verify the normalization
and to see why this test is exact, write $f=c_0+h$ with the
coefficients regarded for now as independent variables.
The derivative $h'$ has a zero of order $a-1$ at zero (order
zero is allowed). Its remaining $D-a$ roots $\gamma$ are generically
simple, as one sees by keeping only the terms of degrees $a,D$.
For the ordinary discriminant defined by squared root differences,
the resultant formula gives
\begin{equation}\label{disc:critical}
 \operatorname{Disc}(f)=
 (-1)^{D(D-1)/2}D^D c_m^{D-1}c_0^{a-1}
 \prod_{\gamma\ne0,\ h'(\gamma)=0}(c_0+h(\gamma)).
\end{equation}
The generic critical values in this product are nonzero and
pairwise distinct. Indeed, differentiate a putative identity
$h(\gamma)=0$ or $h(\gamma)=h(\eta)$ over the coefficient
function field with respect to each $c_j$ for $j>0$.
The derivations extend to the algebraic roots in characteristic
zero. The chain-rule terms vanish, so $\gamma^{e_j}=0$ or
$\gamma^{e_j}=\eta^{e_j}$ for all $j$. The first is impossible,
and the second gives $\gamma=\eta$ by the gcd condition.

The incidence variety $f(x)=xf'(x)=0$, $x\ne0$, is irreducible
because one can solve for $c_0,c_1$ using $x,c_2,\ldots,c_m$ as parameters.
Its projection has generically finite fibres since a nonzero
polynomial has finitely many roots. Its closure is consequently
an irreducible hypersurface. The factors from nonzero critical
points in \eqref{disc:critical} describe this hypersurface over
the generic coefficient field, with multiplicity one by distinctness
of the critical values. Any further factor independent of $c_0$
divides the leading coefficient in $c_0$, namely a constant times
$c_m^{D-1}$. Reversing the polynomial preserves the ordinary
discriminant and gives the exponent $D-b-1$ at $c_m=0$.
Substitution of $1+x^D$ now fixes the sign. For some $C>0$,
\[
 \operatorname{Disc}(f)=(-1)^{D(D-1)/2} C\,
 c_0^{a-1}c_m^{D-b-1}\Delta_A(f).
\]
Both end coefficients of the input are nonzero. Thus the common-root
test decides vanishing, including any repeated nonreal pair.

In the squarefree case use \Cref{sp:main} on \eqref{disc:form}.
The Vandermonde on the roots changes under conjugation by one
transposition per conjugate pair. Its square has sign
$(-1)^{(D-R)/2}$, and the leading coefficient occurs to an even
power in the ordinary discriminant. This gives \eqref{disc:sign}.
All remaining powers of signs require only parity tests.
\end{proof}

\paragraph{An example of the sign convention.}
For $f=1+x-x^2-x^3=(1-x)(1+x)^2$, the multiple-root test returns
zero. In contrast, $1+x+x^2+x^3=(1+x)(1+x^2)$ has one real root
and one conjugate pair. The ordinary discriminant is negative.
Here $a=1$, $b=2$ and $D=3$, so the sign in \eqref{disc:sign}
is positive, in agreement with the normalization at $1+x^3$.

\subsection{A direct multiple-root test for four terms}\label{disc:four}
For the original tetranomial question the following calculation
can replace \Cref{disc:gcd}. In conjunction with the direct
four-term count in \Cref{sp:small} and the interval reduction,
it avoids both the higher-dimensional common-factor argument
and the tables of \Cref{sp:series}.

\begin{proposition}\label{disc:voutier}
Suppose \eqref{disc:form} has four terms. Let $\ell$ be the
maximum of two and the binary lengths of $D$ and the coefficient
magnitudes. A multiple root which is not a root of unity forces
$D<1296\ell^8$. Every multiple root which is a root of unity is
a twelfth root of unity.
\end{proposition}

\begin{proof}
Let $\xi$ be a multiple root and put $z=\xi^D$. The two equations
$f(\xi)=\xi f'(\xi)=0$ give
\[
 \xi^a=\frac{(D-b)c_3 z-bc_0}{(b-a)c_1},\qquad
 \xi^b=\frac{ac_0-(D-a)c_3 z}{(b-a)c_2}.
\]
The two affine functions of $z$ and $z$ itself have three
distinct zeros. For $v=\lfloor\sqrt D\rfloor$ the $(v+1)^2>D$
residues $ia+jb\bmod D$ with $0\le i,j\le v$ include a repetition.
Taking differences gives a nonzero row $(r,s,t)$ with
$ra+sb+tD=0$, $|r|,|s|\le v$ and $|t|\le2v$. Substitute the
three functions in $(\xi^a)^r(\xi^b)^s z^t=1$ and clear
denominators. The resulting integer polynomial $H$ is nonzero
since the zeros of the three functions are distinct.
For the coefficient sum norm, each affine numerator and each
denominator contributes at most $2^{2\ell+1}$ per factor, so
\[
 \|H\|_1\le 2(2^{2\ell+1})^{4\sqrt D},
 \qquad \log\|H\|_1\le9\ell\sqrt D .
\]
The gcd condition and the displayed formulas imply
$\Q(\xi)=\Q(z)$, of degree $d\le D$. The primitive minimal
polynomial of $z$ divides $H$. By multiplicativity of Mahler
measure, its lower bound one on nonzero integer polynomials,
and the unit-circle bound,
\[
            Dd h(\xi)=d h(z)\le\log\|H\|_1 .
\]
For a nontorsion root of degree $d\ge2$, Voutier's bound
\cite[Corollary 2]{Voutier} gives
$d h(\xi)>2/\log^3(3d)>1/(4\ell^3)$. The last lower bound also
holds in degree one by $h(\xi)\ge\log 2$. Combining the estimates
gives $\sqrt D<36\ell^4$ as claimed.

If $\xi$ is a root of unity, delete any one term by using
$xf'-e_j f$ at $\xi$. The remaining three phases satisfy a linear
relation with nonzero integer coefficients. Move one term to
the right and take squared moduli. For the ratio $\rho$ of the
other two phases, $\rho+\rho^{-1}$ is a rational algebraic integer
in $[-2,2]$, so $\rho^{12}=1$. Any pair can be retained, and
$\gcd(a,b,D)=1$ implies $\xi^{12}=1$.
\end{proof}

Below the degree bound one may use dense gcd. At or above it,
reduce the two polynomials $f,xf'$ modulo $x^{12}-1$ and test for
a common root with $x^{12}-1$. The pigeonhole argument is only
used in the proof of the bound. The algorithm never enumerates
the residues in it.

\subsection{The order of the real roots in a cluster}\label{ord:cluster}

The counts by multiplicity alone might leave the order of a simple
and a double root undetermined. The local computation used for
\Cref{sp:main} already records this information.

\begin{lemma}[Ordered multiplicities]\label{ord:list}
Fix $t$ and let $f$ be a nonzero polynomial
as in \eqref{sp:input}. In deterministic polynomial bit time one
can compute the list
\[
 \bigl((\sgn \xi_1,\ord_{\xi_1} f),\ldots,
       (\sgn \xi_s,\ord_{\xi_s} f)\bigr),
 \qquad \xi_1<\cdots<\xi_s,
\]
where the $\xi_i$ are all the distinct real roots of $f$.
The multiplicities are written in binary.
\end{lemma}

\begin{proof}
Apply the general cluster algorithm of \Cref{sp:local} even for
small term bounds. Each local list is ordered by \Cref{sp:pattern}.
On an open branch of \eqref{sp:branch} all roots have the same sign
in the original coordinate. Keep their multiplicities in local order.
The discs meet the line in disjoint intervals. Ordering their
centres by \Cref{sp:low} therefore orders the local lists. There are
no further real roots on that grid interval. For intervals without a tail, \Cref{sp:low}
already gives the desired list. Concatenate in grid order on each
open branch of \eqref{sp:branch}, omitting $w=0$, and reverse that
branch list if $\varepsilon\sigma<0$. Insert the roots at $-1,0,1$
by the separate tests of \Cref{sp:scales}. This gives the stated
list with the bit cost of the counting proof up to a change of its
fixed polynomials.
\end{proof}

\subsection{Simultaneous sign determination on the line}\label{ord:line}

\begin{theorem}[Ordered sign table]\label{ord:table}
Fix $t$ and allow any number of univariate
integer polynomials, each with at most $t$ nonzero terms in binary
sparse representation. In deterministic polynomial time in the
total bit length one can do all of the following.
\begin{enumerate}[label=\textup{(\roman*)}]
\item List the union of the real roots of the nonzero polynomials
in increasing order, recording all coincidences and the individual
multiplicities. Represent each point by an input polynomial and
its rank there among distinct real roots.
\item Give the sign vector of all the polynomials at each listed point
and throughout each complementary interval, including unbounded ones.
\item For a Boolean combination of sign conditions on these inputs,
decide nonemptiness and give all connected components, with endpoint
inclusion and the same representation of finite endpoints. Here
the length of the formula counts towards the input length.
\end{enumerate}
\end{theorem}

\begin{proof}
Record an identically zero input by a constant zero column and
work with the other inputs. Increase $t$ to at least two. For any
nonzero input $f$ and any $\xi\ne0$, write $m_f(\xi)=\ord_\xi f$,
allowing zero. Then $m_f(\xi)<t$. Indeed, if $f$ has $n$ terms,
the values of $(x\,\dd/\dd x)^j f$ at $\xi$ for $0\le j<n$
are the Vandermonde matrix on its exponents times the vector of
its term values. This vector is nonzero.

For each pair $f,g$ form
\[
                   H=f\,g^t .
\]
Expansion gives at most $t^{t+1}$ terms before collection, and
the coefficients and exponents still have polynomial bit length.
Apply \Cref{ord:list} to $H$. At each nonzero point on its list,
\[
 \ord_\xi H=m_f(\xi)+t\,m_g(\xi).
\]
The remainder and quotient upon division by $t$ recover the two
multiplicities. At zero use the least exponents of $f,g$ directly.
Scanning this list and advancing each rank precisely when its
multiplicity is positive gives the exact merge of the two lists,
including equalities.

Use \Cref{ord:list} also on the individual inputs. The pairwise
merges compare every two root identifiers, so sorting and merging
equal identifiers gives (i). For (ii), start on the rightmost
interval with the signs of the leading coefficients. At a point set
the vanishing entries to zero, retaining the other signs. On the
interval immediately to its left reverse the previous interval
signs exactly in the entries of odd multiplicity. If the union is
empty, the whole line is one interval. Finally evaluate the formula
on the successive intervals and points. Each maximal consecutive
run of true cells is a component, possibly a single point.

With $s$ input polynomials there are $O(s^2)$ pair computations
and $O_t(s+1)$ cells, since the number of distinct real roots per
input is bounded in terms of $t$ by \eqref{sp:branch} and Rolle's
theorem. Even a full sign vector per cell has polynomial total cost.
Only the sparsity bounds $t$ and $t^{t+1}$ enter the choices of
finite tables.
\end{proof}

For example, the factors $f=2x-1-x^D$ and $g=2x-1-3x^D$ in
the first row of \Cref{sp:six} give the successive multiplicities
$1,3$ for $fg^3$ on the short interval there. They identify the
first root as belonging to $f$ and the second to $g$, even though
every intervening rational has denominator greater than $2^{D-2}$.

\begin{corollary}[Rational powers of sparsely specified numbers]\label{ord:powers}
Let $\alpha,\beta>0$ each be specified by
a nonzero polynomial as in \eqref{sp:input} and a rank among its
distinct positive roots. For fixed $t$ and arbitrary binary rationals
$u,v$, the sign of $\alpha^u-\beta^v$ is computable in deterministic
polynomial time in the total bit length.
\end{corollary}

\begin{proof}
Raise both sides of the comparison to a common positive denominator.
A zero exponent gives the number $1$, represented by $X-1$ with
exponent one. To remove a negative exponent replace the base by its
reciprocal. For a defining polynomial $f$ use $X^{\deg f}f(1/X)$
and reverse the positive ranks, whose total is given by
\Cref{sp:main}. We are left with $\alpha^n$ and $\beta^m$ for
positive integers $n,m$. Taking positive $mn$-th roots reduces
the comparison to
\[
                       \alpha^{1/m}\quad\text{and}\quad\beta^{1/n}.
\]
For defining polynomials $f,g$ these have the original positive
ranks in $f(X^m)$ and $g(X^n)$, respectively. Both substitutions
preserve sparsity and require only binary multiplication of exponents.
Apply \Cref{ord:table}, using the positive parts of the lists.
The algebraic degrees of the bases can be exponential in the input
length.
\end{proof}

\begin{corollary}[Real roots of a gcd]\label{ord:gcd}
In the setting of \Cref{ord:table}, suppose at least one
input is nonzero and put $G=\gcd_i f_i$. In deterministic polynomial
bit time one can count the distinct real roots of $G$ in any
interval of \Cref{sp:main}, classified by sign and exact multiplicity.
Only multiplicities with positive counts need be listed. One can
also round a real root of $G$ by rank, with or without repetitions,
under the conventions and cost bound of \Cref{sp:round}.
\end{corollary}

\begin{proof}
Omit the zero inputs. At each listed point take the minimum of all
the multiplicities, using zero for a nonvanishing input. Keep the
positive minima, which are exactly the multiplicities in $G$.
This includes the origin, whose multiplicity may be exponentially
large. For a rational endpoint $a/b$ with $b>0$, append $bx-a$ to
the sign computation solely to locate the cut. Thus strict and
weak prefix counts, weighted or unweighted, are available. The
searches and midpoint test of \Cref{sp:round} apply using any
nonzero input for the modulus bounds on nonzero common roots.
No coefficient of $G$ is needed.
\end{proof}

\section{Zero sums and affine lattices}
\label{unit:section}

A sum of powers can vanish for all values of an integer parameter.
For example, $2^n+2^n=2^{n+1}$ leaves $n$ unrestricted. Even
after removing a common power, separate groups of terms can
cancel independently. To see the arithmetic issue, divide by one
monomial and consider a vanishing sum in which no proper nonempty
subsum vanishes. We will bound the \emph{values} of its remaining
exponents. A bound just on their bit lengths would not suffice for
the polynomial-time enumeration by a box search below.

Write $g^v=\prod_{j=1}^r g_j^{v_j}$ for an integer row $v$ and
nonzero algebraic numbers $g_j$. The tuple $g$ is independent
modulo torsion if $g^v$ can be a root of unity only for $v=0$.
The size parameter $B$ below bounds individual degrees and
absolute logarithmic heights. It need not bound the heights of
the powers being tested.

\begin{theorem}[Exponent bound for a minimal zero sum]\label{unit:main}
There is a computable integer $C(r,m)$ with
the following property. Let $B\ge2$. Let $g_1,\ldots,g_r$ be
independent modulo torsion, and let $c_0,\ldots,c_m$ be nonzero
complex algebraic numbers. Suppose the degrees and logarithmic
heights of all the $g_j,c_i$ are at most $B$. If $u_i\in\Z^r$,
$u_0=0$, and
\begin{equation}\label{unit:minimal}
 \sum_{i=0}^m c_i g^{u_i}=0,\qquad
 \sum_{i\in J}c_i g^{u_i}\ne0
 \quad(\varnothing\ne J\subsetneq\{0,\ldots,m\}),
\end{equation}
then
\[
                    \max_i\|u_i\|_\infty\le B^{C(r,m)} .
\]
For fixed $r,m$ all these normalized solutions can be listed
in deterministic polynomial bit time from dense minimal polynomials
and isolating data specifying the embeddings.
\end{theorem}

For arbitrary $u_0$, subtraction of $u_0$ from each exponent row
gives the corresponding bound on differences. We take the
generators as data. The result carries no cost estimate for
computing generators of the unit group of a number field given
only the field and a set of places. Related effective results on
unit equations and torus intersections are given in
\cite[Theorems 3.1 and 3.4]{Goel}. Here we use lifting and keep
track of the joint dependence on degree and height as the input
field varies.

Two estimates are needed. First, \Cref{thm:relative} bounds the real
parts of logarithms of the normalized powers. Choosing branches then
bounds their imaginary parts. Second, \Cref{unit:short} gives a small
integer relation among the resulting logarithms. We will eliminate
one logarithm at a time, keeping the remaining exponents small in
\emph{value}. The next lemma allows a growing number of terms so
that the same argument will also work in \Cref{laur:section}.

\subsection{Eliminating logarithms with small coefficients}\label{unit:exact-sec}
We use the principal value $\operatorname{Log}$ with argument
in $(-\pi,\pi]$. Put
\[
 \lambda=(\operatorname{Log}g_1,\ldots,
            \operatorname{Log}g_r,\ii\pi),\qquad l=r+1 .
\]
Independence modulo torsion makes these $l$ entries rationally
independent. Exponentiating an integer relation and squaring
first removes the last entry. The last coefficient must then
also vanish. The extra coordinate lets us shorten the imaginary
part of a logarithm without any restriction on branches.

\begin{lemma}[Elimination of bounded logarithms]\label{unit:elimination}
Fix $r,a\ge1$. Let $Y\ge2$, let $g$ be
independent modulo torsion, and let $y_i=U_i\lambda$ for
$U_i\in\Z^l$, $1\le i\le a$. Suppose
\[
  \max(\|\lambda\|_\infty,\|y\|_\infty)\le Y,\qquad
             \log(2+\|U_i\|_\infty)\le Y .
\]
Let $1\le D\le Y$ be an integer. Consider a zero sum
\begin{equation}\label{unit:elimsum}
                  \sum_{\nu\in E} d_\nu
                     \exp(v_\nu\cdot y/D)=0
\end{equation}
with no nonempty proper zero subsum. Here $|E|\le Y$,
$v_\nu\in\Z^a$, $\|v_\nu\|_\infty\le Y$, and the list of rows
includes $0$ and each of $D e_i$ for the standard basis $e_i$.
All $d_\nu,g_j$ are nonzero, of logarithmic height at most $Y$,
in a common number field of degree at most $Y$.
Then $\max_i\|U_i\|_\infty\le Y^{C_0(r,a)}$ for a computable
integer $C_0(r,a)$.
\end{lemma}

\begin{proof}
Start with $I=\{1,\ldots,a\}$ and denominator $D_*=D$.
At every step the parameter tuple is
\[
              t=(\lambda/D_*,(y_i/D_*)_{i\in I}).
\]
Represent every original exponent $v_\nu\cdot y/D$ by an integer
linear form in the current tuple. Retain the zero row for the
marked zero exponent, and for each remaining marked $y_i$ use
$D_*$ times its own coordinate. We maintain
\[
 D_*,\quad\text{all absolute values of the entries of the
 representing rows}\quad\le Y^{O_{r,a}(1)}.
\]
Initially these bounds hold by hypothesis. The rows $U_i$ may
at this point have exponentially larger entries.

Suppose $I\ne\varnothing$. We claim that every selection of
$s=l+|I|$ coordinates from $(t,\exp t)$ satisfies a nonzero
polynomial equation with common budget $X=Y^{O_{r,a}(1)}$.
There are three possibilities.
\begin{enumerate}
\item If $e^{\lambda_j/D_*}$ is selected, use $Z^{D_*}-g_j$
or $Z^{D_*}+1$ for the last coordinate.
\item If at least $l+1$ arguments are selected, express those
arguments as integer rows on $\lambda/D_*$. These rows are
standard basis vectors or some of the original $U_i$.
A nontrivial dependence is obtained by choosing independent
rows and using a nonzero maximal minor to clear the denominators
of the coordinates of one additional row. For rank zero use a
single coordinate. Each determinant has logarithmic height
$O_{r,a}(Y)$, which suffices for the coefficients of a linear test.
\item Otherwise all the exponentials $e^{y_i/D_*}$ for $i\in I$
are present. Use the maintained forms in \eqref{unit:elimsum}
to make a Laurent polynomial in these coordinates. Its coefficients
are sums of the $d_\nu$ times powers of the $e^{\lambda_j/D_*}$.
The latter elements enlarge the field degree by a factor at most
$D_*^l$. The logarithmic heights of each summand are polynomial in
$Y$, and summing at most $Y$ such terms retains a polynomial
bound. Clearing negative exponents costs only polynomial degree.
The polynomial cannot be formally zero. Indeed, group its original
terms according to their Laurent exponent rows on the remaining
variables. The marked constant and a marked $y_i$ lie in distinct
groups. Formal vanishing would give a proper zero subsum.
\end{enumerate}
These estimates have no exponent depending on $|E|$.
Increasing $X$ to dominate $Y$ also gives the graph size bounds.
The large original $U_i$ were used as coefficients of linear
tests in the second case. Only the maintained small rows were
used as powers of variables in the third case.

Apply \Cref{unit:short}. The norm of $t$ is at most $Y$, so the
resulting row $q$ has polynomially bounded entries by
\eqref{unit:onecol}. Some coefficient, say $q_j$, on a $y$-slot
is nonzero by independence of $\lambda$. Delete that slot and
replace $D_*$ by $D_*|q_j|$. If $\widehat t$ is the new tuple
with the surviving labels, the old coordinates satisfy
\[
 t_i=|q_j|\widehat t_i\quad(i\ne j),\qquad
 t_j=-\sgn(q_j)\sum_{i\ne j}q_i\widehat t_i .
\]
This is an integral substitution with polynomially bounded entries.
It preserves all marked rows still required and the representation
of every original exponent. There are at most $a$ substitutions.

At termination the marked $y_i$, including the deleted ones,
are integer forms on $\lambda/D_*$ with coefficient rows of
polynomial size. By independence these rows are precisely $D_* U_i$.
This proves the bound. All enlargements of the budget were sums,
products and fixed powers, with at most $a$ uses of a computable
threshold on dimensions at most $l+a$. This gives the asserted
computable exponent.
\end{proof}

The dependence on the actual scale in \eqref{unit:onecol} is
essential to this argument. Replacing the factor $\max(1,\|t\|_\infty)$
by $e^X$ would allow exponentially large coefficients in the substitution.

\subsection{Bounding the exponents and listing the solutions}

\begin{proof}[Proof of \Cref{unit:main}]
We may assume $r,m\ge1$, since an empty exponent row has norm
zero and a single nonzero term cannot vanish. Put
\[
 H=\max_i\|u_i\|_\infty,\qquad Y=B+\log(2+H),\qquad
 w_i=c_i g^{u_i}.
\]
Choose $j$ minimizing $|w_j|$. The sum over $i\ne j$ equals
$-w_j\ne0$ and has no nonempty zero subsum. Apply \Cref{thm:relative}
to this representation, with all additive exponents zero. It gives
\[
      \log\frac{\max_i|w_i|}{\min_i|w_i|}\le Y^{O_{r,m}(1)} .
\]
This is why it suffices to remove just one term. Since $u_0=0$
and $|\log|c_i||\le B^2$, each $\log|g^{u_i}|$ has absolute
value at most $Y^{O_{r,m}(1)}$. Write
\[
    y_i=\operatorname{Log}(g^{u_i})=(u_i,k_i)\lambda,\qquad
    k_i\in 2\Z,\quad |k_i|\le rH+1 \quad(1\le i\le m).
\]
The bound on the imaginary part of a principal logarithm gives
the asserted bound on $k_i$ as well as polynomial size of the
complex numbers $y_i$. The common field of the original algebraic
numbers has degree at most $B^{r+m+1}$. Apply
\Cref{unit:elimination} with $a=m$, $D=1$, the zero row and
the $m$ standard rows, increasing its parameter from $Y$ to a
fixed power of $Y$. We obtain
\begin{equation}\label{unit:absorb}
              H\le (B+\log(2+H))^c
\end{equation}
for a computable $c$ depending only on $r,m$.

For later use, \eqref{unit:absorb} always implies a polynomial bound
in $B\ge2$. If $B\ge\log(2+H)$ we have $H\le(2B)^c$. Otherwise
$H\le(2\log(2+H))^c$. On the shells $2^{j-1}\le H<2^j$,
$2^{j-1}>(2(j+2))^c$ eventually holds and persists once
$j\ge4c+2$ and the inequality holds, by comparing the ratios of
successive terms. This gives a computable bound depending only
on $c$, absorbed by increasing the power of $B$.

For fixed $r,m$ the dense input length bounds the degrees and
logarithmic heights polynomially. Enumerate the box in the theorem.
It contains polynomially many tuples. After clearing negative
powers, each required equality or inequality to zero is an explicit
polynomial test of polynomial degree on a fixed number of specified
algebraic numbers. Use the real and imaginary parts and their
isolating conditions in \Cref{in:rcf}. There are at most $2^{m+1}$
subsets to check per tuple. This gives a polynomial bit algorithm
including the list itself, with the same effectivity convention as
\Cref{unit:short}.
\end{proof}

\subsection{Torsion and affine exponent constraints}

\begin{lemma}[Separating the torsion factors]\label{unit:torsion}
From a finite tuple of nonzero algebraic
numbers one can compute an integral unimodular change of
multiplicative generators giving roots of unity and a tuple
independent modulo torsion. In fixed tuple size, the entries
of the change and its inverse, the torsion orders and the
logarithmic heights and degrees of the resulting generators
are bounded polynomially in an upper bound $B\ge2$ for the
input degrees and logarithmic heights. With the encoding of
\Cref{unit:main} this can be done in polynomial bit time.
\end{lemma}
\begin{proof}
For a tuple of length $r$ form $\lambda$ as above without assuming
independence. A nonzero relation modulo torsion is equivalent to
a rational dependence of the $r+1$ entries of $\lambda$. For
the forward direction take a power killing the root of unity
and use $2\pi\ii\Z$ as the kernel of the exponential.

In the dependent case let $H$ be the smallest maximum norm of a
nonzero integer relation on $\lambda$. For a half-size selection
from $(\lambda,\exp\lambda)$, any exponential coordinate gives
a linear test with an algebraic constant. The all-argument
selection admits the chosen relation, whose coefficient heights
are at most $\log(2+H)$. The size of each argument is at most
$B^2+\pi$ by the height bound. With a budget polynomial in
$B+\log(2+H)$, \Cref{unit:short} yields
$H\le(B+\log(2+H))^{O_r(1)}$. By the argument after
\eqref{unit:absorb} we may search a box of polynomial radius.
It suffices to test $g^v=\pm1$ for a nonzero integer $v$ in
this box. A dependence has nonzero first $r$ entries as a vector,
and exponentiating it gives such a test. Conversely a successful
test certifies dependence modulo torsion.

If there is a successful $v$, put $h=\gcd_i|v_i|$. Complete
$v/h$ to a unimodular row basis. Its first generator has order
dividing $2h$. Keep it as a torsion factor and recurse on the
other generators. When there is no successful test the remaining
tuple is independent modulo torsion. A positive real tuple gives
only ones as torsion factors. A sequence of at most $r-1$
two-coordinate extended gcd steps gives the completion and its
inverse with entries polynomially bounded for fixed $r$.
The products of the new powers have logarithmic heights bounded
by the sums of the old heights times the absolute powers. They
stay in the original field of degree at most $B^r$. There are at
most $r$ stages, and the order of each torsion factor can be
found by testing divisors up to the bound. All tests may be
made as in \Cref{unit:main} on the original data, using the
known exponent matrices. No exact comparison of logarithms is
needed.
\end{proof}

An affine integer lattice in $\Z^k$ will mean a translate of a
subgroup, specified by an integral base point and integer
generators for the subgroup. The lattice need not have full rank.
Generators can be replaced by a basis by integer row reduction.

\begin{corollary}[Exact zero sets of character sums]\label{unit:lattice}
Consider finitely many equations
on $n\in\Z^k$ of the form
\begin{equation}\label{unit:eq}
             \sum_i c_i g^{p_i+M_i n}=0 ,
\end{equation}
where $p_i\in\Z^r$, $M_i\in\Z^{r\times k}$, and the coefficients
and nonzero generators are algebraic. Their common solution set
is an effectively computable finite union of affine integer
lattices. If the $g_j$ are independent modulo torsion and the
variables are grouped so that the $j$-th exponent uses only the
$j$-th group, each piece can be taken to be a direct product
over those groups. The number of terms and the dimensions need
not be fixed for computability.
\end{corollary}
\begin{proof}
First suppose the generators independent modulo torsion. Omit
zero coefficients. At any solution one can successively remove
minimal nonempty zero subsums to partition each equation into
minimal blocks. Enumerate the finitely many partitions. In each
block divide out the power of a reference term, leaving its
coefficient unchanged. By \Cref{unit:main} all differences of
the exponent vectors from the reference are drawn from an
effective finite list. For every choice test the resulting
constant equations and minimality over the algebraic numbers.
For a successful choice impose the affine integer equations giving
these exponent differences. The same unknowns are used across
all blocks and equations. Integer elimination gives either an
empty set or one affine lattice. All its points satisfy the
equations, and the partition argument proves exhaustiveness.
In the grouped case the integer equations for each component
involve a separate block of unknowns.

For general generators use \Cref{unit:torsion} and express each
power in the new generators. Split into residues of the torsion
exponents modulo the corresponding orders. On each piece the
roots of unity enter the algebraic coefficients. Intersect the
resulting lattices with the residue constraints, for example
using slack integer variables and then projecting. Empty sums
impose no conditions. All enumerations are finite with computable
bounds.
\end{proof}

For example, the solutions of $2^a+2^b=2^c$ in integers
form the single line $(a,b,c)=(h,h,h+1)$. Dividing by the
smaller power of two rules out unequal exponents on the left
by parity. In general several blocks and torsion residues may
contribute, and the resulting lattice union need not be disjoint.
With variable support size, enumerating all partitions can be
prohibitively expensive. We first give a polynomial-time sign
test for many monomials in a fixed number of products. We then use
it to avoid the partition search altogether.

\subsection{Many monomials in a fixed number of generators}\label{sec:mixed}

Fixed sparsity allowed a new precision budget for each additional
term. Applying that argument to a polynomial number of terms
could entail a polynomial number of nested powers. We instead
increase the budget only when the rational rank of an exponent
matrix increases. We use \Cref{gap:freeze} here. The appeal to a
zero-or-gap result is made on a whole polynomial of controlled
degree, so the proof differs from a termwise application of
\Cref{sign:powers}.

\begin{theorem}[Mixed sign evaluation]\label{thm:rank}
Fix $s,r$ and let
\[
 x_j=\exp(\gamma_j)\prod_{\ell=1}^r a_\ell^{M_{j\ell}}
 \quad(1\le j\le s),\qquad a_\ell\ne0 .
\]
The parameters $\gamma_j,a_\ell$ are algebraic and $M$ is an integer
matrix in binary. Let $P$ be an explicit polynomial in $s$ variables
of degree $D$ with rational coefficients. The two signs of the real
and imaginary parts of $P(x)$ can be computed in deterministic
polynomial bit time. The same holds for
algebraic coefficients given in one effective field as specified
below. The number of monomials may grow.
\end{theorem}

Individual algebraic parameters may be specified by dense minimal
polynomials and isolating data for their chosen embeddings. We use
standard polynomial-time arithmetic and approximation for algebraic
numbers \cite[pp.~7--8]{OW}. Equivalently, the theorem requires
polynomial bounds on the joint degree, individual logarithmic
heights and the logarithms of moduli and inverse moduli of the
nonzero data, together with polynomial-time zero tests and
approximations in the indicated representation. In the common-field
version these requirements include the results of collecting like
terms. For a fixed number of parameters the joint degree bound follows by
multiplication. For many coefficients one can use, for example, a
power basis of a given primitive element of polynomial degree and
height with polynomial-bit rational entries. Reduction modulo its
minimal polynomial is exact, and the basis entries and their
derivatives have polynomial logarithmic size on its unit neighbourhood.
These facts give the required bounds by the product formula and
by evaluation with polynomially many guard bits.

\begin{proof}\textit{A sign gap on a rational span.}
We prove the theorem for the real part, using $-\ii P$ for the
imaginary part. Clear rational denominators by a positive factor if
desired and remove zero coefficients. Constants can be treated
directly. Denote the support by $\mathcal A$, the input length by $N$,
and choose $B=\poly(N+1)$ such that $\sum|c_\nu|\le2^B$. Write
\[
 \ell_j=\log|x_j|=\RePart\gamma_j+\sum_\ell M_{j\ell}\log|a_\ell|,
 \qquad \tau_j=x_j/|x_j|.
\]
The dot product $\nu\cdot\ell$ can be evaluated to absolute error
$1/4$ in polynomial time by \Cref{lem:numerics}. Among terms still
present choose a maximizer $\nu_0$ of these approximations, breaking
ties lexicographically. Hence $(\nu-\nu_0)\cdot\ell\le1/2$ for every
remaining $\nu$. Divide by the positive number $|x^{\nu_0}|$.

Take a list of linearly independent differences $v_i$ of the form
$\nu-\nu_0$ with $|v_i\cdot\ell|\le R$, initially empty.
Let $W$ be its rational span, of dimension $q$. Include every term
with $\nu-\nu_0\in W$. The real part of the normalized sum of these
terms is
\[
       S_W=\RePart\sum_{\nu-\nu_0\in W}
             c_\nu\tau^\nu\exp((\nu-\nu_0)\cdot\ell).
\]
All sums are restricted to still present terms. We claim, for
$R$ at least a suitable polynomial in $N+1$, that
\begin{equation}\label{eq:rankgap}
            S_W=0\qquad\text{or}\qquad |S_W|>2^{-p(R)}
\end{equation}
with a fixed polynomial $p$. Suppose $q>0$. Choose a nonzero maximal
minor of the matrix of rows $v_i$ and let $\Delta$ be its absolute
value. For every included difference $v$, Cramer's rule gives
\[
 \Delta v=\sum_i b_i(v)v_i,\qquad
 \Delta,\ |b_i(v)|\le q!\max(1,D)^q,\qquad b_i(v)\in\Z.
\]
Set $y_i=\exp((v_i\cdot\ell)/\Delta)>0$. Then
$\exp(v\cdot\ell)=\prod y_i^{b_i(v)}$, with no ambiguity of
branches. These new generators have arguments
$v_i\cdot\RePart\gamma/\Delta$ and shift bases
$|a_j|^{1/\Delta}$ with exponents $(v_i M)_j$. If the original joint degree is $d$, adjoining the
complex conjugate field first gives degree at most $d^2$. The $r$
positive radicals cost a further factor at most $(2\Delta)^r$. Heights of positive $\Delta$th roots are
divided by $\Delta$. All algebraic budgets remain polynomial and
$|\log y_i|\le R$.

Represent $\tau_j$ by argument $\ii\ImPart\gamma_j$ and bases
$a_\ell/|a_\ell|$. Express $S_W$ by adding the conjugate expression
and dividing by two. Conjugation inverts $\tau_j$ and fixes $y_i$.
Introduce inverse coordinates by changing the signs of the arguments
and exponents. The result is an ordinary polynomial of polynomial
degree and coefficient height in a fixed number of generators.
In the case $q=0$ only the phase generators are needed. If the polynomial
is formally zero so is the value. Otherwise \Cref{gap:freeze} gives
\eqref{eq:rankgap}. The auxiliary roots are needed only in the proof
of this bound.

\smallskip\noindent\textit{Finding the sign.}
Put $g=2^{-p(R)}$. We can enclose $S_W$ with error $<g/8$. Indeed
$|v\cdot\ell|\le q q!\max(1,D)^q R$ inside the span (zero in rank
zero). The coefficients and number of operations have logarithms
bounded by a polynomial in $R$. Use \Cref{lem:numerics} for the
real exponentials. For the rotations $\tau_j$, use binary powers
of unit-modulus numbers and the imaginary exponentials. A product
of two approximate unit-modulus factors with individual errors
at most $\epsilon\le1$ has error at most $3\epsilon$ before rounding.
The number of levels of squaring is bounded by the exponent bit
length. These estimates give the claimed precision in polynomial
time.

Test $|S_W|$ against $g/2$ using the approximation. If the exact
value is zero, delete all included terms and restart with the
original budget. This is safe for the real part since the scaling
was positive. If no terms remain, return zero. If $S_W\ne0$ and
no other terms remain, return its sign. Otherwise use the previous
approximate log moduli. If the maximum excluded approximate difference
is less than $-p(R)-B-4$, the excluded terms have total modulus
at most $2^B e^{-p(R)-B-3}<g/4$. The sign is final. If the test
fails, the maximizing excluded difference lies outside $W$ and
has absolute log ratio at most $p(R)+B+5$. Append it to the
independent list and take $R'=R+p(R)+B+6$. In one run this can
happen at most $s$ times. Every restart deletes at least one term
and resets all precisions, so the total bit cost is polynomial.
\end{proof}

\subsection{Polynomial-time lattice descriptions in fixed dimension}
\label{laur:section}

In \Cref{unit:lattice} one could try all pairs of monomials in
place of all partitions if one knew how far apart their exponent
vectors could be in a minimal block. The exponent in
\Cref{unit:main} depends on the size of the block. We now replace
this dependence by a bound on the dimension of the support.
This will allow both the number of equations and the number
of integer parameters to vary.

\begin{theorem}[A polynomial list of affine lattices]\label{laur:main}
Fix positive integers $s,r$.
Let $g_1,\ldots,g_r$ be nonzero complex algebraic numbers and let
$M(n)$ be an $s$ by $r$ matrix of integer affine forms on
$n\in\Z^k$. Define
\[
          X_i(n)=\prod_{j=1}^r g_j^{M_{ij}(n)}
                         \qquad(1\le i\le s).
\]
Given a list of explicit polynomials $P_1,\ldots,P_b$ in $s$
variables, one can compute
\[
       \{n\in\Z^k:P_1(X(n))=\cdots=P_b(X(n))=0\}
\]
as a finite union of affine integer lattices in deterministic
polynomial bit time, including the output. All forms are given
by their full binary coefficient lists, so the input charges $k$.
Use the algebraic representations of \Cref{thm:rank}, with
rational coefficients or coefficients in one effectively
presented number field as specified there. Degrees of the
polynomials are charged by value. Negative powers are allowed
with the same convention on absolute degrees.
\end{theorem}

The assertion keeps $s$ and $r$ fixed, even when $k$ is large.
In particular the same matrix of forms is used by all equations.
The following bound will be applied to subsets of their supports,
without first finding those subsets.

\subsubsection{The diameter of a minimal block}

\begin{lemma}\label{laur:diameter}
Let $g$ be independent modulo torsion and let $M$ be any integer
$s$ by $r$ matrix. Suppose
\[
          \sum_{\nu\in E} c_\nu g^{\nu M}=0
\]
is a minimal zero sum, where $E\subset\Z^s$ is finite and nonempty,
the $c_\nu$ are nonzero, and the elements of $E$ are rows.
Let $B\ge2$ bound $|E|$, the norms $\|\nu\|_\infty$, the
logarithmic heights of the $c_\nu,g_j$ and the degree of their
joint number field. Then
\begin{equation}\label{laur:pair}
           H=\max_{\nu,\mu\in E}\|(\nu-\mu)M\|_\infty
                      \le B^{C(s,r)}
\end{equation}
for a computable integer $C(s,r)$.
\end{lemma}
\begin{proof}
Choose $\nu_0$ maximizing $|g^{\nu M}|$ and divide the sum by
$g^{\nu_0 M}$. Write $v=\nu-\nu_0$, let $E_0=E-\nu_0$,
put $\ell_v=\log|g^{vM}|\le0$, and set $Y=B+\log(2+H)$.
The row $\nu_0 M$ itself may be arbitrarily large.

\smallskip\noindent\textit{Enlarging a span.}
Start with the empty list and $R=Y$. Maintain independent
$v_1,\ldots,v_a\in E_0$ with $|\ell_{v_i}|\le R$, and let
$W$ be their rational span. When $W$ misses a support difference,
minimality implies
\[
         S_W=\sum_{v\in E_0\cap W}c_{\nu_0+v}g^{vM}\ne0 .
\]
We claim $|S_W|>\exp(-R^{C_1})$, with $C_1$ depending only
on $s,r$. For $a=0$ this follows from the product formula for
$c_{\nu_0}$. Otherwise take the absolute value $\Delta$ of a
nonzero $a$ by $a$ minor of the rows. Cramer's rule gives
\[
   \Delta v=\sum_{i=1}^a u_i(v)v_i,\qquad
   1\le\Delta\le a!(2B)^a,\qquad |u_i(v)|\le a!(2B)^a
\]
for all included $v$. Set $y_i=\operatorname{Log}(g^{v_iM})$.
Then, for some $\Delta$-th root of unity $\omega_v$,
\begin{equation}\label{laur:omega}
             g^{vM}=\omega_v
                \prod_i \exp(y_i/\Delta)^{u_i(v)}.
\end{equation}
Indeed the $\Delta$-th powers agree. This accounts for the
branch choices even for nonreal generators.

Choose one $\Delta$-th root of each $g_j$ and a primitive
$\Delta$-th root of unity. Each $\exp(y_i/\Delta)$ is a product
of powers of these $r+1$ bases. The exponents on the first $r$
bases are the entries of $v_iM$ of modulus at most $H$, and the
remaining exponent can be taken between zero and $\Delta-1$.
The field degree after adjunction is at most $B\Delta^{r+1}$.
The moduli and inverse moduli of the resulting products are at
most $e^R$. Formula \eqref{laur:omega} represents $S_W$ as a
Laurent polynomial, with coefficients in this field, in at most
$s$ such products. Clearing negative powers gives a polynomial
of degree $R^{O_{s,r}(1)}$ and coefficient heights at most
$R^{O_{s,r}(1)}$. Here the number of summands is at most $B$.
The clearing monomial and its inverse have logarithmic moduli
bounded above by $R^{O_{s,r}(1)}$. Apply \Cref{gap:freeze} with
arguments zero and the indicated shifts. The budget is a fixed
power of $R$ since the binary lengths of the shift exponents
are $O_{s,r}(R)$. Undoing the clearing gives the claim.

If every omitted row had
$\ell_v<-R^{C_1}-B^2-\log|E|-2$, then the omitted sum would
have modulus less than $|S_W|$, since $|c_\nu|\le e^{B^2}$.
Thus an independent row can be added with new budget
$R+R^{C_1}+B^2+\log|E|+2$. At most $s$ enlargements give a
basis for the entire difference span. In particular each final
$|y_i|$ is bounded by $Y^{O_{s,r}(1)}$, using the principal
argument bound.

\smallskip\noindent\textit{Returning to the integer exponents.}
Take $\Delta$ for the final basis. If its size $a$ is zero
then $H=0$ already. Otherwise \eqref{laur:omega} holds for
every $v\in E_0$. The normalized zero sum has exponents
$\sum_i u_i(v)y_i/\Delta$ with coefficients
$c_{\nu_0+v}\omega_v$. For $v=0$ and $v=v_i$ choose $\omega_v=1$
and coefficient rows $0,\Delta e_i$ respectively. These are
exactly the marked terms required in \Cref{unit:elimination}.
All $y_i$ are integer forms on $\lambda$ with first $r$ entries
$v_iM$, and the last coefficients have absolute value at most
$rH+1$. Hence every hypothesis of that lemma holds with parameter
a fixed power of $Y$, even when $|E|$ varies. It follows that each
$\|v_iM\|_\infty\le Y^{O_{s,r}(1)}$. Cramer's formulas give this
bound for all $vM$ and then for their pairwise differences.
Absorb $\log(2+H)$ as in \eqref{unit:absorb} to obtain
\eqref{laur:pair}.
\end{proof}

\subsubsection{Cutting the parameter lattice by pairs}

\begin{proof}[Proof of \Cref{laur:main}]
First let the generators be independent modulo torsion. Choose
one integer $B$ for all the supports as in \Cref{laur:diameter}.
The representation assumptions give such a $B$ of polynomial
numerical size, for instance by the degree product bound for
the fixed list of generators and the field of coefficients.
In the prescribed power basis the height inequalities from
\Cref{sec:input} bound the height of each coefficient by a
polynomial in the description length. Remove zero terms.
For each pair in one support list the constraints
\begin{equation}\label{laur:slices}
           (\nu-\mu)M(n)=b',\qquad
           b'\in\Z^r,\quad \|b'\|_\infty\le B^{C(s,r)} .
\end{equation}
There are polynomially many since $r$ is fixed. They refer to
the original supports, not to expansions after lattice substitution.

Start on the full integer lattice. At a node with affine lattice
$\Lambda=n_0+U\Z^h$, consider each equation separately.
Group its terms by equality of the linear parts of
$\nu M(n_0+Uz)$ as functions of $z$. Within one group the
evaluation at $n_0+Uz$ is its value at $n_0$ times a common
nonzero factor. Check the group sum at $n_0$ by applying
\Cref{thm:rank} to the corresponding subpolynomial, with additive
exponents zero. For Laurent input first multiply by a monomial
to make every exponent nonnegative. This can rotate the value
but preserves simultaneous vanishing of both real and imaginary
parts, and costs only polynomial degree. The entries of $M(n_0)$ are used in binary,
even for a lattice far from the origin.

If every group vanishes, output $\Lambda$. Otherwise choose an
equation with a nonvanishing group. For each constraint
\eqref{laur:slices} from that equation which is nonconstant on
$\Lambda$, recurse on the intersection if nonempty. At each child
we test all the original equations again. To prove completeness
consider a solution $n_*$ in $\Lambda$ and partition the chosen
equation at $n_*$ into minimal zero sums. Some block meets two
different groups, since otherwise each group would vanish at
$n_*$ and hence at $n_0$. By \Cref{laur:diameter} a crossing
pair in that block satisfies one of \eqref{laur:slices} at $n_*$.
The constraint is nonconstant on $\Lambda$ by the grouping rule.
Thus some child retains $n_*$. Soundness follows from the test
at output nodes. The algorithm never enumerates the partitions.

All scalar constraint rows belong to the rational span of the
linear parts of the $sr$ entries of $M$. Each nonempty recursive
step increases the rank of the imposed rows, so the depth is at
most $sr$, even for large $k$. One may recompute the lattice at
a node from the constraints along its path. There are at most
$sr^2$ scalar equations. For clarity, handle one equation at a
time in the current free variables. Apply two-coordinate
unimodular gcd operations to put its row in the form
$(h',0,\ldots,0)$. A nonzero $h'$ gives a divisibility test and
fixes one new coordinate, while a zero row is checked directly.
The running gcd and each new entry combined with it have bit
length bounded by the row input length up to a constant. The
product of $O(k)$ such elementary transformations has polynomial
bit length by the matrix norm bound. As the number of equations
per path is bounded, all matrices, point coordinates and the
number of nodes have polynomial cost. This proves the claim for
independent generators.

For general generators apply \Cref{unit:torsion}. Express the
original products in the new basis, and let $J$ be a common
multiple of the torsion orders, taking their product if needed.
Its numerical size is polynomial for fixed $r$. Split the
$sr$ entries of $M(n)$ into residue classes modulo $J$.
This gives only polynomially many branches. One must not
enumerate residues of all $k$ parameters. In each branch the
torsion factors enter the coefficients.
More explicitly, if $h_j=\prod_i g_i^{A_{ji}}$ is the new list,
then $M'=MA^{-1}$ is the exponent matrix in that list.
After fixing residues, apply the independent case to the free
columns of $M'$ restricted to the current lattice. These are
the columns used for grouping, diameter bounds and cuts. For
instance $(-1)^n$ has no free column and is constant on each
parity class. The torsion factors' common field has
polynomial degree since the roots of unity used here are powers
of products from the original fixed tuple. Their heights are zero.
For the group tests at $n_0$ simply use the corresponding
subpolynomial in the original generators. This avoids any
assumption about constructing a new power basis. If all
generators were torsion, one such evaluation suffices per
equation per branch.

One can implement the entry congruences by adjoining one integer
variable per congruence and one scalar equation. In the enlarged
lattice the extra variables are determined by $n$, so projection
is injective on this lattice. Its projected generators describe
the required lattice of parameters. The rank bound for subsequent
cuts still applies to the linear parts of $M$ restricted to that
lattice. This completes the polynomial time and output bounds.
\end{proof}

There is a second test for vanishing of a group in the independent
case. Join two of its exponent vectors at $n_0$ when their distance
is at most $B^{C(s,r)}$. A minimal vanishing block lies inside
one connected component by \Cref{laur:diameter}. Thus the sum is
zero exactly when the sum in each component is zero. Subtraction
of one anchor exponent in a component leaves entries bounded by
the number of terms times $B^{C(s,r)}$. In an effective common
field these tests use only ordinary arithmetic on powers of
polynomial numerical size.

\begin{corollary}[Several affine matrix clocks]\label{laur:matrix}
Fix a number of invertible rational
matrices $A_i$ of fixed sizes, diagonalizable over $\C$, and give
integer affine forms $L_i(n)$ in binary on the same $\Z^k$.
For an explicit list of rational polynomial equations in the
entries of the matrices $A_i^{L_i(n)}$, their full common solution
set in $\Z^k$ can be output as a polynomial-size list of affine
integer lattices in deterministic polynomial bit time.
\end{corollary}
\begin{proof}
For each pair consisting of a matrix and one of its distinct
eigenvalues introduce a coordinate $\lambda^{L_i(n)}$. Retain
separate coordinates even when two eigenvalues are equal or
multiplicatively dependent across matrices. The spectral projectors
give linear expressions in these coordinates for the matrix
entries. For instance the projector for $\lambda$ is the product
of $(A_i-\eta I)/(\lambda-\eta)$ over the other distinct eigenvalues
$\eta$ of $A_i$. Invertibility allows negative times. The spectral
data lie in a field of bounded degree and have polynomial
description length, by the fixed-size algebraic operations of
\Cref{sec:digits,sec:mixed}. Equivalently one may retain the fixed
list of nonzero projector entries as extra coordinates with constant
exponent one and use rational coefficients. Polynomial expansion
in this fixed number of variables, at explicit degrees, has
polynomial size and coefficient bit length. Apply \Cref{laur:main}.
\end{proof}

For nonnegative clocks intersect this description with the
corresponding linear inequalities. Even in one variable a sign
condition can define a proper half-line. Such a set is not a
finite union of affine integer lattices. The next sections
address existence for systems with inequalities.

\section{Existential theories with power predicates}\label{pow:section}

Can one decide existential sentences about integers with addition,
order and the three sets of powers of $2,3,5$? Nieuwveld asks this
question explicitly \cite[p.~15]{Nieuwveld} and points to a difficulty
already visible in the relative order of powers. One has to understand
how closely the three logarithmic scales can align. A second difficulty
is cancellation. Even if two terms are by far the largest in a sum,
their difference may be much smaller than either one. We use density
for the first issue and separate exact from approximate cancellation
for the second.

For $b>1$ write $b^\N=\{b^n:n\ge0,\ n\in\Z\}$ and
$b^\Z=\{b^n:n\in\Z\}$. Each set denotes a unary membership predicate.
The multiplicative rank of a list of positive bases is the rank of
the subgroup of $\R_{>0}$ they generate.

\begin{theorem}[Three bases and longer lists]\label{pow:main}
For a finite list $b_1,\ldots,b_k>1$ of
multiplicative rank $s$, suppose
\[
                         s=k\qquad\text{or}\qquad s\le2 .
\]
There is a uniform decision procedure for existential sentences in
each of the following structures, with the indicated input bases.
\begin{enumerate}
\item For integers $b_j$, the structure is
$\langle\Z,0,1,+,<,b_1^\N,\ldots,b_k^\N\rangle$.
\item For real algebraic $b_j$, the structure is
$\langle\R,0,1,+,-,\cdot,<,b_1^\Z,\ldots,b_k^\Z\rangle$.
Real algebraic parameters are allowed.
\end{enumerate}
In particular both results hold for every triple of bases in the
respective domains, including $2,3,5$.
\end{theorem}

The bases, their number, and the number of variables may vary with
the input. Real algebraic numbers are specified by integer polynomials
and rational isolating intervals. The quantifier-free matrix can use
arbitrary Boolean operations. The languages contain neither a function
$n\mapsto b^n$ nor a B\"uchi predicate giving the largest power dividing
an integer. We claim decidability without a time bound.

Karimov, Luca, Nieuwveld, Ouaknine and Worrell
\cite[Theorem~1]{PowKLNOW} proved the integer result for two bases
directly (without invoking lifting). Bacik et al.\ \cite[Section~1]{PowBacik} also identify
three or more predicates as a remaining difficulty. Over the reals,
Gallego-Hern\'andez and Mansutti \cite[Section~8]{GHM} ask for even
one pair with $b_1^\Z\cap b_2^\Z=\{1\}$. For two fixed independent
algebraic generators, Goel \cite[Proposition~6.2]{Goel} already
covers the sign problem below using the effective Diophantine bounds
of that work. The argument below treats both the bases and the sign tests as
input and uses \Cref{thm:relative,unit:main}. The distinction between rank and list length is
essential to this proof. Any dependent triple has rank at most two.

Quantifier order is essential here. Reid \cite[Theorem~A]{Reid}
proves undecidability with an existential block followed by a
universal block already for two multiplicatively independent integer
bases. In \Cref{pow:main} all quantified variables are existential,
including the ordinary variables outside the power predicates.

\subsection{From membership to simultaneous signs}

Let $g_1,\ldots,g_s$ be multiplicatively independent generators
of the group of the input bases. By \Cref{unit:torsion} these
generators and the integral coordinates of the bases can be computed.
Positivity excludes all torsion except $1$. Invert any generator
less than one. For an independent list use the list itself.

Our intermediate problem asks whether a Boolean combination of signs
of finitely many rows is realized at some $x\in\Z^d$. A row has form
\begin{equation}\label{pow:row}
   F_i(x)=\sum_{j\in J_i} f_{ij}(x),\qquad
   f_{ij}(x)=c_{ij}\prod_{\ell=1}^s g_\ell^{L_{ij\ell}(x)},\qquad
   L_{ij\ell}(x)=p_{ij\ell}+m_{ij\ell}\cdot x ,
\end{equation}
with nonzero real algebraic $c_{ij}$ and integral affine forms $L_{ij\ell}$.
We allow two cases.
\begin{enumerate}
\item In the \emph{grouped case}, partition the variables as
$x=(x^{(1)},\ldots,x^{(s)})$. In every row $L_{ij\ell}$ uses only
$x^{(\ell)}$. This applies to independent lists.
\item In the \emph{low-rank case}, $s\le2$, and
each form can use all the variables.
\end{enumerate}
If $s=0$ all rows are constants. For $s=2$ in the second case the
reduction to the formulation in \cite[Proposition~6.2]{Goel} takes
one pair of exponents per term and expresses each sign as a
semialgebraic condition on the resulting pairs of powers.

To obtain these rows, first push negations down to atoms. A positive
power atom on $u$ imposes $u=v$ for a fresh value $v$ ranging over
the indicated powers. Over the reals its negation is expressed by
\[
          u\le0 \quad\lor\quad
          \exists v\in b^\Z\ \ (v<u<bv).
\]
This follows from the consecutive intervals between powers.
The new witnesses can all be brought to the front since their domains
are nonempty. Treat the power values and the bases as free parameters
and eliminate the ordinary real variables over real closed fields
as in \Cref{in:rcf}. Substitute the powers in the resulting
polynomial signs. Each new integer exponent belongs to the block
of its base when the list is independent. Rewriting a dependent list
in the chosen generators may mix blocks, which is allowed at rank
at most two. Powers of named constants contribute to the offsets
$p_{ij\ell}$, so the $c_{ij}$ remain algebraic. We always omit terms
with zero algebraic coefficient.

Over the integers the negation is
\[
          u<1 \quad\lor\quad
          \exists v\in b^\N\ \ (v<u<bv).
\]
Here multiplication by the given integer $b$ is repeated addition.
Presburger elimination of the ordinary variables gives linear signs
and congruences with fixed positive moduli in the power values
\cite[Section~2.1]{PowKLNOW}.
Clear any rational denominators in a congruence, multiplying its
modulus by the same positive integer. For each $v=b^z$, $z\in\N$,
iterate multiplication by $b$ modulo the least common multiple of
these moduli (one for the empty list) until a residue repeats. This computes
a finite prefix and a period even when $b$ is not a unit modulo the
modulus. Split $z$ into prefix singletons and progressions $a+Th$,
where $a$ is the first index in its progression, $T>0$ and $h\in\N$.
Every occurrence of the same parameter receives the same substitution.
All congruences now have known truth values. Let $h$ range over $\Z$
and include the test $b^h\ge1$ to recover $h\ge0$. This last test too
has form \eqref{pow:row} after rewriting the bases. It remains in the
Boolean formula throughout the reduction to signs.

\subsection{Eliminating equalities without losing the variable blocks}

At specified integer coordinates the terms are real algebraic and
their signs and sums can be tested exactly. For equations with
unknown coordinates we have a stronger result.

\begin{lemma}\label{pow:zero}
The integer solutions of any finite family of row equalities form
an effectively computable finite union of affine integer lattices.
In the grouped case each piece can be taken to be a product over
the blocks.
\end{lemma}
\begin{proof}
Apply \Cref{unit:lattice} to the common list of generators.
Every exponent difference in a fixed generator involves only the
corresponding block in the grouped case. Solve the resulting
linear systems by Smith normal form to obtain parametrizations
$x=x_0+Uy$ with $U$ integral of full column rank, block diagonal
when required.
\end{proof}

Enumerate all joint sign vectors accepted by the Boolean formula.
On each branch solve all its equalities by \Cref{pow:zero} and
substitute the resulting parametrizations into its strict inequalities,
reversing negative signs. This leaves conjunctions $F_i>0$ of the
same type. Substitution does not increase the number of terms per
retained row. In particular, even if a zero sum involves only terms
with identical linear parts, removing the equality deletes those terms
from the problem. Keep the repeated terms and all offsets in the other rows.

We decide strict conjunctions by induction in lexicographic order on
\[
                        \left(d,\ \sum_i |J_i|\right).
\]
A return to a Boolean problem in smaller dimension is allowed by
the preceding reduction. An empty conjunction succeeds, an empty row
fails and dimension zero uses the sign test above.

\subsection{When a discrete variable can be eliminated by density}

Write $\lambda_\ell=\log g_\ell$, and put
\[
 a_{ij}=\sum_\ell\lambda_\ell m_{ij\ell},\qquad
 \gamma_{ij}=c_{ij}\prod_\ell g_\ell^{p_{ij\ell}},\qquad
 f_{ij}(x)=\gamma_{ij}\exp(a_{ij}\cdot x).
\]
Under \eqref{eq:sc} the logarithms of the independent algebraic
generators are algebraically independent over $\Qbar$, since
adjoining algebraic constants does not change transcendence degree.
Consequently the field generated over the real algebraic numbers by
the $\lambda_\ell$ admits exact tests of equality and order. Test
polynomial identities formally and approximate nonzero values until
their signs are known. In particular
\begin{equation}\label{pow:indep}
      1/\lambda_1,\ldots,1/\lambda_s
      \quad\text{are linearly independent over }\Q .
\end{equation}
Multiplication of a putative relation by $\prod_\ell\lambda_\ell$
would give a dependence between distinct monomials.

Choose a reference $j_i\in J_i$ in each row. Stack the differences
$a_{ij}-a_{ij_i}$ as the rows of a real matrix $B$ with $d$ columns.
After division by $\exp(a_{ij_i}\cdot x)>0$, the strict tests read
\begin{equation}\label{pow:open}
            \sum_{j\in J_i}\gamma_{ij}\exp((Bx)_{ij})>0 .
\end{equation}
They define an open set in the coordinates $Bx$. We will exploit
this only after eliminating all equalities.

We recall a density criterion. A subgroup of a finite-dimensional
real vector space $V$ is dense if and only if every real linear
functional on $V$ taking integral values on the subgroup is zero.
For completeness, let $H$ be the closure and let $E$ be a largest
vector subspace contained in $H$. In a Euclidean metric the projection
of $H$ onto $E^\perp$ equals $H\cap E^\perp$. This is discrete, since
a sequence of nonzero elements tending to zero with convergent unit
directions would give a line in the limit by taking integer multiples.
If $H\ne V$, this discrete subgroup admits a nonzero integral-valued
functional on $E^\perp$. Indeed take a functional vanishing on its
span if the span is proper. Otherwise a basis from the subgroup
generates a lattice of finite index, since a compact fundamental
parallelepiped meets the closed discrete subgroup in finitely many
points. Multiply a dual basis vector by that index. Extending by zero
on $E$ proves the criterion, the converse following by continuity.

\begin{lemma}[Elimination by density]\label{pow:dense}
Suppose an integral unimodular change $x=Un+Vy$ with $n\in\Z^a$,
$a>0$, is given, blockwise in the grouped case. Suppose
$BU\Z^a$ is dense in a real subspace $D$ for which a rational basis
is known. Feasibility of \eqref{pow:open} reduces to a Boolean sign
problem of the same type in the $d-a$ variables $y$.
\end{lemma}
\begin{proof}
Fix $y$. The open conditions meet $BVy+BU\Z^a$ if and only if they
meet $BVy+D$. Clear denominators in a basis of $D$ to write a general
element as $\sum_\nu t_\nu v_\nu$ with $v_\nu$ integral. Replacing
$e^{t_\nu}$ by arbitrary $Y_\nu>0$ gives the factors
\[
       \exp((BVy)_{ij})\prod_\nu Y_\nu^{(v_\nu)_{ij}} .
\]
Treat the bases and the powers of each base in the remaining integer
variables as formal parameters. Both $\exp((BVy)_{ij})$ and the
offset factors of $\gamma_{ij}$ are Laurent monomials in these
parameters. Multiplication by positive monomials clears all negative
exponents. Eliminate $Y_\nu>0$ over the reals and expand the resulting
polynomial tests after substitution. Products add integral affine
forms, preserving the prescribed blocks. If $D=0$ one simply deletes
$n$.
\end{proof}

Suppose first that $B$ has deficient column rank in the grouped case.
Then $B=(\lambda_1 A_1\ \cdots\ \lambda_s A_s)$ with integral $A_\ell$.
Removing the column scalings, find a nonzero integral kernel vector
$(v_1,\ldots,v_s)$ for $(A_1\ \cdots\ A_s)$. For each nonzero block
write $v_\ell=h_\ell u_\ell$ with $h_\ell>0$ integral and $u_\ell$
primitive, and put $V_\ell=A_\ell u_\ell$. Thus
$\sum_\ell h_\ell V_\ell=0$ over the selected blocks. Complete each
$u_\ell$ to a unimodular basis of its block. The selected columns
have images $\lambda_\ell V_\ell$ and generate a dense subgroup of
$\spn_\R\{V_\ell\}$. Indeed a functional taking integer values
$k_\ell$ on those images satisfies
$\sum_\ell h_\ell k_\ell/\lambda_\ell=0$, so \eqref{pow:indep} forces
all $k_\ell=0$. The span is rational, including when it is zero.
This proves the hypotheses of \Cref{pow:dense} using just one
relation among the unscaled columns.

\begin{example}\label{pow:example}
Consider $2^x<3^y<5^z<2^{x+1}$ with $x,y,z\in\Z$. The three
successive logarithmic differences are
\[
     x\log 2\,(-1,0,1)+y\log 3\,(1,-1,0)
      +z\log 5\,(0,1,-1)+(0,0,\log 2).
\]
The three integer directions sum to zero. By \eqref{pow:indep}
and the preceding argument these differences range densely in the
plane of coordinate sum $\log 2$. Its positive part contains the
point with all coordinates $(\log 2)/3$, so the inequalities are
feasible. Requiring that particular point exactly would fail, since
the first coordinate would give $3^{3y}=2^{3x+1}$.
\end{example}

For one algebraic generator a nonzero rational kernel direction of
$B/\lambda_1$ suffices. For two generators with unrestricted forms
we need a further fact. The real kernel may have no rational basis,
yet enlarging it to its smallest rational subspace gives a rational
\emph{image} as well. Here a rational subspace means a real subspace
spanned by rational vectors.

\begin{lemma}[A matrix pencil]\label{pow:pencil}
Let $A,C$ be rational matrices with $d$ columns, let $t$ be a
computable transcendental real number and let $B=\lambda(A+tC)$,
$\lambda\ne0$ real. Let $W$ be the smallest rational subspace of
$\R^d$ containing $\ker B$. Then $B(W\cap\Z^d)$ is dense in $BW$,
and rational bases for $W$ and $BW$ are computable.
\end{lemma}
\begin{proof}
Over $\Q(T)$ compute a basis for the right kernel of $A+TC$.
Clear denominators in each basis vector to obtain polynomial vectors
$v(T)=\sum_{i=0}^h T^iv_i$. Their specializations at $t$ span the
real kernel, since nonzero minors remain nonzero. A rational row
annihilates these specializations exactly when it annihilates every
coefficient vector $v_i$ in the list. Thus their coefficient vectors
span $W$ over $\R$.

If a functional on $BW$ takes integer values on $B(W\cap\Z^d)$,
its pullback to $W$ has rational coefficients in a lattice basis
and vanishes on $\ker B$. Its kernel is therefore a rational
subspace containing $\ker B$, hence all of $W$. The density
criterion applies.

For each polynomial vector put $v_{-1}=0$. Comparing coefficients
gives $Av_i=-Cv_{i-1}$ for $0\le i\le h$, and $Cv_h=0$. Hence
\[
            (A+tC)v_i=-Cv_{i-1}+tCv_i .
\]
Starting at $i=h$ and descending shows that each $Cv_i$ belongs
to $(A+tC)W$. Conversely these rational vectors over the entire list
span that image by the displayed identity. Multiplication by
$\lambda$ leaves this subspace unchanged.
\end{proof}

For two independent algebraic generators, $B=\lambda_1(A+tC)$
with $t=\lambda_2/\lambda_1$ transcendental by \eqref{eq:sc}.
If the rank is deficient, $W\ne0$ in \Cref{pow:pencil}. A basis of
$W\cap\Z^d$ extends effectively to a unimodular basis of $\Z^d$
by Smith normal form, since the lattice is saturated. Taking those
first columns for $U$ gives \Cref{pow:dense} again. No restriction
on mixing the remaining variables is needed.

\subsection{Full column rank and simultaneous leading terms}

We now have $d>0$ and $B$ of full column rank. The slopes in a
single row can tie in some directions. We select all the maximizers
in that row, using the same direction in every row.

\begin{lemma}[A finite cover by leading terms]\label{pow:cover}
Consider finitely many nonempty lists $(a_{ij})_{j\in J_i}$ of
vectors in $\R^d$ with coordinates in an effectively ordered
subfield of $\R$. Suppose $d>0$
and the within-row differences span $\R^d$. One can list all tuples
$T=(T_i)_i$ realized by a common $w\ne0$ through
\[
               T_i=\arg\max_{j\in J_i}a_{ij}\cdot w .
\]
Each tuple omits a term in at least one row. One can compute a
rational $\rho>0$ such that for every $\|\theta\|_\infty=1$ some
listed tuple satisfies
\begin{equation}\label{pow:separation}
      (a_{ij}-a_{ik})\cdot\theta>\rho
      \qquad(i\ \text{arbitrary},\ j\in T_i,\ k\in J_i\setminus T_i).
\end{equation}
\end{lemma}
\begin{proof}
The conditions on $w$ are linear equalities and strict inequalities,
with $w\ne0$ a finite disjunction. They are decidable by linear
elimination. A tuple retaining every term would give a nonzero
annihilator of the differences. For each listed tuple take the minimum
of the nonempty list of left sides in \eqref{pow:separation}, then
take the maximum of these minima over the tuples. This continuous
function is positive on the unit sphere in the maximum norm, by
taking the tuple of actual maximizers at each point. Compactness
gives a positive minimum. Try successive positive dyadics tending
to zero, testing coverage by linear elimination on each face of
$[-1,1]^d$. The tuple covering $\theta$ need not have its retained
terms tied at $\theta$. They tie at a realizing direction $w$.
\end{proof}

For a listed tuple let $H_i(x)=\sum_{j\in T_i}f_{ij}(x)$. The next
step uses a computable threshold $N_0$ and tests the following finite
disjunction.
\begin{enumerate}
\item Test the original strict conjunction at all integer points
with $\|x\|_\infty<N_0$.
\item Choose a row and a nonempty proper subset of its terms. Impose
that their sum vanishes and retain the strict inequality on the
complement together with the other rows.
\item Choose a listed tuple $T$ and test whether all $H_i(x)>0$ at
a common integer $x$. Impose no size or direction constraint on $x$.
\end{enumerate}

\begin{proof}[Completion of the proof of \Cref{pow:main}]
First consider a solution of the original system at which the second
test does not apply. Each row has no nonempty zero subsum, since its
full sum is positive. Put $N=\|x\|_\infty$. We can assume $N\ge1$
since the first test includes the origin. For any retained
list the entire list is an inclusion-minimal representation of its
sum. By \Cref{thm:relative}, for some computable integer $C\ge1$
depending on the current finite system,
\begin{equation}\label{pow:lower}
       |H_i(x)|>
       \exp\big(-C(1+\log(2+N))^C\big)
       \max_{j\in T_i}|f_{ij}(x)|.
\end{equation}
Indeed all integer exponents, including the offsets, are bounded
by a computable multiple of $1+N$. The additive arguments in
\Cref{def:sumdata} are zero. Take a common bound over the finitely
many nonempty sublists.

Apply \Cref{pow:cover} to $\theta=x/N$. In each row we have
\[
      |F_i(x)-H_i(x)|\le K e^{-\rho N}
                          \max_{j\in T_i}|f_{ij}(x)| ,
\]
where we may take an integer
$K\ge1+(\sum_{i,j}|\gamma_{ij}|)/\min_{i,j}|\gamma_{ij}|$.
Such a bound follows by approximation since the individual factors
are nonzero. Choose $N_0=2^{j_0}$ where $j_0\ge4C+2$ is large
enough that
\[
                  \rho\,2^{j_0}>K+C(j_0+3)^C .
\]
The inequality persists as $j_0$ increases, since the polynomial
term grows by a factor at most $e^{C/(j_0+3)}<2$ at the next step.
For $2^j\le N<2^{j+1}$ one has $1+\log(2+N)\le j+3$.
Thus for $N\ge N_0$ every omitted sum has modulus below the bound
in \eqref{pow:lower} and $H_i(x)$ has the sign of $F_i(x)$.
This proves necessity, with the first test covering all smaller $N$.

Conversely, the first two tests give solutions directly. Suppose
the third succeeds at $x_0$, and take a direction $w$ realizing
the chosen tuple. There exist positive integers $t_\nu\to\infty$
and $z_\nu\in\Z^d$ such that $z_\nu-t_\nu w\to0$. Indeed, partition
$[0,1)^d$ into $Q^d$ half-open boxes of side $1/Q$ and take
differences of two of the fractional parts of $0,w,\ldots,Q^dw$
in the same box. If the resulting times stay bounded along a
subsequence as $Q\to\infty$, some positive time gives an exact
return and we take its multiples. With
$\eta_i=\max_j a_{ij}\cdot w$ we obtain
\[
       e^{-t_\nu\eta_i}F_i(x_0+z_\nu)
          \longrightarrow \sum_{j\in T_i}\gamma_{ij}
                              e^{a_{ij}\cdot x_0}
          =H_i(x_0)>0 .
\]
The retained terms have extra factors tending to one, and every
omitted term has an extra factor tending to zero. All rows hold
for the same sufficiently large $\nu$. The argument requires no
effective return time.

In the second test solve the chosen equality immediately by
\Cref{pow:zero}. Its parametrizations have at most $d$ variables,
and all selected terms disappear from the strict conjunction.
The third test also decreases the total term count. Every use of
\Cref{pow:dense} reduces the number of integer variables even if
real elimination increases the number of terms. This proves
termination and completes the proof.
\end{proof}

The proof does not cover general dependent lists of rank
at least three. For instance a power of $30$ expressed in the
generators $2,3,5$ uses the same variable in all three blocks.
The grouped argument cannot change these coordinates separately,
and \Cref{pow:pencil} treats only a single ratio of logarithms.

\section{Ordered reachability from a common starting point}\label{sec:retfinite}

Let $d,m\ge1$ and let $M$ be a real algebraic $d\times d$ matrix
diagonalizable over $\C$.
All source and target sets in this section are semialgebraic
subsets of $\R^d$ given over the real algebraic numbers. The starting
point can be any real point of the source. Following
\cite[Problem~1]{Goel}, ordered multiple reachability asks whether
\begin{equation}\label{ret:omr}
  \exists x\in S\quad \exists (n_1,\ldots,n_m)\in\Z^m\quad
  0\le n_1<\cdots<n_m\quad\land\quad
  \bigwedge_{j=1}^m M^{n_j}x\in T_j .
\end{equation}
The same $x$ must work at every time. Write $\mathrm{OMR}_m$ for this
problem and $\mathrm{MR}_{\ge m}$ for equal targets. We count distinct
times. To count distinct orbit points as in \cite[Section~I]{RetKKOW},
one can add all the inequalities
$\|M^{n_i}x-M^{n_j}x\|_2^2>0$ for $i<j$ before the first projection below.

For a nonzero eigenvalue $\xi$ write $\beta_\xi=\xi/|\xi|$. Let $r$,
the \emph{modulus rank}, be the rank of the multiplicative group
generated by the $|\xi|$. Goel \cite[Theorems~1.1 and 1.2]{Goel}
treats diagonalizable rational matrices of modulus rank at most one,
those of modulus rank at most two with real spectrum, and all
diagonalizable rational matrices in the plane.
For rank two with rotations the same integers must approximate both
relative sizes and angles. We prove the joint approximation needed
for this case and give two further ranges in which the number of
visits controls the dimension of the remaining search.

\begin{theorem}[Ordered visits from a single initial point]\label{ret:finite}
The problem $\mathrm{OMR}_m$ is decidable in arbitrary dimension in each
of the following ranges.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $r\le2$, with arbitrary input $m\ge1$.
\item $m\le3$, with arbitrary modulus rank.
\item $m\le4$, with arbitrary modulus rank, if each $\beta_\xi$ is
a root of unity. This includes real spectrum.
\end{enumerate}
In the affirmative case one can compute the times and a real algebraic
initial point. The first range requires no decision procedure for the
real exponential field.
\end{theorem}

Let $R_\varphi$ denote rotation through the angle with
$e^{\ii\varphi}=(3+4\ii)/5$. This phase has infinite order since
its sum with its inverse is $6/5$, which is not an algebraic integer.
Thus $(2)\oplus 3R_\varphi$ has two independent moduli and a genuine
rotation. Part~(i) answers \cite[Question~8.1(2)]{Goel}.
For $\operatorname{diag}(2,3,5)$, part~(iii) covers $m=2,3,4$
in Question~8.1(1). In this example every visit uses the \emph{same}
exponent on $2,3,5$, a restriction absent from the separate power
predicates of \Cref{pow:main}.

Our reduction follows the leading terms and lower-dimensional
exceptions of \cite[Sections~5 and 6]{Goel}. For near cancellation
we use \Cref{thm:relative}.
For exact cancellation we use \Cref{unit:main,unit:lattice}, avoiding any
separate appeal to \cite[Theorem~3.4]{Goel}. Finally \eqref{eq:sc} controls the interaction of the
logarithms of the moduli with the arguments of the phases.

\subsection{Reducing to signs with integer parameters}

For $n>0$ the spectral projectors $E_\xi$ give
\begin{equation}\label{ret:spectrum}
  M^n=\sum_{\xi\ne0}E_\xi|\xi|^n\beta_\xi^n.
\end{equation}
They are computable algebraic matrices, for instance by interpolation
on the distinct eigenvalues including zero when present. Apply
\Cref{unit:torsion} separately to the moduli and phases. This gives
multiplicatively independent real algebraic $\mu_1,\ldots,\mu_r>1$
(invert generators if needed), algebraic phases
$\gamma_1,\ldots,\gamma_b$ independent modulo roots of unity, and
a common positive integer $P$ with
\[
    |\xi|^P=\mu^{u_\xi},\qquad \beta_\xi^P=\gamma^{v_\xi}
    \quad(u_\xi\in\Z^r,\ v_\xi\in\Z^b).
\]
Empty tuples are allowed. The union of the two tuples is independent
modulo roots of unity, by first taking absolute values.

Split off the possibility $n_1=0$, using $M^0=I$ there. For each
positive time choose its residue and write $n_j=s_j+Pa_j$,
$1\le s_j\le P$, $a_j\ge0$. The order and lower bounds become
rational linear inequalities on at most $m$ integer variables.
In \eqref{ret:omr} replace all the matrix powers at positive times
by independent real matrix variables. Eliminate $x$ once over the
real closed field, retaining the matrix variables. Substitute
\eqref{ret:spectrum} in the resulting polynomials. Thus the task is
to find $a\in\Z^k$, $k\le m$, satisfying $Fa\ge g$ with rational
data and a Boolean combination of signs of real sums
\begin{equation}\label{ret:char}
  R(a)=\sum_\nu c_\nu\chi_\nu(a),\qquad
  \chi_\nu(a)=\prod_{i=1}^r\mu_i^{u_{\nu i}a}
              \prod_{j=1}^b\gamma_j^{v_{\nu j}a}.
\end{equation}
Here $a$ is a column, the exponent rows are integral and $c_\nu$
is algebraic. Conjugate terms occur together, as can also be ensured
by taking the real part. Combine equal characters and delete zero
coefficients. Distinct arrays of exponent rows give distinct characters
by independence. Integral affine substitutions preserve this class,
with constant powers absorbed in the coefficients.

Write
\[
  \ell_i=\log\mu_i,\qquad \gamma_j=e^{\ii\alpha_j},\qquad
  \tau_j=\alpha_j/(2\pi),\qquad K_0=\Q(\ell_1,\ldots,\ell_r),
\]
using principal arguments. The $\ell_i,\ii\alpha_j,\ii\pi$ are
rationally independent. In a relation first take real parts, then clear
denominators in the imaginary part and exponentiate. A product of
the $\gamma_j$ would be a root of unity, leaving only $\ii\pi$.
Their exponentials are algebraic, so \eqref{eq:sc} gives algebraic
independence. In particular,
\begin{equation}\label{ret:indep}
  1,\tau_1,\ldots,\tau_b\text{ are linearly independent over }K_0 .
\end{equation}
Indeed multiply a relation by $2\ii\pi$ and clear denominators.
We can compute in the ordered field $K_0$ by testing polynomial
identities formally and determining nonzero signs by approximation.

We proceed by induction on $k$, testing $k=0$ by algebraic arithmetic.
For each Boolean branch we may require just equations and strict
positivities, after evaluating identically zero sums. For every
nonempty subsum of every remaining test, compute its zero set as a
finite union of affine sublattices by \Cref{unit:lattice}. Concretely,
partition a zero subsum into minimal vanishing blocks. In each block
\Cref{unit:main} bounds the differences of exponent vectors from a
reference term. Enumerate and check these differences and solve the
resulting integral linear equations. Each possible block has at least
two terms, with distinct exponent arrays. Fixing their differences
imposes at least one nonconstant linear equation. Thus every lattice
has rank less than $k$. Unlike \Cref{laur:main}, we allow all dimensions to vary and
make no polynomial time claim for this enumeration.

Substitute an integral affine parametrization of each such lattice
into the \emph{whole branch}, including $Fa\ge g$, and recurse.
These calls settle all solutions with a vanishing subsum, in
particular every branch requiring an equation. In a branch consisting
of strict signs we still have to cover solutions with no vanishing
subsum. The sufficiency argument below will produce actual solutions
of the strict signs, wherever they lie relative to these lattices.

\subsection{A direction selects all leading terms at once}

The row $w_\nu=\sum_i\ell_i u_{\nu i}$ satisfies
$\log|\chi_\nu(a)|=w_\nu a$. Form a finite list $\cD$ of all differences
$w_\nu-w_{\nu'}$ within individual tests, the rows of $F$, and the
coordinate rows. Enumerate the sign patterns
$\sigma(v)=\sgn(vd_0)$, $v\in\cD$, realized by a nonzero real column
$d_0$ and choose a representative $d_0$ for each by linear elimination
over $K_0$. The covering argument of \Cref{pow:cover} applied to pairs
of rows $v,0$ yields a computable rational $\eps>0$ such that each
$a\ne0$ admits a pattern with
\begin{equation}\label{ret:cover}
   \sigma(v)\, va>\eps\|a\|_\infty
        \qquad\text{whenever }\sigma(v)\ne0 .
\end{equation}
Indeed on the unit sphere of the maximum norm each point's own strict
signs hold with a positive margin on a neighbourhood. Take a finite
subcover and search through dyadic margins by linear elimination
on the faces of the sphere. A row with sign zero imposes no condition
on $a$ in \eqref{ret:cover}.

Put $N=\|a\|_\infty$. For $N$ above a computable bound, a feasible
$a$ can only use a pattern with $Fd_0\ge0$, since a negative row would
give $(Fa)_j<-\eps N$. For a retained pattern keep the original
constraints $(Fa)_j\ge g_j$ on the rows with $(Fd_0)_j=0$.
In each test $R$ take \emph{all} terms maximizing $w_\nu d_0$ and
denote their sum by $Q_R$. Conjugate pairs stay together. Choose one
of the maximizing rows $w_*$ in that test. By \eqref{ret:cover},
\[
   e^{-w_*a}|R(a)-Q_R(a)|\le C_1 e^{-\eps N}.
\]
If no subsum vanishes, the entire leading group is an inclusion-minimal
representation of its value. With zero additive arguments,
\Cref{thm:relative} therefore gives
\begin{equation}\label{ret:gap}
   e^{-w_*a}|Q_R(a)|
   >c\exp\bigl(-C_2(1+\log(2+N))^{C_2}\bigr).
\end{equation}
The largest actual term in that group has modulus at least
$|c_*|e^{w_*a}$. The bases, coefficients and integer rows are fixed
in the current call and the exponent bit lengths are $O(1+\log(2+N))$.
Hence positive rational $c,C_1$ and an integer $C_2$ can be chosen
effectively for all the tests and patterns in the call.

For $N\ge N_0$ with computable $N_0$, each $R$ has the sign of
$Q_R$ under these conditions. For example,
on $2^l\le N<2^{l+1}$ it suffices that $\eps 2^l$ exceed an explicit
positive polynomial in $l+3$ bounding the loss in \eqref{ret:gap}
and $\log(C_1/c)$. Once the polynomial's successive ratios are
less than two, a successful comparison persists. Enlarge $N_0$ also
for the rows of $F$, then test all smaller points directly. This use
of quantitative separation turns the remaining large-solution problem
into finitely many strict tests on the leading groups.

\subsection{Joint approximation of moduli and phases}

Fix one retained pattern with direction $d_0$. Let $V$ be the real row
space generated by those $v\in\cD$ with $vd_0=0$, and put
\[
     s=\dim_\R V<k,\qquad P_0=V\cap\Q^k,\qquad p=\dim_\Q P_0 .
\]
To compute $P_0$, take a basis over $K_0$ of the common kernel of the
generating rows. A rational row must annihilate each of these basis
vectors. Clear denominators and equate coefficients in the independent
$\ell_i$ to obtain a rational linear system.

Complete a basis of the saturated lattice $P_0\cap\Z^k$ to a unimodular
row matrix $U$. Use the coordinates
\[
      Ua=(\lambda,n),\qquad \lambda\in\Z^p,\quad n\in\Z^h,\quad
      h=k-p,\qquad Ud_0=(0,d'),\quad d'\ne0 .
\]
Rows now act through right multiplication by $U^{-1}$. The transformed
space $VU^{-1}$ contains the first $p$ coordinate rows. Its projection
$W$ on the last $h$ columns satisfies
\begin{equation}\label{ret:W}
       t=\dim W=s-p<h,\qquad W\cap\Q^h=\{0\}.
\end{equation}
Indeed one could lift a nonzero rational row of $W$ and subtract its
first $p$ coordinates, producing a new rational row in $VU^{-1}$.
All retained linear constraints therefore involve only $\lambda$.

Select a row basis $B$ of $W$ from the projected generating rows of
$V$. Rational generators project to zero, so the entries of $B$ are
integral linear combinations of the $\ell_i$, and $Bd'=0$. For every
leading term in every test, $w_\nu-w_*$ belongs to $V$. Its last
$h$ coordinates after transformation form a row $w$ of the same
linear type as the rows of $B$. Compute the unique $y_w\in K_0^t$
with $w=y_w^{\mathsf T}B$. In $e^{-w_*a}Q_R(a)$ the corresponding
term has the form
\begin{equation}\label{ret:mixed}
   c_\nu\prod_i\mu_i^{u_i'\lambda}\,
   e^{y_w^{\mathsf T}Bn}
   \prod_j\left(\gamma_j^{v_j'\lambda}
                  \prod_{l=1}^h(\gamma_j^{n_l})^{v''_{jl}}\right)
\end{equation}
with integral rows and powers depending on the term. The same vector
$n$ determines the real argument $Bn$ and every phase.

\begin{lemma}[Joint density along a direction]\label{ret:density}
For the matrix $B$ above, let
\[
   \Phi(n)=\bigl(Bn,(\tau_j n_l\bmod 1)_{j,l}\bigr)
       \in G=\R^t\times(\R/\Z)^{bh},\qquad n\in\Z^h .
\]
The image is dense in $G$. For every nonempty open subset $\mathcal O$ of
$G$ and every $d'\in\ker B$, there are $n_N\in\Z^h$ with
$\Phi(n_N)\in\mathcal O$ and $n_N=Nd'+O(1)$ as $N\to\infty$.
\end{lemma}
\begin{proof}
If the image were not dense, the inverse image of its closure in
$\R^{t+bh}$ would be a proper closed subgroup containing
$\{0\}\times\Z^{bh}$. By the density criterion proved before
\Cref{pow:dense}, some nonzero real linear form takes integer values
on that subgroup. The integer periods in the last coordinates force
the corresponding coefficients to be integral. Evaluating on lifts
of the images of the coordinate vectors gives $y\in\R^t$ and
$H\in\Z^{b\times h}$, not both zero, such that
\begin{equation}\label{ret:ann}
     y^{\mathsf T}B+\tau^{\mathsf T}H=z^{\mathsf T}\in\Z^{1\times h}.
\end{equation}
Multiply \eqref{ret:ann} on the right by each vector $c$ in a
$K_0$-basis of $\ker B$. By \eqref{ret:indep}, $Hc=0$ and
$z^{\mathsf T}c=0$. These vectors span the real kernel too, so every
row of $H$ and $z^{\mathsf T}$ belongs to $W\cap\Q^h$. By
\eqref{ret:W} all vanish. Full row rank gives $y=0$, a contradiction.

Round $Nd'$ coordinatewise to $m_N\in\Z^h$. Since $Bd'=0$, the
$\Phi(m_N)$ lie in a fixed compact subset of $G$. By density the sets
$\mathcal O-\Phi(q)$ for $q\in\Z^h$ cover this compact set. A finite subcover
gives a bounded choice of correction $q$ with $n_N=m_N+q$ as required.
This also covers the cases of no phases or no real coordinates.
\end{proof}

In \eqref{ret:mixed} replace $Bn$ by $z\in\R^t$ and
$\gamma_j^{n_l}$ by $\eta_{jl}\in S^1$. Use the same $z,\eta$ for
all terms. The normalized leading sums $\widehat Q_R(\lambda,z,\eta)$
remain real by conjugation. The test for this pattern is
\begin{equation}\label{ret:pattern}
  \exists\lambda\in\Z^p\ \text{satisfying the retained rows}\quad
  \exists (z,\eta)\in\R^t\times(S^1)^{bh}
  \quad\bigwedge_R\widehat Q_R(\lambda,z,\eta)>0 .
\end{equation}
For necessity, a large solution outside the exceptional lattices gives
such a witness for one pattern by \eqref{ret:cover} and \eqref{ret:gap},
using its actual real and phase coordinates.

Conversely fix a witness $\lambda$ and an open neighbourhood in the
continuous variables on which all the sums exceed some $\delta>0$.
Identify $\R/\Z$ with $S^1$ by $u\mapsto e^{2\pi\ii u}$ and apply
\Cref{ret:density} to this neighbourhood. With
$a_N=U^{-1}(\lambda,n_N)$ we have $a_N=Nd_0+O(1)$. Each discarded
linear constraint then holds for large $N$ because its row is positive
on $d_0$. For every discarded term, $(w_\nu-w_*)d_0<0$, so its
normalized modulus tends to zero exponentially. Thus $a_N$ eventually
satisfies all the original tests. No effective time of entry into the
neighbourhood is needed in this direction.

\subsection{Eliminating the continuous witnesses}

\begin{lemma}\label{ret:rational}
If $r\le2$ or $t\le1$, every $y_w$ in \eqref{ret:mixed} is rational
and effectively computable.
\end{lemma}
\begin{proof}
If $r\le1$ then $W$ is generated by multiples of rational rows, so
\eqref{ret:W} forces $t=0$. An empty $B$ needs no coefficients.

For $r=2$, stack $w$ below $B$ to form $D$. We have
$D=\ell_1(A+uC)$ for rational matrices $A,C$ and the computable
transcendental $u=\ell_2/\ell_1$. The smallest subspace defined
over $\Q$ containing $\ker D=\ker B$ is all of $\R^h$. Otherwise a
nonzero rational row would annihilate $\ker B$ in contradiction to
\eqref{ret:W}. By the rational image assertion of \Cref{pow:pencil},
$D\R^h$ is defined over $\Q$. This image is precisely the graph
$\{(z,y_w^{\mathsf T}z):z\in\R^t\}$, since $B$ is surjective.
Its rational defining equation, normalized in the last coordinate,
gives the claim.

For $t=1$ and arbitrary $r$, view the entries of the single row $B$
as homogeneous linear forms in the independent $\ell_i$. At least two
nonzero entries are nonproportional, since otherwise the row would
be a multiple of a rational row. Write $y_w$ as a reduced fraction of
polynomials in the $\ell_i$. Its denominator divides both forms,
because $y_wB=w$ has polynomial entries. The two forms are coprime,
so this denominator is constant. Degree comparison gives
$y_w\in\Q$, including the case $w=0$.
\end{proof}

\begin{proof}[Completion of the proof of \Cref{ret:finite}]
When \Cref{ret:rational} applies, let $D_0$ clear all denominators
of the $y_w$. Replace $z_i$ by the independent positive coordinates
$X_i=e^{z_i/D_0}$. Each $e^{y_w^{\mathsf T}z}$ becomes a Laurent
monomial in $X$. Keep the numbers $\mu_i^{\lambda_l}$ and
$\gamma_j^{\lambda_l}$ as parameters. Clear negative powers of
positive variables by multiplication by positive monomials and replace
inverse phases by conjugates. Real quantifier elimination of $X$ and
the circle coordinates in \eqref{ret:pattern} leaves a Boolean
combination of polynomial signs in the parameters. Substituting back
and expanding real and imaginary parts gives \eqref{ret:char} again,
with the retained rational constraints and only $p<k$ integer
variables. This proves part~(i).

It remains to consider $t\ge2$. As $p+t<k$, for $k\le3$ we must
have $p=0$. Then \eqref{ret:pattern} is a sentence of the real
exponential field. Real algebraic parameters can be isolated over
$\Q$, the $\ell_i$ are uniquely specified by $e^{\ell_i}=\mu_i$,
and $y_w$ is a rational function of these logarithms. The phases
are free circle coordinates, so no trigonometric function occurs.
By the real case of \eqref{eq:sc} and the Macintyre--Wilkie reduction
as reviewed in \cite[Section~3.1]{RetSurvey}, we can decide the
sentence. This proves part~(ii).

When $k=4$ and $t\ge2$, the same sentence test handles $p=0$.
Since $p+t<4$, only $p=1$ remains. In part~(iii) there are no phases
after the residue split. Temporarily let $\lambda$ vary over $\R$,
interpreting $\mu_i^\lambda$ as $e^{\lambda\ell_i}$. The admissible
values form a definable subset $Y$ of the real exponential field,
including the retained linear conditions. Decide whether $Y$ is
unbounded. By o-minimality \cite[p.~67]{RealCoste}, an unbounded $Y$
contains a ray, hence an integer. Otherwise search for an integer
$J\ge0$ with $Y\subseteq[-J,J]$ and test each integer in this
interval by the same decision procedure. This proves part~(iii).

Every recursive call lowers $k$ and preserves the relevant range.
The finitely many exceptions, bounded search and tests
\eqref{ret:pattern} exhaust the possibilities. After an affirmative
decision, enumerate increasing time tuples by last time and use
real algebraic sampling in \eqref{ret:omr} to recover a common
initial point.
\end{proof}

The rationality assertion has a genuine limitation. For three
independent logarithms $L_1,L_2,L_3$, take
\[
  v_1=(L_2,-L_1,0),\qquad v_2=(L_3,0,-L_1),\qquad
  w=(0,L_3,-L_2).
\]
The first two rows span $(L_1,L_2,L_3)^\perp$, which has no nonzero
rational row, yet
$w=-(L_3/L_1)v_1+(L_2/L_1)v_2$. The argument above leaves unresolved
the general case with two remaining integer variables, or one still
carrying phases, when such irrational coefficients occur. It does
not settle Question~8.1(1) of \cite{Goel} for arbitrary $m$. A nontrivial
Jordan block at a nonzero eigenvalue can introduce polynomial factors
in time, outside \eqref{ret:char}, so Question~8.1(4) also lies beyond
this argument.

\section{Open questions}\label{sec:conclusion}

\paragraph{Generating the tables.}
Can one construct the finite sets of indices in \Cref{sp:finite}
from a bound on the number of terms? An effective stopping criterion
would make it possible to generate the machines in \Cref{sp:main}
from that bound. Their dependence on the bound would still require
a separate complexity analysis. Even for a fixed number of terms,
\Cref{sp:six} rules out a general polynomial bound on the bit length
of explicit rational separators.

\paragraph{The cost of three predicates.}
What time bound can be proved for the existential theory with
$2^\N,3^\N,5^\N$? The proof of \Cref{pow:main} may branch over
partitions of a growing support and may increase the number of terms
after real elimination. The polynomial estimate in \Cref{laur:main}
does not control that recursion.

\paragraph{A shared exponent.}
In a visit under $\operatorname{diag}(2,3,5)$, all three powers
use the same time. Separate membership predicates cannot impose
that synchronization by the reduction here. \Cref{ret:finite}
covers up to four visits for this matrix. The obstruction for
longer lists in this argument is the appearance of irrational
exponents in the projection together with remaining integer
variables. A nontrivial Jordan block at a nonzero eigenvalue
introduces a different problem, polynomial factors in time.

\medskip\phantomsection
\addcontentsline{toc}{subsection}{Theorem concordance}
\begin{table}[!ht]
\centering\small
\caption{Concordance with the \href{\fullpaper}{15 December 2026 version}
of the longer preprint \cite{Full}. Numbers in the middle column refer
to that version. The right column links to the present statements.}
\label{tab:versions}
\setlength{\tabcolsep}{4pt}
\renewcommand{\arraystretch}{1.08}
\begin{tabularx}{\linewidth}{@{}Xll@{}}
\toprule
\textbf{Result} & \textbf{Longer version} & \textbf{This version}\\
\midrule
Affine lifting at a real starting point & 3.2 & \Cref{in:affine}\\
Fixed arguments and short relations & 3.7, 33.2 & \Cref{gap:freeze,unit:short}\\
Separation after cancellation & 4.2 & \Cref{thm:relative}\\
Sign of a bounded number of powers & 4.6 & \Cref{sign:powers}\\
Matrix powers and recurrence digits & 5.2 & \Cref{thm:digits}\\
Interval counts and rational signs & 6.1, 6.4 & \Cref{sp:main,sp:sign}\\
Four- and five-term counts & 7.2, 7.3 & \Cref{sp:four,sp:five}\\
Local root data and cluster counts & 8.1, 8.2 & \Cref{sp:pattern,sp:local}\\
Large exponential weights & 9.1 & \Cref{sp:weight}\\
Rounding by rank & 10.1 & \Cref{sp:round}\\
Toric discriminant sign & 10.2 & \Cref{disc:main}\\
Ordered sign table & 10.6 & \Cref{ord:table}\\
Rational powers and common roots & 10.7, 10.8 & \Cref{ord:powers,ord:gcd}\\
Mixed sign evaluation & 12.1 & \Cref{thm:rank}\\
Exponent bound in a minimal zero sum & 33.1 & \Cref{unit:main}\\
Elimination and torsion separation & 33.3, 33.4 & \Cref{unit:elimination,unit:torsion}\\
Exact character zero sets & 33.5 & \Cref{unit:lattice}\\
Lattice algorithm and diameter bound & 34.1, 34.2 & \Cref{laur:main,laur:diameter}\\
Affine matrix clocks & 34.3 & \Cref{laur:matrix}\\
Several power predicates & 35.1 & \Cref{pow:main}\\
Finite ordered visits & 36.1 & \Cref{ret:finite}\\
Joint density and rationality & 36.2, 36.3 & \Cref{ret:density,ret:rational}\\
\bottomrule
\end{tabularx}
\end{table}

\noindent In the longer version, Lemma~8.1 gives counts by
multiplicity and sign. Here \Cref{sp:pattern} also retains local
order by using the elimination argument of that version's
Lemma~10.5. The longer version also treats exponential geometry on boxes,
recurrence problems on unbounded time intervals, extremal bounds for
integer relations, computable coefficient fields and infinitely many
visits. For results omitted here, cite that version and its numbering.

\clearpage\markboth{References}{References}\phantomsection
\addcontentsline{toc}{section}{References}
\begingroup\fontsize{10}{12.3}\selectfont
\let\qegOldBib\thebibliography
\renewcommand\thebibliography[1]{\qegOldBib{#1}\setlength{\itemsep}{4.5pt}\setlength{\parsep}{0pt}}
\bibliographystyle{alphaurl}
\bibliography{references}
\endgroup
\end{document}